\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,hypertexnames=false,bookmarksnumbered=true,
  bookmarksdepth=3,linktoc=all]{hyperref}
\hypersetup{
  pdftitle={A Quantitative Power-Saving Bound for the Five-Function Signed Hilbert Form},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Power cancellation for a truncated quadrilinear Hilbert transform},
  pdfkeywords={multilinear Hilbert transform, arithmetic progressions, uniformity norms, harmonic analysis}}
\makeatletter
\renewcommand*\l@section[2]{%
  \addpenalty\@secpenalty\addvspace{.55em}%
  \begingroup
  \setlength{\@tempdima}{2.3em}%
  \parindent\z@ \rightskip\@pnumwidth \parfillskip-\@pnumwidth
  \leavevmode\bfseries \advance\leftskip\@tempdima \hskip-\leftskip
  #1\nobreak\hfill\nobreak\hb@xt@\@pnumwidth{\hss #2}\par
  \endgroup}
\renewcommand*\l@subsection{\@dottedtocline{2}{2.3em}{2.8em}}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem*{projected}{Projected four-point estimate}
\newtheorem*{comparison}{Block comparison lemma}
\newcommand{\averageintegral}[2]{%
  \vcenter{\hbox{\ooalign{\hfil\(#1-\)\hfil\cr\hfil\(#1\int\)\hfil\cr}}}}
\newcommand{\fint}{\mathop{\mathpalette\averageintegral\relax}\nolimits}
\title{A Quantitative Power-Saving Bound\\for the Five-Function Signed Hilbert Form}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
For \(0<\varepsilon<R\), we bound the signed Hilbert form on \(x,x+t,\ldots,x+4t\),
truncated to \(\varepsilon<|t|<R\), by \(C(\log(R/\varepsilon))^{1/2-c}\) times the
product of the five \(L^5(\mathbb R)\) norms, with \(c=10^{-40}\) and \(C\) absolute.
The signed Fourier form on the circle satisfies the corresponding estimate with
\(\log(2+N)\) for bandwidth \(N\). On the line the simplex Hilbert transform estimate
gives the exponent \(7/8\) for the same form. To pass below \(1/2\), we square about
the middle site and approximate the inputs only on the smaller interval of each nested
pair. Four Cauchy--Schwarz doublings give a polynomial inverse estimate at an interior
site. A common translation separates the resulting progression test on every
descendant. Uniform boundedness remains open.
\end{abstract}

\section{The estimates on the line and the circle}\label{sec:main1}

We use Lebesgue measure on \(\mathbb R\) and normalized Haar measure on
\(\mathbb T=\mathbb R/\mathbb Z\). Our conventions are \(e(u)=\exp(2\pi i u)\),
\(\widehat F(k)=\int_{\mathbb T} F(x)e(-kx)\,dx\) and \(\operatorname{sgn}(0)=0\). For
\(0<\varepsilon<R\) we consider the form
\[
 \Lambda_5^{\varepsilon,R}(f_0,\ldots,f_4)
  =\int_{\varepsilon<|t|<R}\int_{\mathbb R}
               \prod_{j=0}^4 f_j(x+jt)\,dx\,\frac{dt}{t}.
\]
\begin{theorem}\label{thm:main}
Let \(c=10^{-40}\). For complex \(f_j\in L^5(\mathbb R)\),
\begin{equation}
 \big|\Lambda_5^{\varepsilon,R}(f_0,\ldots,f_4)\big|
 \lesssim \big(\log(R/\varepsilon)\big)^{1/2-c}
      \prod_{j=0}^4\|f_j\|_5 . \tag{1}\label{eq:m1}
\end{equation}
For trigonometric polynomials \(F_j\) with spectra in \([-N,N]\),
\begin{equation}
 \left|\sum_{\sum k_j=0}\operatorname{sgn}\big(k_3-k_1-2(k_0-k_4)\big)
                \prod_{j=0}^4\widehat F_j(k_j)\right|
 \lesssim \big(\log(2+N)\big)^{1/2-c}\prod_{j=0}^4\|F_j\|_5 .
 \tag{2}\label{eq:m2}
\end{equation}
The implied constants are independent of the truncations, bandwidth and inputs.
\end{theorem}

\clearpage
\tableofcontents
\clearpage

\subsection*{The square-root threshold}
By duality, \eqref{eq:m1} bounds the truncated quadrilinear Hilbert transform
\((L^5)^4\to L^{5/4}\). The sign in the circle estimate reflects the opposite weights
of positive and negative steps. On the hyperplane \(\sum_j k_j=0\) the frequency in
the step variable is \(\sum_j jk_j=k_3-k_1-2(k_0-k_4)\).

Taking absolute values before integrating in \(t\) gives a factor
\(2\log(R/\varepsilon)\). Tao \cite{Tao} obtained \(o(\log(R/\varepsilon))\) for the
multilinear Hilbert transform in the open Banach range.
The power bound of Durcik, Kova\v{c} and Thiele \cite[Theorem~1]{DKT}
for the simplex Hilbert transform already gives
\((\log(R/\varepsilon))^{7/8}\) for the same signed form
\(\Lambda_5^{\varepsilon,R}\) on five copies of \(L^5(\mathbb R)\).
Indeed, in dimension four their exponent is \(7/8\) at
\((16,16,8,4,2)\). The simplex kernel and truncation are symmetric
in the five coordinates. Multilinear interpolation over the coordinate
permutations averages each reciprocal exponent to \(1/5\) and retains
the power \(7/8\).

To pass to the line we use the encoding of Zorin-Kranich
\cite[Appendix~A]{ZK}, also discussed for progressions by Durcik and
Kova\v{c} \cite[\S5, (5.2)]{DK}. Let
\(\beta_j=(-j,j^2,j^3,j^4)\), \(0\le j\le4\).
The columns \((1,\beta_j)\) form an invertible Vandermonde matrix
up to a sign in one row. The determinant in the norm identity has
exponent \(\sum_j 1/5-1=0\). In the resulting form on
\(x-\beta_j t\) in \(\mathbb R^4\), use inputs
\(f_j(x_1)1_{[-T,T]^3}(x_2,x_3,x_4)\) and divide by \((2T)^3\).
The relative volume of intersection of the translated boxes tends
to one and is at most one. At fixed truncations H\"older's inequality
justifies approximation and dominated convergence as \(T\to\infty\).
The gain in \eqref{eq:m1} is to pass below the square-root threshold
\(1/2\), to \(1/2-c\) with \(c=10^{-40}\).

To see the difficulty at \(1/2\), suppose the truncation spans \(n\) dyadic scales. We
pair the form against its middle input and estimate the remaining sum in mean square.
After localization only nested pairs of intervals contribute. For each larger interval
we fix the difference of the two time variables. The sum over its descendants then
involves four inputs multiplied by translates of the conjugate functions. Even a
uniform bound for that sum leaves \(n\) choices of the larger scale, giving the square
root in \eqref{eq:m28}. To improve on it we need the bound for the descendant sum to
decrease as the number of scales grows.

\subsection*{How to save a power}
We explain the argument for inputs bounded by one. The positions left in the square
are \(0,1,3,4\). Fixing two inputs on a cell gives a bilinear form in the other two.
The corresponding pair norm is the supremum of its absolute value when each free input
has mean square at most one. Under suitable bounds on the variation of the inputs with
depth, our four-input estimate saves a power when all six pair norms are small. For
the residuals it suffices to approximate one member of each pair well. The two
endpoints alone leave out the pair \(\{1,3\}\), so we fit \(0,4,1\) in order of
increasing precision. The more accurate fit must compensate for the pointwise
size of the other factor.

The approximation at position \(k\) is built from averages of products of four bounded
functions at \(y+(\ell-k)t\), \(\ell\ne k\). On each cell we form an orthogonal
projection in an enlarged space, adjoining a test whenever it correlates too strongly
with the residual. The decrease in squared error limits the number of additions. There
are two reasons for using progression tests.

First, Cauchy--Schwarz and averaging in the relative shift reduce the estimate for a
pair to a mixed cube correlation of one residual. A large correlation forces a large
progression test, with only polynomial loss. At an endpoint one translates all four
increments of the cube by the same \(t\) and groups the vertices by Hamming weight. At
position \(1\) no such direct substitution works, as we show in
Section~\ref{sec:limits}. Four Cauchy--Schwarz doublings change the list of forms so
that a substitution becomes possible. The use of linear maps to organize these steps
is related to Manners' work on true complexity \cite{Manners}. In
Section~\ref{sec:main3} we give the maps and prove the estimate on the line, assuming
only that the distinguished function belongs to \(L^2\), as required after projection.
The polynomial bound follows without the Green--Tao--Ziegler inverse theorem
for \(U^4\) \cite{GTZ}.

Second, each test separates at the other sites on every descendant. For instance, at
\(k=1\) we average products of the form
\[
 G_0(y-v)\,G_2(y+v)\,G_3(y+2v)\,G_4(y+3v).
\]
At \(y=x+t\) the substitution \(v=t+w\) gives
\[
 G_0(x-w)\,G_2(x+2t+w)\,G_3(x+3t+2w)\,G_4(x+4t+3w).
\]
For fixed \(w\) each factor depends on just one of the four other sites. The interval
where we chose the test determines a common range of integration, however small the
descendant. We can therefore sum a fitted term over the subtree using the four-input
estimate for fixed functions.

A residual may be large pointwise even when its mean square is small. This dictates
where to make the replacement in the square. We subtract the approximations only in
the factor belonging to the smaller interval. The original inputs on the larger
interval then supply bounded shifted multipliers common to all descendants. Expanding
only the larger kernel in a Fourier series preserves the
cancellations of the smaller one.

Even for bounded multipliers, small exceptional sets at individual depths need not
suffice. For instance, at the \(j\)-th of \(m\) depths every cell could have the same
exceptional event \([(j-1)/m,j/m)\) on the unit probability interval. Each event would
have probability \(1/m\), yet almost every shift would give an exception on every
path. The cuts in Section~\ref{sec:main6} use the decrease in projection error to
control the probability of the first exception.

A common cut permits orthogonal error summation. For the fitted terms
Section~\ref{sec:main8} respects the order of the depths at logarithmic cost.
Section~\ref{sec:main9} balances the contributions and deduces the line
and circle estimates.

\paragraph{The four-input argument.}
For the trilinear Hilbert transform, OpenAI's entry~086
\cite[\S\S3--9]{OpenAI} develops the quadratic charts and nested
projections that we use here. We adapt its delay construction, colors
and historical masks, helper projections, two component graphs,
persistent representatives and sparse counting argument.
For the standard trilinear slopes \(1,2,3\), Hu \cite[Theorem~1.2]{Hu}
obtains sparse domination for fixed inputs
with averaging exponents arbitrarily close to two from above.
For the trilinear problem with distinct real slopes see also \cite{PW}.

Here the interior-site test, the common shift on a descendant tree
and the one-sided replacement in the square lead to a different
four-input problem. We need a power gain when all six pair norms
are small, even as the four inputs vary with depth. We prove this
for each of the three slope types listed in Appendix~\ref{app:F}.
The appendices give the full proofs for both fixed and changing inputs,
including the detection argument in Appendix~\ref{app:D}. The proof
uses no result from an unrefereed preprint and no inverse theorem for
nilsequences. Section~\ref{sec:main10} records the exponent obtained in
Appendices~\ref{sec:3.4} and~\ref{sec:A12}.

\section{Local forms and four-input estimates}\label{sec:main2}

Use half-open cells on one translated and dilated dyadic grid, with depth \(s(I)\),
length \(r_I=r_0 2^{-s(I)}=|I|\) and sites \(y_j=x+jt\). Write \([5]=\{0,1,2,3,4\}\).
Local norms (also for Hilbert-valued inputs) use probability measure on the cell,
\(\|f\|_{p,I}=(\fint_I |f|^p)^{1/p}\), \(\|f\|_I=\|f\|_{2,I}\).
Global spatial norms use Lebesgue measure. For \(S=[5]\) or any four of its sites set
\[
 H_I^S(f)=r_I^{-2}\int w_I(x,t)\prod_{j\in S}f_j(y_j)\,dx\,dt .
\]
On the support of the smooth weight all relevant sites lie inside \(I\) by a fixed
positive relative margin. The derivatives of order \(m\) are bounded by
\(r_I^{-m}(C(m+2))^{C(m+2)}\), with a fixed class constant. Our
cancellation hypothesis is
\begin{equation}
\tag{3}\label{eq:m3}
 \int w_I(u-jt,t)\,dt=0\quad(j\in S,\ u\in\mathbb R).
\end{equation}
Finite trees include all intermediate ancestors up to their root \(V\) or \(R\).
Missing children are allowed. Identically zero kernels permit completion to a cut or
common last depth and restriction to arbitrary subsets. Count intervening depths in
\(n\), allowing a single depth and interpreting empty sums as zero.

\paragraph{Absolute cell bound.}\label{tool:cell}
For either arity, with constants depending only on the kernel class,
\begin{equation}
\tag{F1}\label{eq:1}
  \left|H_I^S(f)\right|\le C\prod_j\|f_j\|_{p_j,I},
   \qquad 0\le1/p_j\le1,\qquad \sum_j1/p_j\le2.
\end{equation}
The bound holds with absolute values inside the integral.
In any two coordinates \(y_i,y_j\)
the Jacobian has absolute value \(|j-i|\ge1\), and both coordinates range over \(I\).
This proves the zero-one vertices with at most two ones. A lone fractional coordinate
can vary in both directions and two can vary at fixed sum, so there are no other
vertices. H\"older interpolation gives the whole polytope.

\paragraph{Stopping by averages.}\label{tool:stop}
For \(s\) nonnegative densities on a top, stop at the first proper tree descendants
where any average exceeds \(T>1\) times its top value. For each density disjointness
bounds their total length by \(1/T\) of the top (a zero density triggers no stop).
Thus new tops occupy at most \(s/T\). Iteration leaves disjoint remainders where
each maximal function dominates its top average. If we complete the piece by making
stopped and missing children leaves, their averages are at most \(2T\) times the
top values by comparison with their parents.

\subsection{Two four-site estimates}\label{sec:2.1}
Let \(|S|=4\). For fixed inputs and every \(2<q<3\),
\begin{equation}
\tag{4}\label{eq:m4}
 \sum_I |I|\,|H_I^S(g)|\lesssim_q \int_{\mathbb R}\prod_{j\in S}M_q g_j,
       \qquad M_q g=(M(|g|^q))^{1/q},
\end{equation}
where \(M\) is the uncentered maximal operator. After absorption in \S\ref{sec:3.4},
\eqref{eq:C} gives this for compactly supported inputs, hence by restriction to
the finite grid for local \(L^q\) inputs. H\"older and the maximal theorem bound
the sum by the product of global norms with exponents \(4,4,4,4\) or
\(3,9/2,9/2,9/2\) in any order.

Fixing slots \(i,j\) at \(v,z\) gives a bilinear operator with norm \(N_{ij,I}(v,z)\)
on the two unit balls for \(\|\cdot\|_I\). Compare two such operators in the norm of
their difference. Write \(d_{i,I}(v)=\sup_{j\ne i,\,\|z\|_{q,I}\le1}N_{ij,I}(v,z)\).

\paragraph{Admissible sources.}
For changing inputs write \(X_s=X_{j,s}\) at depth \(s\). On each tree subroot
\(W\) require, with \(M_0\ge1\),
\begin{equation}
\tag{5}\label{eq:m5}
 \begin{aligned}
  \sum_e\|r_e X_{s(I_e)}\|^2 &\le M_0^2 |W|,\\
  \sum_{(r,t]}\|1_W(X_t-X_r)\|_2^2 &\le m M_0^2 |W|.
 \end{aligned}
\end{equation}
Use all finite lists of linear rows on \(L^2(W)\), possibly Hilbert-valued, supported
on decision cells \(I_e\subseteq W\), repetitions allowed, with squared Bessel bound
one, \(\sum_e\|r_e z\|^2\le\|z\|_2^2\). Allow every list of depth intervals of multiplicity at most \(m\).
Test on the full grid from \(W\) through the last depth, continuing unchanged on unused
branches after the last decision, even under restrictions or segment intersections.
Deleting rows is harmless. The single-depth bound follows by taking restriction rows,
so extension by zero before the root costs at most an absolute factor for jumps.
Fixed multipliers of modulus at most one preserve both tests by precomposition and
contraction. Local means are required only on tree cells. For fixed inputs of local
square norm at most one, Bessel's inequality gives \(M_0=1\) and jumps vanish.

For \(0<d<1/2\) put \(L=L(d)=1+\log(1/d)\). If on tree cells at \(s=s(I)\)
\begin{equation}
\tag{6}\label{eq:m6}
 \|X_{j,s}\|_{2,I}\le1,\quad \|X_{j,s}\|_{5/2,I}\le \exp(C L^C),
 \quad M_0\le C L^C,\quad N_{ij,I}\le C d\quad(i\ne j),
\end{equation}
for all six pairs at their current values, then
\begin{equation}
\tag{7}\label{eq:m7}
 \sum_{I\subseteq V}|I|\,|H_I^S(X_s)|
                 \lesssim d^{b_{\rm pair}}|V|,\qquad b_{\rm pair}=10^{-14}.
\end{equation}
Fix the constants in \eqref{eq:m6} before varying \(d,n\). Appendix~\ref{sec:3.4}
first absorbs the finite-depth constant for \eqref{eq:m4}, then proves \eqref{eq:m7}
on the full range using \(\sigma/4>10^{-14}\) from Section~\ref{sec:main10}.

\paragraph{Homogeneity.}\label{tool:hom}
Keep the non-pair hypotheses at \(0<t<1/2\) on a tree with root \(W\).
For \(U=\sup_{I,i\ne j}N_{ij,I}\) (zero for an empty list), divide each source by
\(A=\max(1,\sqrt{U/t})\). The size and source bounds persist, each pair norm is
divided by \(A^2\), and \eqref{eq:m7} gives
\[
 \sum_{I\subseteq W}|I|\,|H_I^S(X_s)|
 \lesssim t^{b_{\rm pair}}\max\{1,(U/t)^2\}|W|.
\]
This includes \(U=0\). For sources of modulus at most one with both tests,
divide instead by \(M_0\) at \(t=1/4\). The new source constant is one,
and \eqref{eq:1} bounds all pair norms by a fixed constant. Hence
\begin{equation}
\tag{F3.11}\label{eq:311}
 \sum_I |I|\,|H_I^S(X_s)|\le C_1 M_0^4|R|
 \le \exp\!\big(\exp(C\sqrt{1+\log(2M_0)})\big)|R|.
\end{equation}
For the last bound increase \(C\) to absorb both the constant and \(4\log M_0\) in the outer exponent.

\paragraph{Jump-only corollary.}
For local square norms at most one and just the second test of \eqref{eq:m5}
with absolute constant, Appendix~\ref{sec:jump} gives, for every fixed \(\xi>0\),
\begin{equation}
\tag{8}\label{eq:m8}
 \sum_{I\subseteq V}|I|\,|H_I^S(X_s)|\lesssim_\xi n^\xi |V|.
\end{equation}
The test still uses the whole continued subroot.

\section{A polynomial inverse estimate for the required tests}\label{sec:main3}

We seek a test which detects a large cube correlation with polynomial loss and
separates at the other four sites. For \(k\in\{0,4,1\}\) and a cell \(J\) we work in
the affine coordinate taking \(J\) to \([0,1)\), extending the function in the tested
position by zero. Our progression test is
\begin{equation}
\tag{9}\label{eq:m9}
 Q_k(F)=\sup\left|\int F(y)\prod_{l\ne k}G_l(y+(l-k)t)\,dy\,dt\right|,
\end{equation}
where the four functions in the supremum are bounded by one and supported on
\([-C_*,C_*]\). The linear changes below determine a sufficiently large absolute
constant \(C_*\ge10\). We write \(Q_k(F;J)\) for the same quantity in the original
coordinates, with divisor \(|J|^2\) and the corresponding support convention. We
compare it with the mixed cube test
\begin{equation}
\tag{10}\label{eq:m10}
 D(F)=\sup_{|G_\omega|\le 1_{[0,1)}}\left|
  \int F(y)\prod_{0\ne\omega\in\{0,1\}^4}
G_\omega(y+\omega\cdot h)\,dy\,dh\right| .
\end{equation}
The test functions absorb any conjugations. Our inverse estimate for \(\|F\|_2\le1\)
is
\begin{equation}
\tag{11}\label{eq:m11}
 D(F)\lesssim Q_k(F)^{1/256}.
\end{equation}
The fifteen other vertices in \eqref{eq:m10} may carry entirely different functions.
In particular, for \(|F|\le1\) we may place \({\cal C}^{|\omega|}F\) at these
vertices, where \({\cal C}\) denotes complex conjugation. With zero extension this
gives the explicit implication
\[
U_4(F;J)^{16}\le D(F),\qquad
Q_k(F;J)\gtrsim U_4(F;J)^{4096}.
\]
Here \(U_4(F;J)^{16}\) is the conjugated cube integral in the original coordinates
divided by \(|J|^5\), and \(D(F)\) is evaluated in unit coordinates. We need the full
strength of \eqref{eq:m11} after projection. In Section~\ref{sec:main4} we clip three
potentially unbounded copies and leave the distinguished input unchanged.

\subsection{Two operations on lists of forms}

The proof changes the linear forms at the other vertices while keeping the
distinguished function in place. Each intermediate integral in \(z\in\mathbb R^m\) is
specified by a list of rows \(v\). The distinguished row \(e_1=(1,0,\ldots,0)\)
carries \(F(z_1)\). Each other row carries an arbitrary function of \(v z\), bounded
by one on a fixed bounded interval and zero outside. Each list spans the dual space,
so the integrand is supported in a bounded box. Constants may depend on the finitely
many lists and support radii.

The first operation is a linear substitution. If \(B\) has full column rank and first
row \(e_1\) in the new dimension, we write \(z=Bz'+v'\), with \(v'\) in a fixed
complementary subspace contained in \(\{z_1=0\}\). The complementary variable ranges
over a bounded set on the support. For fixed \(v'\) it only translates the other
tests. Right multiplication by \(B\) gives the new rows. We merge proportional
nondistinguished rows by rescaling arguments and multiplying tests. In the
substitutions below no other row becomes a nonzero multiple of the distinguished row.
A zero row would contribute just a scalar. Integrating over \(v'\) bounds the old
supremum by a constant times the new one, with the translated and rescaled tests
supported in a larger fixed interval.

The second operation removes rows by Cauchy--Schwarz. Given a column \(h\) with
\(h_1=1\), we discard the rows with \(vh=0\) and double each
remaining row, replacing it by
   \begin{equation}
\tag{12}\label{eq:m12}
 (v,0),\qquad (v,vh).
\end{equation}
The first copy of the distinguished row retains that role. We require the surviving
rows to span before duplication. If the new supremum is \(T'\), the old supremum \(T\)
satisfies
   \begin{equation}
\tag{13}\label{eq:m13}
 T^2\lesssim B_0 T'+B_0^{-1}\quad(B_0\ge1),
                   \qquad T\lesssim (T')^{1/4}.
\end{equation}
The fourth root arises because we have only a square norm bound for the second copy of
the distinguished function. We integrate first along \(h\), where the discarded
factors are constant, and remove them by Cauchy--Schwarz in the transverse variables
on the projection of the original support box. We enlarge the integral of the square
to all transverse variables and expand with points \(z,z+uh\). Up to a fixed Jacobian
this gives \eqref{eq:m12} with the second copies conjugated. The spanning condition
again bounds the support.

We clip only the new copy \(\overline{F(z_1+u)}\) at height \(B_0\) and divide the
clipped copy by \(B_0\) to obtain an admissible test. The tail contributes
\(O(B_0^{-1})\), since \(z_1,z_1+u\) are independent coordinates, \(\|F\|_1\le1\), and
the integral of the absolute value of the tail is at most \(B_0^{-1}\). Optimization
gives \eqref{eq:m13} by taking \(B_0=(T')^{-1/2}\) for \(0<T'\le1\) and
letting \(B_0\to\infty\) at zero. For \(T'>1\) use the support box and \(\|F\|_1\le1\).

The support radii depend only on the fixed matrices. Starting with radius one in
\eqref{eq:m10}, we enclose the inverse image of each support box under substitution in
a box in \((z',v')\), bound translations by their maxima there and divide by the
nonzero rescaling factors. Doubling requires no enlargement. One \(C_*\)
therefore suffices.

\subsection{The four doublings at position one}

We begin with the endpoint case. In \eqref{eq:m10} we write \(h_i=t+u_i\) with
\(u_4=0\). For fixed \(u_1,u_2,u_3\) the other vertices group by Hamming weight,
giving the rows \((1,m)\), \(0\le m\le4\), with \(m=0\) distinguished. This proves the
estimate at the left endpoint, and time reversal gives position 4.

At position 1 we need one negative relative slope and three positive ones. Starting
with the same list, we apply \eqref{eq:m12} successively with the three
columns whose transposes are
\[
 (1,-1),\qquad (1,-1/2,-1),\qquad(1,-1/3,0,0).
\]
At the first doubling the indices that survive are \(0,2,3,4\). At the second the
surviving triples are \((1,0,0),(1,2,-1),(1,3,0),(1,3,-2),(1,4,0),(1,4,-3)\). At the
third both copies of each of \((1,0,0),(1,2,-1),(1,4,0),(1,4,-3)\) from the preceding
doubling survive. The three lists before duplication have ranks 2, 3 and 4,
respectively. Duplication gives \(8,12,16\) rows. We return to two variables by the substitution
\begin{equation}
\tag{14}\label{eq:m14}
 B=\begin{pmatrix}
  1&0\\ -1/6&1/6\\ 2/3&4/3\\ 1&2\\ -2&-1
 \end{pmatrix}.
\end{equation}
In the order above, with the newest copy index varying fastest,
the sixteen images are
\[
\begin{array}{rrrr}
 (1,0)&(-1,-1)&(2,2)&(0,1)\\
 (0,-1)&(-2/3,-4/3)&(1,1)&(1/3,2/3)\\
 (1/3,2/3)&(1,1)&(-2/3,-4/3)&(0,-1)\\
 (-5/3,-10/3)&(-1,-3)&(1/3,2/3)&(1,1).
\end{array}
\]
After proportional rows have been merged, only \((1,0)\) and the four directions
\((s,1)\) for \(s\in\{0,1/3,1/2,1\}\) remain.

The fourth doubling, with \((1,-1/2)\), removes \((1/2,1)\) and leaves a spanning list
of four rows, hence eight after duplication. We keep the first two variables and substitute four times the
second for the new variable. The two copies of \((a,b')\) then become \((a,b')\) and
\((a,4a-b')\). Apart from the distinguished row, the ratios of first to second
coordinate are \(0,1/3,1,1/4\). The final substitution is
invertible and acts on rows by
\[
                  (a,b')\longmapsto (a-b'/2,-b'/2).
\]
The ratios become \(1,1/3,-1,1/2\), giving precisely the directions of \(y+(l-1)t\)
with \(l=2,4,0,3\), respectively. The distinguished row is still \((1,0)\). Four
applications of \eqref{eq:m13} now give \eqref{eq:m11}. All changes of variables
were real and linear.

\subsection{Exact separation of a progression test}

We now explain how to use the same test at every smaller scale. In the original
coordinates a witness to \(Q_k(F;J)>\delta\) gives a column \(c_J\) of
modulus at most one with
\begin{equation}
\tag{15}\label{eq:m15}
 \overline{c_J(y)}=\frac1{C_2 r_J}\int
                 \prod_{l\ne k}G_l(y+(l-k)v)\,dv\quad(y\in J),
 \quad
  \frac1{|J|}\left|\int_J F\overline{c_J}\right|>\delta/C_2.
\end{equation}
The support convention fixes \(C_2\). At the corresponding site of any cell below
\(J\), the substitution \(v=t+w\) turns the factors into \(G_l(y_l+(l-k)w)\). We may
restrict the integration to \(|w|\le C_3 r_J\) for an absolute constant, since
\(|t|\le r_J\) and all the original sites lie in \(J\). Conjugating the tests gives
the formula for \(c_J\). The same average serves on the entire descendant tree with
total mass bounded independently of the ratio of lengths.

\section{Passing from five to four positions with a free shift}\label{sec:main4}

For a fitted column we have exact separation. A residual, however, enters the square
multiplied by a translate of a bounded function. To control the resulting pair norms
we introduce a test with three other sites and average it over the translation.

We write \(S=\{0,1,3,4\}\). For \(k\in S\) we define \(T_k(X;J)\) as in \eqref{eq:m9},
using only the three other positions in \(S\) and the support interval \([-10,10]\) in
unit coordinates. The tested input is extended by zero from \(J\). The supremum is
bounded by \(C\|X\|_{1,J}\) and hence is Lipschitz in the same norm. Linear modulation
of \(X\) leaves the supremum unchanged, as the inverse modulation splits
between any two other sites.

The suprema below are measurable in the shift. Indeed, on each support box we may
approximate the tests in mean absolute value by a countable family of bounded step
functions. Using the site of the changed test and the distinguished site as
coordinates, we can integrate the absolute difference and the absolute value of the
distinguished input separately. The error is bounded by a constant times the
product of these integrals.

\subsection{Pair norm and localization}

A pointwise bound at one site allows us to test only the other. If the fixed inputs
are \(X\) at \(k\), with \(\|X\|_{2,J}\le1\), and \(Z\) at \(l\ne k\),
with \(|Z|\le H\), then
\begin{equation}
\tag{16}\label{eq:m16}
 N_{k l,J}(X,Z)\lesssim H\,T_k(X;J)^{1/3}.
\end{equation}
To compare the two suprema we need bounded tests and an unweighted integral. Clipping
the two free inputs of unit square norm at \(B\ge1\) leaves tails of mean absolute
value at most \(1/B\). The absolute estimate on one cell with exponents
\(2,\infty,1,2\) bounds the resulting errors by \(O(H/B)\).

After extending all four inputs by zero, we expand the weight in unit coordinates in a
Fourier series on a fixed large box containing the region forced by their supports.
Four integrations by parts give a uniform summable majorant. Each character splits
into modulations at two of the other three sites, so the clipped term is bounded by
\(C H B^2 T_k(X;J)\). Optimizing gives the assertion, with the absolute estimate for
\(T_k>1\) and a limiting argument at zero.

We can also localize the test while changing the tested function. For a partition of
\(J\) into intervals \(L'\) and arbitrary functions \(Y_{L'}\) on them, we have
\begin{equation}
\tag{17}\label{eq:m17}
 |J|T_k(X;J)\lesssim
     \sum_{L'}\left(|L'|T_k(Y_{L'};L')+\int_{L'}|X-Y_{L'}|\right).
\end{equation}
The difficulty is that the original time range can be much longer than the new
intervals. On restricting \(y\) to \(L'\), we may replace \(X\) there at a cost of at
most \(C|J|\int_{L'}|X-Y_{L'}|\) before normalization, since \(|t|\le 11|J|\) on the
support. Use the partition \(\sum_m\rho(t/|L'|-m)=1\) of \S\ref{sec:D2.5},
with \(\operatorname{supp}\rho\subset(-1,1)\). Only \(O(|J|/|L'|)\) translates meet this range.

In each term we write \(t=m|L'|+t'\) and translate the three tests accordingly. Since
\(|t'|<|L'|\) on the support of the bump, the new sites lie in \([-4,5]\) in \(L'\)
coordinates. We may thus cut the translated tests down to \([-10,10]\) and expand
\(\rho(t'/|L'|)\) in a Fourier series of period 100 in normalized time. No other
periodic copy contributes, since the support restrictions force \(|t'|\le11|L'|\). The
frequencies split between two test positions and the coefficients have uniformly
bounded absolute sum. Thus each translate contributes \(O(|L'|^2 T_k(Y_{L'};L'))\)
before normalization. Summing and dividing by \(|J|\) proves \eqref{eq:m17}.

\subsection{The averaged test}

Averaging over the shift allows us to return to the five-site test. We assume
\(L'\subseteq I\), \(\|R\|_{2,L'}\le1\), \(|g|\le1_I\), with \(a\) a nonzero
difference of slopes. We use normalized Lebesgue measure on \(|u|\le C_4 |I|\), where
\(C_4\ge2\) is fixed. For each \(k\in\{0,4,1\}\) we claim that
\begin{equation}
\tag{18}\label{eq:m18}
 \mathbb E_u T_k\big(R(\cdot)g(\cdot+a u);L'\big)
        \lesssim Q_k(R;L')^\beta,\qquad \beta=2^{-16}.
\end{equation}
The three tests on the left may depend on the shift and \(R\) may be unbounded. Two
doublings and a further Cauchy--Schwarz inequality remove the tests before we average
in \(u\). In the resulting square the shift separates the
multiplier from the residual.

We rescale \(L'\) to the unit interval, \(I\) to an interval of length \(D_0\ge1\),
and the shift \(u\) by the same factor. We denote the other three relative slopes by
\(b_1,b_2,b_3\). For fixed shift the four forms are \(y,y+b_1t,y+b_2t,y+b_3t\). We
eliminate the tests in the order \(1,2,3\), retaining the base \(y\). At step \(i\)
the change \((y,t)\mapsto(y-b_i v_i,t+v_i)\) fixes the test to be eliminated and
leaves the earlier increments unchanged. Upon duplication the surviving copies of a
form of relative slope \(b_j\) have arguments
\[
y+b_j t+\sum_{\ell\le i}\omega_\ell(b_j-b_\ell)v_\ell .
\]
This includes \(b_j=0\) for the tested input. For each of the first two steps we use
the Cauchy--Schwarz argument for \eqref{eq:m13} after rescaling the direction of
duplication by the nonzero constant \(-b_i\). A nonzero relative slope survives each
of these steps. Since the base and its single-increment copies bound the increments,
the support boxes are bounded independently of \(D_0,u\). In the new distinguished
copy we clip only \(R\) at height \(B_i\) and divide it by \(B_i\), leaving \(g\)
intact. The error is again \(O(1/B_i)\).

Writing \(T_0(u)\) for the initial supremum and \(T_i(u)\), \(i=1,2\), for the
successive suprema, we retain the copies of the tested input just constructed and
allow arbitrary bounded tests on the other surviving forms with their fixed
support bounds. We obtain
\begin{equation}
\tag{19}\label{eq:m19}
 T_{i-1}(u)^2\lesssim B_i T_i(u)+B_i^{-1}\quad (i=1,2).
\end{equation}
A countable family of step tests again suffices, since only the factor at the original
base can be unbounded and each free test has a nonzero \(t\) coefficient. We use the
same heights for all shifts. After two doublings the four copies at
\(y+\omega_1 h_1+\omega_2 h_2\), \(h_i=-b_i v_i\), carry
\[
R_\omega(\cdot)\,g(\cdot+a u)
\]
with the usual conjugations \({\cal C}^{|\omega|}\).
Writing \(C_B R=R\min(1,B/|R|)\), with zero sent to zero, we have
\[
R_{00}=R,\qquad R_{10}=R_{11}=C_{B_1}R/B_1,\qquad
R_{01}=C_{B_2}R/B_2 .
\]
The last three are bounded by one. All four are supported in
\([0,1)\) and independent of \(u\).

For the last test we work at fixed \(z=y+b_3 t\) and \(h_1,h_2\). All copies of this
test are then independent of \(t\). We apply Cauchy--Schwarz in \(z,h_1,h_2\) on their
bounded effective domain and change the inner variable from \(t\) to \(y\). The inner
integral is now independent of \(z\), giving
\begin{equation}
\tag{20}\label{eq:m20}
 T_2(u)^2\lesssim
   \int_{\mathbb R^2}
    \left|\int \prod_{\omega\in\{0,1\}^2}{\cal C}^{|\omega|}
        [R_\omega(y+\omega\cdot h)g(y+\omega\cdot h+a u)]\,dy
    \right|^2dh_1\,dh_2 .
\end{equation}
Here the dot product involves only the first two increments.

By nonnegativity we may extend the shift integral on the right to the line. We expand
the square with second base \(y+h_3\) and substitute \(z'=y+a u\), giving an
independent base for the translated factors. For \(h=(h_1,h_2,h_3)\) we write
\[
A_R(h)=\int\prod_{\omega\in\{0,1\}^3}{\cal C}^{|\omega|}
R_{(\omega_1,\omega_2)}(y+\omega\cdot h)\,dy .
\]
We denote by \(A_g\) the analogous expression with every function replaced by \(g\).
We can thus bound \(\mathbb E_u T_2(u)^2\) by a constant times
\[
D_0^{-1}\int_{[-1,1]^3}|A_R(h) A_g(h)|\,dh
                    \lesssim \left(\int |A_R(h)|^2\,dh\right)^{1/2},
\]
since \(|A_g|\le D_0\) and the support of \(A_R\) gives the indicated restriction.

Expanding \(\int |A_R|^2\) with second base \(y+h_4\) gives a four-dimensional mixed
cube. The only possibly unbounded vertices are \(y,y+h_3,y+h_4,y+h_3+h_4\). We leave
the first unchanged and clip the other three at a common height \(B\ge1\). The
resulting error is \(O(1/B)\).

Indeed, \(h_1,h_2\) range over a fixed bounded box. With one tail vertex fixed, two
of the other vertices of the parallelogram are independent variables and the third is
their signed sum plus a constant. By convolution and Cauchy--Schwarz the integral of
the absolute product is bounded by two square norms and one absolute integral, each
at most one. Integrating the absolute value of the tail and telescoping give the
error bound and justify the preceding expansions by absolute integrability. The
clipped term is at most \(B^3 D(R)\). Optimization and the
preceding estimate now give
\begin{equation}
\tag{21}\label{eq:m21}
 \int |A_R|^2\lesssim D(R)^{1/4},
        \qquad \mathbb E_u T_2(u)\lesssim D(R)^{1/16}.
\end{equation}
The bound is uniform in \(B_1,B_2\). Taking expectations in \eqref{eq:m19} and
applying Cauchy--Schwarz on the left, we may therefore optimize first in \(B_2\) and
then in \(B_1\). This gives \(\mathbb E T_0\lesssim D(R)^{1/256}\), with the zero
cases following by limits. The inverse estimate \eqref{eq:m11} proves \eqref{eq:m18}.

\section{Nested fits and the three precisions}\label{sec:main5}

Each of the six pairs meets \(0,4,1\). Since a more accurate fit can leave a larger
pointwise residual, we use the progression test on the more accurately fitted member
of each pair and a pointwise bound on the other.

We assume for now that the original inputs are bounded by one. For \(0<d<1/2\)
our choices are
\begin{equation}
\tag{22}\label{eq:m22}
 \begin{gathered}
k_1=0,\quad k_2=4,\quad k_3=1,\qquad
A_m=2^{24m}\ (0\le m\le3),\quad E=A_3,\\
 \delta_m=d^{A_m},\qquad \eta_m=d^{3(A_{m-1}+2)}\quad(1\le m\le3).
 \end{gathered}
\end{equation}
Here \(E=2^{72}\). We leave position 3 unchanged.

\paragraph{Inherited columns.}\label{tool:insert}
On each cell use the augmented space with norm \(\|\cdot\|_I\), scalar insertion
\(\iota\) (zero private coordinates) and scalar extraction \(\pi\).
Project onto constant linear combinations of \((\phi_v,\omega_v e_v)\), with
\(|\phi_v|\le1,\ 0<\omega_v\le1\) and mutually orthogonal private unit directions, orthogonal to the scalar part.
Inheriting columns and refitting on children make the direct sums \(\Pi_s\) nested.
This works also on unused branches. A size bound \(D\ge2\) bounds both the path count
and reciprocal weights. By contraction on the private coordinates the coefficient norm
is at most \(D\) times the input norm (just the input norm for unit weights).

If an augmented residual has physical part \(R\) and vanishes in a fresh direction,
adding \((\phi,\omega e_v)\) decreases the squared error by at least
\[
                 |\fint_I R\overline\phi|^2/(1+\omega^2).
\]
Indeed, subtracting the old projection of the column preserves its pairing with the
residual and leaves squared norm at most \(1+\omega^2\). On a finer partition sum
the gains with the cell lengths as weights. Jensen's inequality gives at least
\(|I|\) times the same bound for the coarse average, with the target held fixed.

\paragraph{Fits on a segment.}
For \(f=f_{k_m}\) keep the target \(Z=\iota f\) throughout the segment. On \(J\)
refit the inherited list even without insertion and let \(R_J\) be \(f\) minus
the physical projection. While \(Q_{k_m}(R_J;J)>\delta_m\), insert a column
from \eqref{eq:m15} with unit private weight in a fresh direction and refit.
The gain above is at least \(\delta_m^2/(2C_2^2)\), so this terminates.
Pass the final list to the children within the segment.

We write \(Z_J^*\) for the final augmented projection. For every ancestor \(B\) in
the same segment we have
\begin{equation}
\tag{23}\label{eq:m23}
 \int_J |Z_J^*-Z_B^*|^2
       =\int_J\left(|Z-Z_B^*|^2-|Z-Z_J^*|^2\right).
\end{equation}
Indeed the restricted old projection lies in the new space. Orthogonality gives
\eqref{eq:m23} and bounds the integrated error by \(|J|\), so \(\|R_J\|_J\le1\).
Unit private weights bound the coefficient norm by one.

To limit the number of inherited columns we divide the tree into segments, completing
it to the desired depth with zero weights. On each path the segment ends at the first
cell where the cumulative number of insertions for any input reaches or exceeds its
threshold \(\lceil 64 C_2^2\delta_m^{-2}\rceil\), or at the last depth. This cell and
all its insertions belong to the segment. Its children start new
segments with empty lists.

On a segment rooted at \(V\), the lengths of insertion cells for the input of index
\(m\), counted with multiplicity, sum to at most \(2 C_2^2\delta_m^{-2}|V|\). The
integrated decreases telescope across refinements and insertions, since refitting
cannot increase the total error. Thus the new roots for all three stopping conditions
have total length at most \(3|V|/32\). All segment root lengths sum to at most twice
the initial root length. The same decrease bounds the number of insertions on the last
cell alone. Together with the stopping threshold and the coefficient estimate this
yields, for the column count and the residual along each path in the segment,
\begin{equation}
\tag{24}\label{eq:m24}
 K_m\le C\delta_m^{-2},\qquad
       |R_{k_m,J}|\le 1+\sqrt{K_m}\lesssim d^{-A_m}.
\end{equation}
We include the position in the subscript of \(R\) when necessary.

On every subroot the physical residual satisfies the second test in \eqref{eq:m5} with
\(M_0=1\). This follows by summing \eqref{eq:m23} over refining cuts. The squared norm
of each jump is bounded by the corresponding integrated decrease in error. Each
single-generation decrease is counted at most \(m\) times for intervals of
multiplicity \(m\). The projections remain constant beyond the
terminal cell on each branch.

For the first test coalesce the rows on or below each terminal cell into one
Hilbert-valued row decided there. Continuation preserves the values and taking the
direct sum preserves the squared Bessel bound. Apply \eqref{eq:R} on the subroot
with its possibly nonempty inherited list and include \(f\) by the triangle inequality.
This gives \(M_0\lesssim1+\log^{3/2}(2+K_m)\) without any chart hypothesis.

\section{First exceptional shifts over a descendant tree}\label{sec:main6}

To avoid summing \eqref{eq:m18} over depths, we stop at the first failure and
use the decrease in projection error to compare each test with those on a cut.
We fix a larger cell \(I\) in one segment and consider one fitted input, suppressing
the index \(m\) on \(R,\delta,\eta\). Throughout the descendant tree in this segment
the multiplier is the same function \(g(y+a u)\), with \(|g|\le1_I\) and the shift
average as in \eqref{eq:m18}. A fixed linear modulation has no effect on the test. We
write \(X_J=R_J g(\cdot+a u)\).

We denote by \(E_J\) the event that \(J\) is the first cell on its path from \(I\) for
which \(T_k(X_J;J)>\eta\), and put \(\mu_J=\Pr(E_J)\). Disjointness along paths and
\eqref{eq:m18} give, respectively,
\[
         \sum_{J\ni y}\mu_J\le1,\qquad
         \mu_J\lesssim\delta^\beta/\eta .
\]
For the expected total length of the first exceptional cells we claim that
\begin{equation}
\tag{25}\label{eq:m25}
 \sum_{J\subseteq I}|J|\mu_J
            \lesssim \eta^{-1}\delta^{\beta/4}|I|
            \lesssim d^{55}|I| .
\end{equation}
We use the probabilities themselves to choose the cuts. With
\(\lambda=\delta^{\beta/2}\) and \(d\) sufficiently small, we have
\(\mu_J\le\lambda\) since \(A_m\beta-3(A_{m-1}+2)>A_m\beta/2\).
Starting at the larger cell, we
divide the tree into pieces. Along each branch a piece ends at the first cell where
the sum of the \(\mu_J\)'s from the root of the piece reaches \(\lambda\), or at a
terminal cell of the segment. We include this last cell and start new pieces at its
children, if any. The mass of each path in a piece is at most \(2\lambda\), and the
path bound gives a total root length at most \((1+1/\lambda)|I|\). No projection
changes at these cuts.

For each \(J\) we use \eqref{eq:m17} with the partition into terminal descendants
\(L'\) in the same piece, taking \(Y_{L'}=X_{L'}\). We integrate over \(E_J\) and sum.
At a given terminal cell the ancestor events in the piece are disjoint, so we need the
terminal test only once. By \eqref{eq:m18} all these tests contribute at most
\(C\delta^\beta(1+1/\lambda)|I|\). Since the shifted multiplier is common to both
cells, the replacement errors contribute at most
\[
C\sum_{J,L'\subseteq J}\mu_J\int_{L'}|R_J-R_{L'}|,
\]
where both cells belong to the same piece. By the path bound the measure in this sum
has mass at most \(|I|\). The corresponding sum of squared differences is at most
\(2\lambda|I|\). Indeed, by \eqref{eq:m23} the unweighted sum for each \(J\) is
bounded by the drop in error from \(J\) to the cut. The coefficient of each
single-generation drop is bounded by the preceding path mass in its piece, hence by
\(2\lambda\). The unweighted drops sum to at most \(|I|\). Cauchy--Schwarz therefore
bounds the replacement error by \(O(\sqrt\lambda |I|)\).

The left side of \eqref{eq:m17} after integration and summation dominates
\(\eta\sum_J |J|\mu_J\). Combining the two bounds gives the first inequality of
\eqref{eq:m25}. The second follows from
\[
A_m\beta/4-3(A_{m-1}+2)=61A_{m-1}-6\ge55 .
\]

Use a separate \(g_j\) with \(|g_j|\le 1_I\) and a nonzero slope difference \(a_j\) in each slot, including 3. The multiplier is \(e(\alpha_j y)g_j(y+a_j u)\), fixed across descendants for each \(u\). For each \(u\) remove the maximal roots
among first failures for the three fits, together with their subtrees. By
\eqref{eq:m25} their expected total length is \(O(d^{55}|I|)\) by subadditivity.

On retained cells test the more precise member \(m\) of each pair, taking site 3
as least precise. By \eqref{eq:m16} and \eqref{eq:m24} the pair norm is
\(O(d^{-A_{m-1}}\eta_m^{1/3})=O(d^2)\) since \(3(A_{m-1}+2)/3-A_{m-1}=2\).
Throughout the segment, including removed subtrees, the multipliers are fixed for this shift. Both tests therefore persist on
each subroot, the square means are at most one and \eqref{eq:m24} supplies the
\(5/2\) bounds. Thus \eqref{eq:m7} costs \(O(d^{b_{\rm pair}}|I|)\) on retained cells.

On each removed root \(W\), \eqref{eq:1} gives \(U\lesssim1\).
For \(d<1/4\) take \(t=\sqrt d\), so \(L(d)\le2L(t)\). Multiplying all slots by
\(d^{1/4}\) gives pair norms \(O(t)\), hence a deterministic cost for the original
sum of \(O(d^{-1+b_{\rm pair}/2}|W|)\) by homogeneity.
Summing and averaging now costs \(O(d^{55}d^{-1+b_{\rm pair}/2}|I|)\).
For \(d\) bounded away from zero the homogeneous estimate at \(t=1/4\) on the
whole tree suffices. Writing \(X_J\) for the four inputs gives
\begin{equation}
\tag{26}\label{eq:m26}
 \mathbb E_u\sum_{J\subseteq I}|J|\,|H_J^S(X_J)|
       \lesssim (d^{b_{\rm pair}}+d^{54+b_{\rm pair}/2})|I|
       \lesssim d^{b_{\rm pair}}|I| .
\end{equation}
The weights belong to the smaller cells and satisfy \eqref{eq:m3}. The estimate is
uniform in the modulation frequencies and is unaffected by a common shear of the
integration variables.

\section{The square anchored at the middle site}\label{sec:main7}

We allow any anchor \(i\) for the later tail estimates. Kernel factors of modulus
at most one realize sums of absolute cell forms. Write \(x\) for the anchor,
\(a_j=j-i\) and \(w_I\) for the sheared weight. The other four inputs give
\[
 \Phi_I(f)(x)=r_I^{-1}\int w_I(x,t)\prod_{j\ne i}f_j(x+a_jt)\,dt .
\]
It is supported on \(I\), and integration against \(f_i\) gives \(|I|H_I^{[5]}\).

Only nested intervals contribute to the square of the sum. For \(J\subseteq I\) we
write the two times in the inner product as \(t\) on the smaller cell and \(t+u\) on
the larger one. The smaller inputs \(Y_{j,J}\) may depend on \(J\), while at \(I\) we
keep the original inputs. We claim that for fixed \(I\),
\begin{equation}
\tag{27}\label{eq:m27}
 \sum_{J\subseteq I}|\langle\Phi_J(Y_J),\Phi_I(f)\rangle|
  \lesssim\sum_\nu c_\nu\,\mathbb E_{|u|\le C_4r_I}
     \sum_{J\subseteq I}|J|\,|H_J^{[5]\setminus\{i\}}(X_J)|,
\end{equation}
where the form on the right is in sheared coordinates and
\[
X_{j,J}(y)=e(\alpha_{j,\nu}y)\,Y_{j,J}(y)\,
                          \overline{(1_I f_j)(y+a_j u)} .
\]
On the right we may restrict the variable \(y\) of every input to \(I\). To preserve
the fiber cancellations on every smaller cell we expand only the larger weight. By
support the larger inputs may first be restricted to \(I\), and both times have
magnitude at most \(r_I\). For fixed \(u\) we expand \(\overline{w_I(x,t+u)}\) in a
Fourier series on a fixed large box in \(((x-\inf I)/r_I,t/r_I)\), after
multiplication by a smooth cutoff equal to one on every smaller support. Four
integrations by parts give an absolutely summable majorant \(c_\nu\)
uniform in \(I,u\).

Each character is a scalar times modulations in two distinct remaining sites. The
frequencies are independent of \(J\). The factor \(r_I^{-1}\) gives the normalized
shift average up to a constant, while \(r_J^{-1}\) leaves exactly the factor \(|J|\)
in front of the normalized cell form. The smaller weight has remained
unchanged throughout.

We first recover the square-root bound. For fixed inputs with \(\|f_j\|_{4,I}\le1\)
for \(j\ne i\) on each summation cell we set \(Y_{j,J}=f_j\). Then \eqref{eq:m4} and
H\"older's inequality in the shift bound the left side of \eqref{eq:m27} by \(C|I|\).
Indeed, for each input we have
\[
        \mathbb E_u\|1_I X_j\|_4^4
         \lesssim r_I^{-1}\left(\int_I |f_j|^4\right)^2\le |I|
\]
up to an absolute constant, since \(a_j\ne0\). Summing over the larger cells in
all nested pairs gives
\begin{equation}
\tag{28}\label{eq:m28}
 \left\|\sum_I\Phi_I(f)\right\|_2\lesssim\sqrt{n|V|},
 \qquad \sum_I |I|\,|H_I^{[5]}(f)|
        \lesssim\sqrt{n|V|}\,\|1_V f_i\|_2 .
\end{equation}
For the second inequality we choose the phases realizing the cell moduli before
applying the first. Both estimates hold for arbitrary subsets of cells.

To improve this bound we return to \(i=2\) and a segment \(V\) from
Section~\ref{sec:main5}, with the original inputs bounded by one. On the smaller cell
alone we set \(Y_{j,J}=R_{j,J}\) at the three fitted positions and \(Y_{3,J}=f_3\). At
depth \(s\) of the segment we write
\[
A_s'=\sum_{s(I)=s}\Phi_I(f),\qquad
B_s'=\sum_{s(J)=s}\Phi_J(Y_J),\qquad
D_s'=A_s'-B_s' .
\]
Empty depths contribute zero. By \eqref{eq:m26}--\eqref{eq:m27}, summation over
the larger cells gives
\begin{equation}
\tag{29}\label{eq:m29}
 \left|\sum_{r\le s}\langle B_s',A_r'\rangle\right|
             \lesssim n(d^{b_{\rm pair}}+d^{54})|V|.
\end{equation}
Even on the diagonal the two factors have different inputs. We insert this asymmetric
pairing into the original square by writing
\begin{equation}
\tag{30}\label{eq:m30}
 \begin{aligned}
 \left\|\sum_s A_s'\right\|_2^2
    &=2\operatorname{Re}\sum_{r\le s}\langle A_s',A_r'\rangle
                     -\sum_s\|A_s'\|_2^2\\
    &\le 2\left|\sum_{r\le s}\langle B_s',A_r'\rangle\right|
       +2\left|\sum_{r\le s}\langle D_s',A_r'\rangle\right| .
 \end{aligned}
\end{equation}
We retain the ordering of the depths in the last term. Replacing only one factor
permits the use of \eqref{eq:m26} despite the large suprema in \eqref{eq:m24}.

\section{The cost of the predictions}\label{sec:main8}

Every term in \(D_s'\) contains a fitted column. Separating this column reduces a dual
pairing to a four-input form. To allow for the triangular restriction later, we show
that for all \(|\theta_s|\le1\),
\begin{equation}
\tag{31}\label{eq:m31}
 \left\|\sum_s\theta_s D_s'\right\|_2
                \lesssim d^{-6E}n^{1/4}|V|^{1/2}.
\end{equation}
The columns are fixed once introduced, so we group the summands by the tuple of
columns they involve. The expansion of the difference of products uses nonempty
subsets of the three predictions, with the original inputs at the other sites.
Expanding each prediction in its inherited columns gives coefficients
of modulus at most one.

Columns occurring together have comparable birth cells. If \(W\) is the deepest of
these, the columns and the other original inputs are fixed and bounded by one
throughout \(W\). We denote the row sum for this tuple, including its bounded cell
coefficients, by \(Z_W\), distinguishing tuples even at the same \(W\).

Only one row per depth can contribute at a point, so \(\|Z_W\|_\infty\lesssim n\). At
a lower exponent we have the uniform bound
\begin{equation}
\tag{32}\label{eq:m32}
 \|Z_W\|_{3/2}\lesssim |W|^{2/3}.
\end{equation}
The point is that after separation the anchor can serve as a fourth input. We pair
against an arbitrary \(L^3\) function at the anchor, restricted to \(W\), and use
\eqref{eq:m15} on a column born on \(W\). For fixed \(w\) we multiply each remaining
input by a bounded translate of a test, the same on every descendant. We may restrict
all four inputs to \(W\). The kernel still cancels along every surviving fiber. We
apply \eqref{eq:m4} with exponents \(3,9/2,9/2,9/2\) and integrate in \(w\) against a
measure of bounded mass. Three factors contribute \(|W|^{3(2/9)}\), and the fourth
gives the norm of the dual test. This proves \eqref{eq:m32} for any subset of the
cells where the tuple occurs.

Interpolating, or simply integrating \(|Z_W|^2\le \|Z_W\|_\infty^{1/2}|Z_W|^{3/2}\),
we obtain \(\|Z_W\|_2\lesssim n^{1/4}|W|^{1/2}\).

The number of such \(W\)'s containing a given point, counted with multiplicity, is at
most \(\prod_{m=1}^3(1+K_m)\lesssim d^{-6E}\). Indeed, each tuple occurs on the path
at its deepest birth. In particular \(\sum_W |W|\lesssim d^{-6E}|V|\). Pointwise
Cauchy--Schwarz over the tuples followed by integration proves \eqref{eq:m31}.

We now use the freedom in the depth coefficients to handle the triangular restriction.
For two Hilbert space sequences \(U_s,V_r\) of length \(n\) we write
\(\mathcal B(U)=\sup_{|\theta_s|\le1}\|\sum_s\theta_s U_s\|\). Then
\begin{equation}
\tag{33}\label{eq:m33}
 \left|\sum_{r\le s}\langle U_s,V_r\rangle\right|
       \lesssim \log(2+n)\,\mathcal B(U)\mathcal B(V).
\end{equation}
The logarithm counts the possible lengths of the smallest binary interval containing a
pair of indices. After extension by zeros to a power of two, each strictly ordered
pair belongs to just one such interval, with \(r\) in its left half and \(s\) in its
right. For a fixed length we give the intervals independent signs, the same on both
halves. The expected pairing of the signed totals equals the sum of the pairings of
the corresponding half sums and is bounded by the product on the right. Common signs
on singletons give the diagonal. Summation over lengths proves the assertion.

Combining \eqref{eq:m33} with \eqref{eq:m31} and \eqref{eq:m28}, we conclude that
\begin{equation}
\tag{34}\label{eq:m34}
 \left|\sum_{r\le s}\langle D_s',A_r'\rangle\right|
          \lesssim \log(2+n)\, d^{-6E} n^{3/4}|V| .
\end{equation}

\section{Choice of parameters and global estimates}\label{sec:main9}

The triangular estimate allows increasing precision with the number of scales. Take
\[
  \gamma=\frac{1}{100E},\qquad d=n^{-\gamma},\qquad
  \kappa=\frac{\gamma b_{\rm pair}}{2}.
\]
We may assume \(n\) is sufficiently large, since \eqref{eq:m28} covers any fixed
initial range. The removed term \(nd^{54}=n^{1-54\gamma}\) also equals
\(n^{1+\xi}d^{55}\) at \(\xi=\gamma\). Combining \eqref{eq:m29}--\eqref{eq:m30}
with \eqref{eq:m34}, we obtain
\begin{equation}
\tag{35}\label{eq:m35}
 \left\|\sum_s A_s'\right\|_2^2
 \lesssim |V|\left(
n^{1-\gamma b_{\rm pair}}+n^{1-54\gamma}
          +\log(2+n)n^{3/4+6/100}\right)
 \lesssim |V| n^{1-2\kappa}.
\end{equation}

Indeed both \(1-54\gamma\) and \(3/4+6E\gamma\) are strictly below
\(1-2\kappa=1-\gamma b_{\rm pair}\), leaving room for the logarithm.

Pair with \(f_2\) using phases realizing the cell moduli. Summing segment
lengths gives \(C n^{1/2-\kappa}|V|\) on the tree for inputs bounded by one.

We pass to inputs of normalized \(L^{9/2}\) norm at most one on every tree cell,
including the root. Radial clipping of all five inputs at \(B=n^{4\kappa/25}\) gives a
contribution at most \(C B^5 n^{1/2-\kappa}|V|\) from the clipped functions. On the
root each tail has normalized square norm at most \(B^{-5/4}\), by integrating
\(|f|^{9/2}\). Telescoping the product brings in one tail at a time. We can use that
tail as the anchor in \eqref{eq:m28}, since the other local fourth norms are at most
one. The two bounds balance at the chosen height and give
\[
          \sum_I |I|\,|H_I^{[5]}(f)|\lesssim n^{1/2-\kappa/5}|V| .
\]
The saving is
\[
 \begin{aligned}
 \kappa-5(4\kappa/25)&=\tfrac54(4\kappa/25)=\kappa/5
       =\frac{10^{-14}}{1000\cdot 2^{72}}\\
       &=\frac{1}{472236648286964521369600000000000000000}>10^{-40}.
 \end{aligned}
\]

Apply the stopping lemma of Section~\ref{sec:main2} from each maximal cell with
\((s,T)=(5,20)\) and densities \(|f_j|^{9/2}\). Divide by \(20^{2/9}\) times the
top norms, omitting zero contributions. Charge each top to its disjoint remainder
of relative length at least \(3/4\). H\"older and the maximal theorem at \(10/9\) give
\begin{equation}
\tag{36}\label{eq:m36}
 \sum_I |I|\,|H_I^{[5]}(f)|\lesssim n^{1/2-c}
               \int\prod_{j=0}^4 M_{9/2} f_j
        \lesssim n^{1/2-c}\prod_{j=0}^4\|f_j\|_5 .
\end{equation}
The estimate is uniform in the grid and the number of cells per depth. Exhaustion by
finite collections therefore gives the same bound on infinite spatial grids with
finitely many depths.

\subsection{The kernel on the line}

To recover the Hilbert kernel up to sign and an integrable error, we use one
directional derivative for each fiber. We take \(\psi\) to be a smooth probability
bump near \(1/2\) and \(\phi(T)\) to be \(T^4/24\) times an even smooth compactly
supported cutoff equal to one near zero. Our weight is
\[
w(X,T)=\prod_{j=0}^4(\partial_T-j\partial_X)[\psi(X)\phi(T)] .
\]
With sufficiently small supports all \(X+jT\) lie strictly inside \((0,1)\). The bumps
of Section~\ref{sec:D2.5} give the required derivative bounds, and integrating the
corresponding derivative along each fiber gives \eqref{eq:m3}.

At length \(r\) we use the weight \(w((x-\inf I)/r,t/r)\). We average \(\sum |I|H_I^{[5]}\)
over spatial translations uniform modulo the largest length in the finite dyadic
range. This gives uniform translation modulo each length. Integration in \(X\)
annihilates every term containing an \(X\)-derivative, leaving at length \(r\) the
kernel \(r^{-1}\phi^{(5)}(t/r)\).

To integrate lengths against \(dr/r\) on \([\varepsilon,R]\) we average over a common
dilation in \([1,2)\) with logarithmic measure and sum the dyadic lengths in range.
This requires at most \(2+\log_2(R/\varepsilon)\) depths and yields the kernel
\[
  \int_\varepsilon^R r^{-1}\phi^{(5)}(t/r)\,\frac{dr}{r}
       =\frac{\phi^{(4)}(t/\varepsilon)-\phi^{(4)}(t/R)}{t}.
\]
The difference from \(-1_{\varepsilon<|t|<R}/t\) has uniformly bounded absolute
integral, since \((\phi^{(4)}(z)-1_{|z|<1})/z\) is integrable at both ends.
H\"older's inequality and \eqref{eq:m36} thus prove \eqref{eq:m1} for
\(\log(R/\varepsilon)\ge1\). For shorter truncations the absolute integral estimate
with factor \(2\log(R/\varepsilon)\) suffices. These identities follow first by
Fubini for bounded compactly supported inputs and then by density
at fixed truncations.

\subsection{The circle}

Apply \eqref{eq:m1} at fixed truncations to \(1_{[-T,T]}F_j\), divide by
\(2T\) and let \(T\to\infty\). The boundary loss is at most \(8|t|\) in length,
so periodic averaging gives the circle correlation and norms.

Put \(A(t)=\int_{\mathbb T}\prod F_j(x+jt)\,dx\), \(\mathcal F=\prod_j\|F_j\|_5\).
H\"older gives \(\|A\|_\infty\le\mathcal F\), and \(\|A'\|_\infty\lesssim N\mathcal F\)
for \(N\ge2\). Indeed, with \(m=\lfloor10N\rfloor\) and \(z=e(t)\),
\(z^m A(t)\) is a polynomial of degree at most \(2m\). The maximum principle
for it and its reversed polynomial bounds it by \((1+1/m)^{2m}\mathcal F\)
on \(|z|\le1+1/m\), so Cauchy's estimate on circles of radius \(1/m\) suffices.
Passing from \(1/N,1\) to the symmetric principal value costs \(O(\mathcal F)\).
Near zero use \(A(t)-A(-t)=O(Nt\mathcal F)\). At infinity integrate by parts
using its mean zero and a primitive bounded by \(2\mathcal F\).

On \(\sum k_j=0\) the frequency is \(\sum j k_j=k_3-k_1-2(k_0-k_4)\). By the finite
Fourier expansion and the identity
\(\operatorname{pv}\int_{\mathbb R}e(st)\,dt/t=i\pi\operatorname{sgn}(s)\), the
principal value equals \(i\pi\) times the sum in \eqref{eq:m2}. The scalar identity
follows by damping on \(t>0\) by \(e^{-\delta t}\). Differentiation in \(s\)
and the value at zero give \(2i\arctan(2\pi s/\delta)\) for the damped symmetric
integral. For \(s\ne0\) the tail past \(T\) is \(O(1/(|s|T))\) uniformly by
integration by parts, justifying \(\delta\downarrow0\). For \(N<2\) there are
only boundedly many Fourier terms and H\"older suffices. This proves \eqref{eq:m2}.

\section{The exponent in the four-input estimate}\label{sec:main10}

In the projected estimate \eqref{eq:A4} take \(\theta=1/2\), \(h=e^{-2\sqrt k}\)
and \(P=\lceil h^{-\alpha}\rceil\) pads. In \eqref{eq:A37} we have
\(2+K_{\rm blk}\le P^{1000}\), \(W\le P^{10^6}\) by \S\S\ref{sec:A7.2},
\ref{sec:cost} and \ref{sec:A11.3}. The coupled loss beyond \(P^{-1/2}\)
is \(G_0(2+K_{\rm blk})^{11(Q-2)}\) with \(G_0=P^{o(1)}\). Take
\[
       \alpha=10^{-10},\qquad Q=2+10^{-8}.
\]
Then \(2\cdot 10^6\alpha<1/200\) and \(11\cdot1000(Q-2)<1/8\), so
\S\ref{sec:A12} gives \(\sigma=\min(1/400,\alpha/8)=\alpha/8\) for every
fixed budget exponent. Absorption at this \(Q\) leaves all \(2<q<3\)
available in \eqref{eq:m4}.

After absorption, \(k=\lfloor\log(1/d)/8\rfloor^2\) gives the exponent
\(\sigma/4>10^{-14}=b_{\rm pair}\) in the small-parameter argument of \S\ref{sec:3.4}.

\section{Limits of the argument}\label{sec:limits}

\subsection{The remaining outer square}
Before choosing \(d\), \eqref{eq:m29}, \eqref{eq:m30} and \eqref{eq:m34} give
\[
 |V|^{-1}\left\|\sum_s A_s'\right\|_2^2
 \lesssim n(d^{b_{\rm pair}}+d^{54})
                   +\log(2+n)\,n^{3/4}d^{-6E}.
\]
The first factor \(n\) counts the larger depths. In the last term the factor
\(n^{1/4}\) comes from interpolating the \(L^{3/2}\) estimate for a fixed tuple with
the bound of one summand per depth in \(L^\infty\). The remaining \(n^{1/2}\) comes
from the original row sum. Even at fixed precision this upper bound grows. Decreasing
\(d\) improves the residual term but increases the number of tuples. Uniform \(O(1)\)
boundedness remains open. The losses in this argument give no growing lower
bound for the signed form.

The estimates depend on the asymmetry of the pairing in \eqref{eq:m30}. If we also
changed the larger input in \eqref{eq:m27}, the shifted multiplier could have the
large supremum allowed by \eqref{eq:m24}. Both the contraction in \eqref{eq:m5} and
the gain in \eqref{eq:m18} would then depend on that supremum.

\subsection{Polynomial dependence on the test level}
To see why the test level matters, suppose an approximation of accuracy \(\delta\)
gave an error \(O(\delta^a\sqrt n)\), \(a>0\), and an expansion cost bounded by
\(\exp(C(1+\log(1/\delta))^p)\) for \(p>1\). To obtain a fixed power saving from the
error estimate we would need \(\delta\le n^{-c_1}\) for some \(c_1>0\). At that
precision the bound on the expansion grows faster than every power of \(n\). Balancing
the estimates would allow a gain of order \(\exp(-c_2(\log n)^{1/p})\)
relative to \(\sqrt n\).

The progression tests avoid this loss. The inverse estimate \eqref{eq:m11} gives a
power of the threshold, and the translation in \eqref{eq:m15} has bounded mass
independently of the depth.

\subsection{A single substitution at an interior site}\label{sec:direct}
The extra doublings in Section~\ref{sec:main3} address an obstruction at the interior
sites. With the distinguished vertex \(y\) fixed, we ask whether a single linear
substitution into the plane with coordinates \((y,t)\) can make every other cube
vertex constant or a function of just one of \(y+(j-k)t\), \(j\ne k\). We allow fixed
complementary parameters and arbitrary real rescalings.

Writing \(S_k=\{j-k:0\le j\le4,\ j\ne k\}\), we may express the linear parts of the
four singleton images as \((x_i,d_i x_i)\), with \(d_i\in S_k\) and \(x_i=0\) allowed.
The image at a subset \(A\) of size \(|A|\ge2\) then has linear part
\[
 \left(\sum_{i\in A}x_i-(|A|-1),\,\sum_{i\in A}d_i x_i\right).
\]
For each such \(A\) at least one \(b\in S_k\) must therefore satisfy
\[
             \sum_{i\in A}(b-d_i)x_i=b(|A|-1).
\]
For \(k=1,2,3\) the resulting disjunctions are inconsistent. For the elimination in
the table we sort the singleton slopes by symmetry of the increments, leaving \(35\)
lists. The traversal visits pairs, triples and the full set in that order,
lexicographically within each size. It considers the values of \(b\) in increasing
order and eliminates the existing pivots in order of insertion. The leftmost remaining
nonzero variable coefficient determines the next pivot. A contradiction ends the
branch. If a row vanishes identically after elimination, every solution for any
remaining choice of \(b\) at that node already lies on the present branch, so those
choices may be omitted.

\begin{table}[htbp]
\centering
\caption{Nodes visited after each subset in the direct substitution test.}\label{tab:direct}
\smallskip
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{rrrrrrrrrrrrr}
\hline
\(k\) & Initial & 12 & 13 & 14 & 23 & 24 & 34 & 123 & 124 & 134 & 234 & 1234 \\
\hline
0 & 35 & 120 & 435 & 1615 & 4023 & 3395 & 900 & 150 & 35 & 28 & 25 & 2 \\
1 & 35 & 120 & 435 & 1615 & 4026 & 3389 & 896 & 117 & 31 & 25 & 23 & 0 \\
2 & 35 & 120 & 435 & 1615 & 4026 & 3306 & 770 & 53 & 16 & 13 & 10 & 0 \\
\hline
\end{tabular}
\end{table}

The initial column in Table~\ref{tab:direct} counts sorted singleton
lists. The later columns count visits, so two branches may represent
the same solution. Negating the slopes preserves feasibility but
reverses the order of the choices, which can change the visit counts.
Reflection gives feasibility for \(k=4\) and excludes \(k=3\).
The terminal visits for \(k=0,\ldots,4\) are \((2,0,0,0,2)\).
This obstruction concerns only a single substitution. The four
doublings change the list before the final map. Neither estimate in
Theorem~\ref{thm:main} depends on the elimination.

\paragraph{Scope of the finite checks.}
The program verifies the ranks, \eqref{eq:m14}, all sixteen images, final directions,
endpoint cubes, Table~\ref{tab:direct} and the two remaining terminal counts.
It checks rational exponents, binary covers for \(1\le n\le66\), three sample paths
and slope identities including tests of translations and the circle sign.
The analytic estimates, general tree arguments and limits are proved in the text.

\renewcommand{\thesection}{F\arabic{section}}
\setcounter{section}{0}
\section{Four slopes and comparison on a block}\label{app:F}
Use the local conventions of Section~\ref{sec:main2}. In increasing slope order
the cancellation vector \(\mathbf d=(d_j)_{j\in S}\) is as follows.
\[
\begin{array}{c|c}
 S & \mathbf d\\ \hline
 (0,1,2,3)&(-1,3,-3,1)\\
 (0,1,2,4)&(-3,8,-6,1)\\
 (0,1,3,4)&(-1,2,-2,1)
\end{array}
\]
In each row \(\sum_j d_j j^a=0\) for \(0\le a\le2\). Every \(d_j\) divides 24
and every slope difference divides 12. A shear translates slopes and time reversal
reflects them, preserving support and cancellation with fixed derivative losses.
Thus the three rows cover all four-subsets of \([5]\). Each contains slopes
0 and 1 for taking integer parts and absorbing characters.

\paragraph{The finite-depth constant.}
For \(2<q<3\) let \(C_N(q)\) be the least constant at least one for which
\begin{equation}
\tag{C}\label{eq:C}
 \sum_I |I|\,|H_I^S(f)|\le C_N(q)\int_{\mathbb R}\prod_{j\in S}M_q f_j
\end{equation}
for all fixed compactly supported \(L^q\) inputs, uniformly over finite collections
in \(N\) consecutive depths, lattices and kernels in the fixed class.
At each depth apply \eqref{eq:1} with four exponents \(q\), bound each local norm by
\(M_q f_j\) throughout its cell and sum over disjoint cells. Thus
\begin{equation}
\tag{A3}\label{eq:A3}
                  1\le C_N(q)\lesssim 1+N .
\end{equation}
We use the original \(N\) throughout the proof of the projected estimate.

\subsection{A comparison on a block of consecutive depths}\label{sec:A10}

We compare randomized functions on short pieces with fixed inputs at the original
depth range. The resulting power of the block length determines the choice of \(Q\).

\begin{comparison}
Let \(2<q<3\). Consider a finite dyadic tree piece with root \(J_0\), completed by leaves
which partition it. The nonleaf cells occupy at most \(K_{\rm blk}\) consecutive depths, and the leaves
are within that block or one step below. The summation cells are nonleaf cells and lie in the
original block of \(N\) consecutive depths. No such \(N\)-block constraint is needed for the
other cells of the piece. In each role let \(F_j\) be a Hilbert-valued function supported on
\(J_0\), with \(\|F_j\|_I\le s_j\) on each leaf. Let random scalar inputs \(f_j^\sigma\)
satisfy
\[
  (\mathbb E_\sigma |f_j^\sigma(y)|^a)^{1/a}\le C_a |F_j(y)|
\]
for each fixed finite moment used below. Fix the moment bounds \(C_4,C_8\) before choosing the block. The implied constant may depend on them and on the fixed kernel class. No independence between roles is required. For
arbitrary kernel signs of modulus at most one, possibly depending on \(\sigma\),
\begin{equation}
\tag{A33}\label{eq:A33}
  \begin{aligned}
     &\mathbb E_\sigma\left|\sum_I |I|\,\epsilon_I^\sigma H_I^S(f^\sigma)\right|\\
     &\qquad\le C_q(1+C_N(q))(1+\log(2+K_{\rm blk}))(2+K_{\rm blk})^{11(q-2)}
                   |J_0|\prod_j s_j .
    \end{aligned}
\end{equation}
\end{comparison}

\subsubsection{A maximal inequality with auxiliary variables}\label{sec:A10.1}

To apply the fixed-function estimate after randomization we need a maximal inequality in
which the spatial variable is outside the auxiliary norms. We give the argument,
starting with the weighted scalar inequality on the line. For \(p>1\) and a positive
locally integrable weight \(v\) with
\([v]_p=\sup_I(\operatorname{avg}_I v)(\operatorname{avg}_I
v^{-1/(p-1)})^{p-1}<\infty\), the maximal operator is bounded on \(L^p(v)\) with
constant depending only on \(p,[v]_p\).

Use the strong bound for interval averages in positive densities from
Appendix~\ref{app:R}. For \(\nu=v^{-1/(p-1)}\), viewed as a
density, the defining condition on the weight gives
\[
  (M f)^{p-1}
     \le [v]_p\,M_v\big((M_\nu(f/\nu))^{p-1}/v\big).
\]
Indeed, on each interval we have
\(\operatorname{avg} |f|=(\operatorname{avg}\nu)\operatorname{avg}_\nu
|f/\nu|\), and the last average is bounded throughout the interval by the corresponding
maximal function. Taking norms first in \(L^{p/(p-1)}(v)\) and then in \(L^p(\nu)\)
proves the weighted estimate.

To pass to mixed norms we need the change of exponent for families of pairs
\((u,w)\ge0\). If for some \(a>1\) the inequality \(\int u^a V\le C([V]_a)\int w^a V\)
holds for all such weights with locally bounded dependence on the weight constant, then
it holds for every \(p>1\) in place of \(a\).

In \(L^p(v)\) we majorize \(w\) by \(F=\sum_{j\ge0} M^j w/(2B)^j\), where
\(B\) is at least one and at least the operator norm. Then
\(\|F\|_{p,v}\le2\|w\|_{p,v}\) and \(MF\le2B F\). For a nonnegative dual
function \(g\) in \(L^{p/(p-1)}(v^{-1/(p-1)})\) we construct a majorant \(G'\) in the
same way. Direct substitution shows that the dual weight has finite defining constant.
For nonzero inputs both majorants are positive almost everywhere and \(V=G' F^{1-a}\)
has bounded \([V]_a\). Indeed, on each interval we bound the two averages in the
definition using the averages of \(G',F\) and their respective essential infima. The
maximal inequalities for the majorants bound the ratios of these averages to the
essential infima. H\"older's inequality gives
\[
  \int ug\le (\int u^a V)^{1/a}(\int G' F)^{1-1/a}
     \lesssim \int G'F\lesssim \|w\|_{p,v}\|g\|_{p/(p-1),v^{-1/(p-1)}} .
\]
In the middle inequality we used \(w\le F\). If the right input vanishes the original
estimate suffices. Truncation in the duality argument dispenses with any a priori norm
bound on the output.

For \(M\) we integrate the scalar estimate at exponent \(t>1\) over an
inner variable \(w'\). Applying the change of exponent to the pair of inner \(L^t\)
norms gives the estimate at exponent \(s>1\). We then integrate over the second variable
and change to exponent \(p>1\). With weight one this proves the mixed norm inequality in
the order \(L_y^p L_\gamma^s L_{w'}^t\) for arbitrary finite auxiliary measure spaces.
We may start with bounded compactly supported inputs and pass to the general case by
increasing truncations. Applied to \(|f|^q\) this gives the bound for \(M_q\) in this
order whenever all three exponents exceed \(q\).

\subsubsection{Two grids of variables}\label{sec:A10.2}

A zero size forces the input to vanish almost surely by the leaf and moment
bounds. Otherwise normalize all \(s_j\) to one by homogeneity.
Absorbing the absolute value in \eqref{eq:A33} into a common random sign
leaves an expected signed sum. We partition the possible tuples of depths of the four
leaves containing the points of a progression into rectangles. We distinguish the two
cases according to whether the smallest depth is attained more than once.

\begin{itemize}
\item If the minimum is repeated, we specify all roles attaining it at depth \(t\) and
require the remaining roles to be deeper. We designate two of the attaining roles
\(a,b'\).

\item For a unique minimum in role \(a\) we pad the range of leaf depths to a binary
interval of length at most \(4(K_{\rm blk}+1)\). In the smallest binary subinterval containing the
two smallest depths the minimum lies in the lower half. We specify the nonempty set of
other roles with depths in the upper half, requiring all remaining depths to lie
strictly above the interval. We designate a role \(b'\) from the upper half and denote
the lower endpoint of that half by \(t\).
\end{itemize}

For each length level and choice of roles there are \(O(K_{\rm blk}+1)\) positions, counting the
repeated minimum as one level. The leaf unions \(E_a\) at these positions are disjoint,
and so are the \(E_{b'}\). There are \(O(1+\log(2+K_{\rm blk}))\) levels. In each rectangle we
restrict the four inputs to the corresponding leaf unions. Only depths \(s<t\) can
contribute. Indeed, a selected leaf of depth at most \(t\) in a minimum role cannot meet
a nonleaf cell of depth \(\ge t\). The selected leaves have length \(\le r_t\) except
possibly in the role of the unique minimum. We call that role heavy and the others
regular.

We separate the integer and fractional parts at spacing \(\delta'=\beta_0 r_t\), where
the fixed constant \(\beta_0>0\) is sufficiently small for the support margin. Writing
\(y_0=\delta'(n_0+u'), y_1=\delta'(n_1+v')\) with \(u',v'\in[0,1)\), we have
\[
  n_j=(1-j)n_0+jn_1,\qquad w_j=(1-j)u'+jv',\qquad y_j=\delta'(n_j+w_j).
\]
For the fast variable we use the circle of length 16 with probability measure. We define
\(F_j^\sigma(n,w)\) there by the restricted value of \(f_j^\sigma(\delta'(n+w))\) for
\(w\in[0,1)\) in slots 0 and 1 and for \(w\in[-4,4]\) in the other two slots, with value
zero elsewhere. The progression integral on the circle in \(u',v'\) gives the preceding
parametrization up to the normalization \(16^2\), since the first two slots force the
indicated lifts.

We denote by \(e_j(n)\) the corresponding circle \(L^2\) norm with deterministic input
\(|F_j|1_{E_j}\). By Minkowski's inequality and the moment hypothesis the required
moment norms of \(\|F_j^\sigma(n,\cdot)\|_2\) are bounded by \(C_a e_j(n)\).

Replacing the kernel by its values at the integer centers
\((\delta'n_0,\delta'(n_1-n_0))\) introduces a total error of
\(O(|E_a|^{1/2}|E_{b'}|^{1/2})\) per rectangle. We give the estimate since we shall also
use it in the reverse direction. The error in the scaled kernel is \(O(\delta'/r_s)\).
On either support the slow indices lie in windows whose entire sampling intervals are
contained in \(I\) by the support margin and the choice of \(\beta_0\).

For any two slots the map to their integer indices is injective. Their two circle
coordinates have product Haar distribution, as follows by integrating characters and
using the nonzero determinant. Thus the pairwise \(L^2\) and absolute H\"older estimates
of \eqref{eq:1} hold on the product of the circle with local counting measure of
weight \(\delta'/r_s\), with factor \((\delta'/r_s)^2\) in the form. Each index ranges
over a support of \(O(r_s/\delta')\) points.

The masses \(m_{j,I}=\delta'\sum_{n\ {\mathrm{relevant}}} e_j(n)^2\) are
\(\lesssim |I|\) by bounded overlap and the leaf condition. At a fixed depth their sums
are \(\lesssim |E_j|\) since the mass on each selected leaf is at most its length. The
pairwise estimate and H\"older's inequality in the random variable therefore bound the
total error at depth \(s\) by \(C(\delta'/r_s)(\sum_I m_{a,I}\sum_I m_{b',I})^{1/2}\).
The geometric sum over \(s<t\) gives the claimed error. We also have
\(\delta'\sum_n e_j(n)^2\lesssim |E_j|\) and, in every regular slot,
\(e_j(n)\lesssim1\). Indeed the disjoint selected leaves meeting a sampling window have
total length \(O(\delta')+2r_t\) since at most two leaves overhang the window.

\subsubsection{Changing the fast variable}\label{sec:A10.3}

A quadratic modulation of the Fourier coefficients with a common parameter preserves the
sampled progression integral and gives a fourth moment estimate in each slot. At each
slow index we multiply the circle Fourier coefficient at integer \(m'\) by
\(e(\gamma (m')^2/d_j)\), where \(\gamma\) is uniform on \([0,24]\) and common to the
slots. We denote the transformed functions by \(G_j^{\gamma,\sigma}\). In the sampled
progression integral every surviving frequency tuple satisfies \(\sum m_j=\sum jm_j=0\).
The two vectors \((d_j)_j,(j d_j)_j\) span the solution space. The cancellations of
Appendix~\ref{app:F} therefore give \(\sum m_j^2/d_j=0\). Thus the product of the four
modulation factors is one. In each slot the transformation is unitary and
\[
  \mathbb E_\gamma\int |G_j^{\gamma,\sigma}(n,w)|^4\,dw
     \le 2\|F_j^\sigma(n,\cdot)\|_2^4
\]
for probability measure on the circle. Indeed, the two integrations equate the sums and
sums of squares of the two pairs of frequencies, so the pairs agree up to order. Here we
use that every entry of the vector divides 24. The invariance of the integral and the
fourth moment bound follow first for trigonometric polynomials and then by \(L^2\)
approximation, using the pair estimate for the progression integral and the fourth
moment estimate for differences.

If there is a heavy role, we clip its transformed function radially at height
\(T=(2+K_{\rm blk})^{10}\). For each \(\gamma,\sigma\) the local \(L^1\) tail is at most
\(T^{-1}\) times the local squared norm before transformation. The fourth moment norm of
this bound is \(O(T^{-1})\) by the eighth input moment and the local mass estimate. In a
regular role the local \(L^3\) norm has fourth moment norm \(O(1)\) by the fourth moment
estimate and the local bound on \((\delta'/r_s)\sum e_j(n)^4\).

The absolute estimate with reciprocal exponents \(1,1/3,1/3,1/3\) therefore bounds the
expected error per normalized cell by \(C/T\). At one level there are \(O(K_{\rm blk}+1)\) depths
and as many positions up to a constant, so summing the errors costs \(O(|J_0|)\). We
retain the notation \(G_j\) for the functions after clipping.

We can now return to fixed inputs on the line. For independent uniform \(u',v'\) on the
circle we put
\[
  g_j(y)=\sum_n G_j^{\gamma,\sigma}(n,(1-j)u'+jv')\,1_{\{|y-\delta'n|<c\delta'\}}
\]
with \(0<c<1/20\). A progression meeting four of these intervals forces an exact integer
progression of their centers by rounding, since each lift discrepancy has modulus less
than one. The four linear inequalities defining the intervals give a set of allowed
offsets in \(y_0,y_1\) of area a fixed positive constant times \((\delta')^2\). Thus
after expectation in \(u',v'\) the continuous form with kernel sampled at the centers
recovers the sampled sum up to a fixed nonzero factor.

Replacing the center values by the original kernel gives the same geometric error as in
\S\ref{sec:A10.2}. Indeed, we integrate first in the offsets and then use the pair bound
for the circle progression and the local squared masses. At fixed \(\gamma,\sigma\)
these masses do not increase under the unitary map and clipping. All support
enlargements lie within the fixed margin. For almost every choice of the auxiliary
parameters the new inputs are finite compactly supported step functions. We can
therefore apply \eqref{eq:C} with the original kernels on the original subcollection
and take expectations.

To estimate the resulting integral of the product of \(M_q g_j\) we take
\[
  \begin{gathered}
     p_*=2+2(q-2),\quad p_a=p_{b'}=p_*,\quad
     p_j=2p_* /(p_*-2)\ (j\notin\{a,b'\}),\\
     t_j=4\ \text{except }t_a=p_*\ \text{if heavy}.
    \end{gathered}
\]
The reciprocals of the \(p_j\) sum to one and those of the \(t_j\) sum to at most two.
All the exponents are strictly greater than \(q\). We use the circle progression
H\"older bound in \(u',v'\), then H\"older's inequality with exponent four in
\((\gamma,\sigma)\) and finally spatial H\"older. This bounds the integral by the
product of norms taken in the order \(L_y^{p_j}L_{\gamma,\sigma}^4 L_w^{t_j}\), with
individual circle variable \(w\) in each slot. We may now remove \(M_q\) by
\S\ref{sec:A10.1}.

In the regular roles the resulting norms are
\(\lesssim_q(\delta'\sum e_j(n)^{p_j})^{1/p_j}\lesssim_q
|E_j|^{1/p_j}\). In a heavy role the inequality \(\|G_a(n,\cdot)\|_{p_*}\le
T^{1-2/p_*}\|F_a^\sigma(n,\cdot)\|_2^{2/p_*}\) and the fourth random moment give the
bound \(C_q
T^{1-2/p_*}|E_a|^{1/p_*}\).

For a fixed level and choice of roles we sum over positions the product of the two
designated measures raised to the power \(1/p_*\). H\"older's inequality and
disjointness give \(O((2+K_{\rm blk})^{1-2/p_*}|J_0|^{2/p_*})\). In the other slots it suffices to
use \(|E_j|\le
|J_0|\). The geometric errors sum by the same disjointness with exponent \(1/2\). Since
\(11(1-2/p_*)\le11(q-2)\), summation over the levels proves \eqref{eq:A33}. The argument
on the circle used only normalized measure and identities for ordinary Fourier series.
It requires no estimate for a transformed singular integral.

\subsection{A bound from the depth increments alone}\label{sec:jump}
This deduction of \eqref{eq:m8} uses \eqref{eq:m4} only after the absorption in
\S\ref{sec:3.4}. At each root \(W\) use the prefix lists of \S\ref{sec:prefix}
for \(1_W X_s\) beginning at \(s(W)\). Each list vector \(F_j\) has
\(\int_W |F_j|^2\le C_1\log(2+n)|W|\) by the jump test and the initial square
mean. Stop on the four squared lists at \(32 C_1\log(2+n)\), so the next tops
occupy at most \(|W|/8\). Complete the piece as in Section~\ref{sec:main2},
giving leaf averages at most twice the threshold.

Sign the four lists independently. On each cell multiply the phase realizing the
desired modulus by the product of the four sums of selected signs. Orthogonality
recovers that modulus in expectation against the full signed inputs. The kernel
factor costs \(O(\log^4(2+n))\) and \S\ref{sec:prefix} gives the moment bounds.
Use \eqref{eq:A33} with \(K_{\rm blk}=N=n\) after dividing out this factor.
By \eqref{eq:m4} the constant \(C_N(q)\) is now uniform. Restoring the factor costs
\[
             C_q\log^7(2+n)(2+n)^{11(q-2)}|W|.
\]
Restart with fresh lists at the stops. The root lengths sum geometrically, so
choosing \(2<q<3\) sufficiently near two proves \eqref{eq:m8}.

\section{Analytic ingredients and the dependence on the source}\label{sec:2}

With \(e(x)=\exp(2\pi i x)\), a bounded chart of complexity \(H\ge e^2\) has modulus
at most one everywhere and takes the form
\begin{equation}
\tag{F2}\label{eq:2}
  \phi(y)=e(\lambda y^2+\beta y)\sum_{m\in\mathbb Z^n}
       \chi(\vartheta y-m)e((\vartheta y)^t C_{\rm ch}(\vartheta y-m)).
\end{equation}
Here \(n\le\log H\), and the entries of \(C_{\rm ch}\) are rational with numerators and
positive denominators bounded in absolute value by \(H\). The smooth cutoff \(\chi\)
is supported in \([-H,H]^n\) and its derivatives of order \(l\) are bounded by
\(H^{c_0(l+1)}(l+1)^{c_0(l+1)}\) for a fixed order parameter \(c_0\). We place no
restriction on the real frequencies. Constant phases may enter \(\chi\).
Allow empty vectors and matrices, or embed the empty chart by a zero frequency
and a smooth bump equal to one at zero and vanishing at all other integers.

For inherited columns as in Section~\ref{sec:main5}, a chart budget bounds both
the size \(D\) and all chart complexities. Write \(\operatorname{poly}(X)\) for
a bound \(C(1+X)^C\) with constants allowed to change. A subscript \(q\) permits
dependence on \(q\).

\noindent\textbf{Detection (Appendix D).}
If \(\|v\|_I\le2,\ d_{i,I}(v)>u\), \(0<u<1/2\), there is a bounded chart with \(|\fint_I
v\overline\phi|\ge\rho\) and
\begin{equation}
\tag{D}\label{eq:D}
   \log H+\log(1/\rho)\le C_q(1+\log(1/u))^{d_0}.
\end{equation}
The degree \(d_0\) and the chart order are independent of \(q\).

\noindent\textbf{Two fixed charts (Appendix P).}
Fix bounded charts in two slots on a root \(J\). For the other slots, say \(a,b\), a family
\(Z_I\) has bound \(E_Z\) if the sum over a depth of its local unnormalized squared norms is
at most \(E_Z^2\), and every finite collection of linear rows \(r_\nu\) supported on decision
cells \(I_\nu\) with \(\sum|r_\nu f|^2\le\|1_J f\|_2^2\) satisfies \(\sum|r_\nu
Z_{I_\nu}|^2\le E_Z^2\). Repetitions are allowed. For \(B\ge1\), the chart product may be
replaced by
\begin{equation}
\tag{P}\label{eq:P}
  \sum_\nu c_{\nu,I}\psi_{\nu,a}(y_a)\psi_{\nu,b}(y_b)e(\lambda_\nu t^2),
   \qquad |\lambda_\nu|r_I^2\le D_p\ \ (c_{\nu,I}\ne0),
\end{equation}
with error at most \(C e^{-B}E_a E_b\) in the sum of \(|I|\) times absolute form errors, on
every subset of cells. The list, scalar coefficient mass and chart budgets are bounded by
\(D_p\le \exp(\operatorname{poly}(1+B+\log H))\). The list is fixed independently of the free slots.

\noindent\textbf{Rows (Appendix R).}
For inherited projections with size bound \(D\), composing decision rows with
their current projection costs \(C\log^3(2D)\) in the squared Bessel bound
by \eqref{eq:R}, independently of chart smoothness.

\noindent\textbf{Projected forms (Appendix A).}
Use the hypotheses of \S\ref{sec:A1}, including both bounds in \eqref{eq:A2},
with \(\theta=1/2\), \(h=\exp(-2\sqrt k)\) and all six full pair norms at most \(h\).
The two free norms are at most two, giving the \(4h\) cap automatically.
For each fixed order and positive integer budget exponent, \eqref{eq:A4} yields
\(2<Q<3,\ \sigma>0\) such that for every sufficiently large integer \(k\)
\begin{equation}
\tag{A}\label{eq:A}
  \sum_I |I||H_I^S(Y_I)|
         \le [C h^\sigma(1+C_N(Q))+e^{-k}]|R|.
\end{equation}

\paragraph{Where the source enters.}\label{sec:2.2}
Only outer columns enter the graph at rank zero. Contraction bounds their coefficients
in \S\ref{sec:A2}. Edges and masks depend only on columns and the base is fixed
during each insertion. For \eqref{eq:A18} and \S\ref{sec:A7.4} apply whole-cell
orthogonality before the source tests, using \S\ref{sec:products}. Transfer restores
the full pair. The jump bounds also control frozen complements and lists, with
finite indices for helpers. The comparison acts on fixed functions.

\subsection{Translations and rational projections}\label{sec:returns}
For the matrix in \eqref{eq:2} write \(C_{\rm ch}=S_*+K\) with symmetric \(S_*\)
and skew \(K\). At length \(r\) put \(V=r\vartheta\), \(\Lambda=r^2\lambda+V^tS_*V/2\).
For \(q_0\in\mathbb N\) clearing the matrix denominators consider all returns
\[
 |h|\le\eta,\quad m\in q_0\mathbb Z^n,\quad |\rho|=|Vh-m|\le\eta,\qquad
 \mathcal L(h,m)=2\Lambda h+2V^tK\rho .
\]

\paragraph{Translation law.}
In \(y=z+ru\) translate \(u\) by \(ch\) and reindex by \(cm\), assuming that \(cm\)
and \(C_{\rm ch}^t cm\) are integral and \(|c|\eta\le1\). For \(x=\vartheta y\)
and old index \(j\), the bracket increment up to a constant is
\[
 c x^t C_{\rm ch}\rho+c m^t C_{\rm ch}x-c m^t C_{\rm ch}j
                 +c\rho^t C_{\rm ch}(x-j).
\]
The third term is integral. The last and the translated cutoff cost
\(O(W_0|c|\eta)\) after summing at most \((2H+5)^n\) lifts, with
\(W_0\le\exp(\operatorname{poly}(1+\log H))\) by the first derivative bound.
The first two slopes and the ordinary quadratic slope sum to \(c\mathcal L\)
by \(m=Vh-\rho\). Thus translation multiplies the chart by this linear phase
up to a constant phase and the stated additive error. Multiplying the phase
data by a fixed integer multiplies the slope by the same integer.

\paragraph{Return lemma.}
Suppose \(0<\eta\), \(2\eta+2\|K\|\eta^2<1\) and \(|\mathcal L|<1\) at every return.
The orthogonal projection \(\Pi\) onto the span of the return vectors \(m\) is rational.
Its entry heights are at most \(H_{\rm ret}\), with \(\log H_{\rm ret}\) polynomial
in \(1+n+\log q_0+\log(1/\eta)+\log(2+\|K\|)\), independently of \(|V|\).
Writing \(R'=1-\Pi\), we have
\[
 \Pi^tK\Pi=0,\qquad |R'V|+|\Lambda+(\Pi V)^t K R' V|\le H_{\rm ret}.
\]
Indeed \(2m^tKm'=-h\mathcal L(h',m')+h'\mathcal L(h,m)+2\rho^tK\rho'\)
is an integer of modulus less than one. This proves isotropy.
Partition the torus of side \(q_0\) into
\(N_0=\lceil q_0\sqrt n/\eta\rceil^n\) equal boxes (one for \(n=0\)).
On \([0,\eta]\) the preimage of one box under \(Vt\bmod q_0\) has measure
at least \(\eta/N_0\). Subtract one point from this preimage to obtain returns,
including one with \(|h|\ge\eta/(3N_0)\). If \(V\ne0\), one vector accounts
for length at most \(2\eta/|V|\). Thus even at zero speed there are at least
\(\max(1,|V|/(2N_0))\) distinct return vectors.

For zero span take \(\Pi=0\). Otherwise take \(l\) independent return columns
of maximal volume spanning the space and form their matrix \(A\).
Column replacement puts every return in \(A[-1,1]^l\). Each maximal minor is at most
\(\eta^l(1+l|V|)\) in modulus since two columns from \(Vh\) give zero.
The group of \(c\bmod\mathbb Z^l\) with \(Ac\) integral has order
\(g\ge3^{-l}\max(1,|V|/(2N_0))\) by counting representatives in the cube.
For every nonsingular row submatrix \(B\) it lies in
\(B^{-1}\mathbb Z^l/\mathbb Z^l\), of order \(|\det B|\) by fundamental volumes.
Thus \(g\) divides each minor and \(A B^{-1}\det(B)/g\) is an integral spanning
matrix with entries at most \(3^l(1+2lN_0)\) in modulus by Cramer's rule.
The Gram inverse formula now gives the claimed height bound by determinant expansion.
For the long return, \(R'Vh=R'\rho\) gives \(|R'V|\le3N_0\).
Isotropy gives
\[
 \mathcal L/2=[\Lambda+(\Pi V)^t K R'V]h+(R'V)^t K\Pi\rho .
\]
Division by \(|h|\ge\eta/(3N_0)\) proves the remaining bound.

\subsection{Expansion in residue classes}\label{sec:residues}
Use any rational orthogonal \(\Pi\) with \(\Pi^tK\Pi=0\). On a domain where
every contributing lift \(w=x-m,\ x=\vartheta t\), satisfies \(|R'm|\le D'\),
the phase separates by
\[
\begin{aligned}
 x^t C_{\rm ch}w
 &=\tfrac12 x^t S_*x+\tfrac12 w^t S_*w-\tfrac12 m^t S_*m\\
 &\quad+(\Pi x)^t K R'x-(\Pi x)^t K R'm+(R'x)^t K w .
\end{aligned}
\]
The symmetric identity follows by expanding \(m=x-w\), and isotropy kills
\((\Pi x)^tK\Pi w\). Take a common denominator of \(R',S_*/2\) times
\(\lceil2D'+2\rceil\) as modulus \(L'\). In each contributing class
\(m\bmod L'\), \(R'm=\sigma\) is fixed since differences are coordinatewise
multiples of \(\lceil2D'+2\rceil\). Also \(m^t S_*m/2\) is fixed modulo one.
Extract the constant, the linear frequency \(\beta-\vartheta^t\Pi^t K\sigma\) and
the quadratic coefficient
\[
 \lambda_*=\lambda+\vartheta^t S_*\vartheta/2+(\Pi\vartheta)^tK R'\vartheta .
\]
What remains is the periodization in this class of
\(\chi(w)e(w^t S_*w/2+(\sigma+R'w)^t K w)\), with characters \(e(l\cdot x/L')\).
No further lifts enter on the domain by the support hypothesis.

For precision let \(B\ge2\) bound \(1+D'\), the support radius, the cutoff
derivatives through order \(n+3\), and the entry heights of \(C_{\rm ch},\Pi\).
Then \(L'\le B^{\operatorname{poly}(1+n)}\) by multiplying denominators.
Integrating \(n+3\) times in a largest coordinate bounds each coefficient by
\(B^{\operatorname{poly}(1+n)}(1+|l|_\infty)^{-n-3}\). Indeed the quadratic
and its derivatives on the support are polynomial in \(n+B\), so Leibniz's
rule costs at most \((C(n+B))^{C(n+3)}\) before volume and period factors.
Summing over shells and at most \((L')^n\) classes bounds the mass by
\(B^{\operatorname{poly}(1+n)}\) and the tail beyond \(T\ge1\) by this bound
divided by \(T\). The count through \(T\) is at most \((L'(2T+1))^n\).
The frequency shifts from \(\beta\) are \(\vartheta\) paired with
\(l/L'-\Pi^t K\sigma\). One product of the denominators of \(\Pi,K,R'\)
and \(L'\) clears them all since \(\sigma=R'm\). The numerators are bounded by
\((1+T)B^{\operatorname{poly}(1+n)}\) using \(|\sigma|\le D'\).
For \(n=0\) there is only the constant amplitude.

\subsection{Frequency scales}\label{sec:annuli}
Fix \(m\ge1,\ \mathcal H\ge1\) and a real vector \(X\) of dimension at most \(m\). The values
\(\log_2|a\cdot X|\) for nonvanishing evaluations on rational vectors of entrywise height
\(\le\mathcal H\) lie in at most \(m\) intervals of length
\(W_1=100m^4\log_2(100m\mathcal H)\). Indeed, we select values in increasing order, each
time taking the first one more than this length beyond the preceding choice. Among
\(m+1\) corresponding rows there would be a nonzero integral dependence with
coefficients of modulus at most \((100m\mathcal H)^{10m^3}\), by clearing denominators
and taking minors on a maximal independent set. By the spacing, the term with largest
absolute evaluation would exceed the sum of the absolute values of all the other terms,
a contradiction.

\section{A sum when all six pairs are small}\label{sec:3}

\begin{proposition}\label{prop:pairs}
Let \(0<d<1/2\), \(L=1+\log(1/d)\).
Fix \(2<q<3\).
On a tree take four sources as in \S\ref{sec:2.1} with \(M_0\le C L^C\).
Assume on tree cells
\begin{equation}
\tag{F3.1}\label{eq:3.1}
  \begin{gathered}
   \|X_{j,s}\|_I\le1,\qquad \|X_{j,s}\|_{q,I}\le\exp(C L^C),
   \\
   N_{ij,I}(X_{i,s},X_{j,s})\le C d^a\quad (i\ne j),
  \end{gathered}
\end{equation}
where \(s=s(I)\) and \(a>0\) is fixed. Then, for sufficiently small \(d\),
\begin{equation}
\tag{F3.2}\label{eq:3.2}
  \sum_I |I||H_I^S(X_s)|\le C' d^{a'}|R|
\end{equation}
for some \(a'>0\). No limit on the number or spacing of depths occurs.
For four \emph{fixed} inputs of local \(L^q\) norm at most one on all
tree cells, we also have the auxiliary estimate
\begin{equation}
\tag{F3.3}\label{eq:3.3}
  \sum_I |I||H_I^S(f)|\le C_q |R|.
\end{equation}
\end{proposition}

For fixed inputs we make the coefficient of \(C_N(Q)\) in \eqref{eq:A} small
enough to absorb at the same \(N\). Only the first four updates distinguish this
argument from \eqref{eq:3.2}. From the fifth on, the expansion makes every pair small.

\subsection{Current and delayed outer fits}\label{sec:3.1}

We fit on finer partitions with the input held at decision depth.
In \eqref{eq:m5}, \(M_0\) is polynomial in \(L\) for \eqref{eq:3.2} and one for
fixed sources.

In constructing the nested outer projection \(\Pi\) we allow predictor columns to be
scheduled in advance. We add columns as needed so that on each decision cell of depth
\(s\) where the fit is used we have
\begin{equation}
\tag{F3.4}\label{eq:3.4}
  d_{j,I}(X_s-\pi \Pi_{s+K_{\rm del}}\iota X_s)\le e^{-l} .
\end{equation}
The delay is a fixed integer \(K_{\rm del}\ge0\). The case \(K_{\rm del}=0\) gives a current fit. If
\eqref{eq:3.4} fails, the normalized square norm of the scalar residual is at most
two by contraction, so \eqref{eq:D} applies on the coarse cell. We insert the
detected column with weight one and a fresh private direction on every subcell of
depth \(s+K_{\rm del}\) in \(I\). By the insertion bound of Section~\ref{sec:main5},
with \(\iota X_s\) fixed across the partition, the integrated gain is at least
\[
 \tfrac12\sum_{V\subseteq I,\ s(V)=s+K_{\rm del}}|V|
 \left|\fint_V(X_s-\pi \Pi_{\mathrm{old}}\iota X_s)\bar\phi\right|^2
 \ge \tfrac12\rho^2 |I|.
\]

We proceed in order of projection depth, making the scheduled insertions first at
each depth. During one attempt the successive insertion differences are mutually
orthogonal projections on the full grid, since the intervening refinements also
preserve nesting. Each difference is supported on the corresponding decision cell.
The source estimate applied to these Hilbert-valued rows bounds the \emph{sum of the
gains for the varying sources} by \(M_0^2|J|\). The columns may depend on the input.
Indeed, for any finite initial part of the construction we may fix all the choices
before applying the Bessel bound, which holds for every such system of rows.

We stop at the first coarse cells where the number of extra insertions along a path
would exceed \(\lceil 16
M_0^2\rho^{-2}\rceil\), counting the insertions completed there. Integrating the
insertion count and using the two bounds on the gains gives a total stopped length at
most \(|J|/4\). On each stopped cell we start again with the required predictors.
Contraction for the single source on one cell limits the number of insertions there
to \(2\rho^{-2}\), so the restarts terminate.

For identities involving earlier cells we continue the old family by inheritance.
Each segment consists of decision cells, and the geometric decrease gives a sum of
segment top lengths at most \(4|J|/3\). For a fixed number of families we obtain
common segments by cutting at the union of their restart roots. The sum of the
lengths of the common tops is bounded by the sum of the individual totals. These cuts
leave every insertion and projection used in an earlier summand unchanged. The
logarithms of the extra column counts and complexities are at most
\(C_q(1+l)^{d_0}+C\log(2M_0)\), after increasing \(d_0\) if necessary.

To estimate the effect of the delay we keep track of the decision depth \(s\) in the
input. On any subroot \(J\) of a segment we write \(Z_s=\iota X_s\). For \(l\ge0\) we
have
\begin{equation}
\tag{F3.5}\label{eq:3.5}
  \begin{aligned}
   \sum_{s\ge s(J)}\|1_J(\Pi_{s+l+1}-\Pi_{s+l})Z_s\|_2^2 &\le M_0^2 |J|,\\
   \sum_{s\ge s(J)}\|1_J(\Pi_{s+K_{\rm del}}-\Pi_s)Z_s\|_2^2 &\le K_{\rm del} M_0^2 |J| .
   \end{aligned}
\end{equation}
Restrict the outputs to decision cells at depth \(s\). Before insertion of \(Z_s\)
these rows have squared Bessel bound one in the first line by orthogonality
and \(K_{\rm del}\) in the second since each increment occurs at most \(K_{\rm del}\) times.
Apply \eqref{eq:m5} and delete unused rows.

For current projections the loss in the row norm is at most \(C M_0\log^{3/2}(2D_h)\)
by \eqref{eq:R} with size bound \(D_h\). For delayed projections the second line and
the row bound at each depth give an additional \(M_0\sqrt{K_{\rm del}}\). Local contraction
gives the single-depth norm bound. Thus on every subroot these projections yield
admissible free families for \eqref{eq:P}.

The gain from a delay comes from testing the residual against a smooth bump. We
consider a term of \eqref{eq:P} for which the column with scalar part
\(\overline{\psi_a}\) is present from the joint birth onward, with private weight
\(\omega\). At a fixed decision depth \(s\) and for every \(h\ge s\) we write
\[
  D_{s,h}=\psi_a(X_s-\pi \Pi_h Z_s),\qquad
   \mu_{s,h}=\mathbb E_h D_{s,h}=\omega(\Pi_h Z_s)_v ,
\]
where \(\mathbb E_h\) denotes averaging on cells of depth \(h\) and \(v\) is the
private coordinate of the column. The last equality is the normal equation for this
column, since \(Z_s=\iota X_s\) has zero private coordinates. For a bump \(\zeta_I\)
supported on \(I\) with supremum norm and scaled Lipschitz constant at most one, and
for \(H=s+K_{\rm del}\), we have the telescoping identity
\begin{equation}
\tag{F3.6}\label{eq:3.6}
  \begin{aligned}
   \int_I D_{s,H}\zeta_I
   &=\int_I\mu_{s,H}\zeta_I\\
   &+\sum_{h\ge H}\int_I(D_{s,h}-D_{s,h+1})(\zeta_I-\mathbb E_h\zeta_I)\\
   &+\sum_{h\ge H}\int_I(\mu_{s,h+1}-\mu_{s,h})
                           (\mathbb E_{h+1}-\mathbb E_h)\zeta_I .
  \end{aligned}
\end{equation}
The quantity that telescopes is \(\int_I D_{s,h}(\zeta_I-\mathbb E_h\zeta_I)\). In
the term containing \((\mathbb E_{h+1}-\mathbb E_h)\zeta_I\) we may replace
\(D_{s,h+1}\) by its conditional mean at depth \(h+1\) and then subtract the depth
\(h\) function \(\mu_{s,h}\). The final remainder tends to zero by contraction and
the oscillation bound \(O(2^{s-h})\) for the bump.

The source is \(X_s\) in \emph{every} term. After division by \(\sqrt{|I|}\) we take
the square sum over cells at fixed \(h-s\). For this offset the two series contribute
at most \(C(1+\omega)2^{s-h} M_0\sqrt{|J|}\) in square-sum norm by \eqref{eq:3.5}.
For a mean-zero bump we may also subtract \(\mu_{s,s}\) in the first term, which then
contributes at most \(C\omega\sqrt{K_{\rm del}} M_0\sqrt{|J|}\). The bounds for the offsets are
summable in norm.

We first consider the constant term of \(e(\lambda t^2)\). In the coordinates
\(y_a,y_b\) the kernel is a summable combination of tensor products of mean-zero
bumps, as proved in Appendix~\ref{app:P}. The rows in the other variable, with their
fixed multiplier, satisfy the Bessel estimate proved there. Cauchy--Schwarz and the
preceding bounds therefore give a cost of at most
\[
  C M_0[2^{-K_{\rm del}}+(1+K_{\rm del})\omega]\sqrt{|J|}\,E_b
\]
for replacing \(X_s\) by \(\pi \Pi_{s+K_{\rm del}}Z_s\).

When we multiply the kernel by the difference of the quadratic exponential from one,
its supremum norm and scaled first derivatives are \(O(|\lambda|r_I^2)\). At one
depth we can apply \eqref{eq:3.6} with the second variable fixed arbitrarily on each
cell. The first term is now bounded using
\(\|\mu_{s,H}\|_{L^2(J)}\le\omega\sqrt{|J|}\) at that depth, and the estimates for
the other terms are unchanged. Only the supremum and Lipschitz bounds enter, so the
estimate is uniform in the choices of the second variable. We obtain the preceding
replacement bound times \(C|\lambda|r_I^2\) at this depth by summing the normalized
local \(L^1\) norms in the other variable with Cauchy--Schwarz. Finally,
\(\sum_{r:\,|\lambda|r^2\le D_p}|\lambda|r^2\le C
D_p\) by geometric summation over dyadic lengths. Thus the cost is polynomial in
\(D_p\) and depends on the sizes of the \emph{new} projections only through powers of
their logarithms.

\subsection{Expansion and pairs}\label{sec:3.2}

We update the four positions cyclically, increasing the accuracy at each step so that
the error in the new fit compensates for the supremum of an earlier one. The
successive accuracies satisfy \(l_{t+1}=l_t^A\), where the fixed integer \(A\) is
large compared with the degree in the bound for the current fit in \S\ref{sec:3.1}.
For \eqref{eq:3.1} we take \(l_1\) to be a sufficiently large fixed power of \(L\),
rounded up, so that \(\log(2M_0)+\log(2+\sup\|X_{j,s}\|_{q,I})=o(l_1)\). For
\eqref{eq:3.3} we take \(l_1\) to be a large constant determined in the absorption
argument.

We write \(g_t=\pi \Pi_s^t\iota X_{j,s}\) for the current fit at accuracy \(l_t\) and
set \(g_{t-4}=0\) when there is no preceding fit at this position. The families for
different indices need not be nested in one another. Each has chart budget and
physical supremum at most \(\exp(C_q l_t^{D_0})\), with \(D_0\) independent of
\(q,A\), by \eqref{eq:3.4} and the private coordinates. It suffices to have
\(A>2D_0+4\).

For positive indices \(v>w\) in distinct positions, the change in the pair operator
when both fits are replaced by their sources has norm
\begin{equation}
\tag{F3.7}\label{eq:3.7}
  \le \exp(-l_v+C_q l_w^{D_0})+
                     e^{-l_w}\sup\|X_{j,s}\|_{q,I}
   \le C_q e^{-l_w/2}.
\end{equation}
The first term comes from removing the more accurate fit against the earlier one,
whose supremum enters the bound. For the remaining fit we compare against a source
directly by \eqref{eq:3.4}.

We begin with a finite expansion of each source into successive increments and a
final residual. In the product we group the terms according to the first two selected
increment indices \(u<t\), necessarily in distinct slots \(i,j\). Summing over all
later choices in the two free slots leaves
\begin{equation}
\tag{F3.8}\label{eq:3.8}
  V_i=g_u-g_{u-4},\quad V_j=g_t-g_{t-4},\qquad
   V_e=X_{e,s}-g_{v(e,t)},\quad e=a,b',
\end{equation}
where \(v(e,t)\) is the last earlier index in the indicated position, with zero fit
if there is no such index. The only remaining products, after summation, contain
either four final residuals or one last fit and three final residuals. In each case a
pair of final residuals has norm tending to zero by \eqref{eq:3.7}, since the copies
of the source pair cancel. The other factors have bounded square norms, so
\eqref{eq:1} justifies passage to the infinite expansion on the finite collection of
cells.

For \(t\ge5\) every pair in \eqref{eq:3.8} has norm at most \(C_q e^{-c l_m}\), where
\(m=\max(1,t-7)\). To see the cancellation, we replace each fit of positive index by
its source. The second increment and both free residuals then vanish, so every pair
contains a vanishing factor. For \(u\ge t-4\) the distinctness of the positions
implies \(u\ge t-3\), and every positive index is at least \(m\). The bound thus
follows from \eqref{eq:3.7}. This argument also handles all pairs omitting \(i\),
irrespective of the first index.

If \(u<t-4\) and the pair contains \(i\), we compare the later difference directly
against each earlier fit by \eqref{eq:3.4}, at a cost of
\(C e^{-l_{t-4}+C_q l_u^{D_0}}\). For \(t\le4\) under \eqref{eq:3.1}, restoring the
sources in each pair gives a norm \(\le C(d^a+e^{-l_1/2})\). In the proof of
\eqref{eq:3.3} these first four updates will require a separate argument.

\subsection{Reducing each tuple to (A)}\label{sec:3.3}

We now replace the two free residuals by differences of fits. On a common segment of
the at most six fits in \eqref{eq:3.8} we write \(l=l_t\). We expand only the two
increments into individual charts. In their slots we retain \(Y_i=V_i,\ Y_j=V_j\),
and in the free slots we put
\[
  Y_e=\pi \Pi^e_{s+K_{\rm del}}\iota X_{e,s}-g_{v(e,t)}.
\]
We take \(D_o\) to dominate the older budgets and suprema, \(M_0\) and the local
\(q\)-norms of the sources, so that \(\log D_o\le C_q l^{C_1}\). For each pair of
labels in the increment slots we apply \eqref{eq:P} on the subtree beginning at their
joint birth. This is the deeper of the two births, with the segment top serving as
the birth cell for inherited labels. In each free family we schedule the conjugate
predictor columns at the \emph{projection} depth of that joint birth, with private
weight \(\omega\). They remain available at all finer depths.

Each path meets \(O(D_o^2)\) joint births. If either construction of \eqref{eq:3.4}
restarts, it inherits all the required predictors. We intersect the two families of
segments as in \S\ref{sec:3.1}. Since refitting is local from the new top onward, the
projections on the intersection agree with the restrictions of the respective
original projections.

We telescope the two replacements, applying \eqref{eq:P} to both sides of each step
and then \eqref{eq:3.6} to each term in the list. The other free input may be a
source, an older fit, a delayed fit or, by linearity, a difference of these. With
\(D_h\) dominating the two new budgets and all previous sizes, the total cost divided
by the segment length is at most
\begin{equation}
\tag{F3.9}\label{eq:3.9}
  C D_o^C \operatorname{poly}(1+K_{\rm del}+\log(2D_h))
         [e^{-B}+D_p^C(2^{-K_{\rm del}}+(1+K_{\rm del})\omega)].
\end{equation}
Indeed, at each joint birth \(J\) each row bound is \(\sqrt{|J|}\) times the
indicated losses. We take the suprema of the cell coefficients outside the error sum
and use the path counts to sum the lengths. Expanding the two differences in the
increment slots gives only four pairs of lists. The estimates apply on arbitrary
subsets of each joint birth tree.

The second replacement is tested against the first fit, so the two free slots require
different accuracies. We choose \(B\) to be a sufficiently large power of \(l\) to
dominate \(l+\log D_o\). Then \(\log D_p\) is bounded by a polynomial in \(l\). We
take \(K_{\rm del},\log(1/\omega)\) to be still larger powers. The first new logarithmic
accuracy \(l_a\) dominates all the preceding logarithmic bounds and \(K_{\rm del}\). The
resulting \(\log D_a\) is polynomial in \(l\) by \eqref{eq:3.4}.

On a fine subcell the source at the coarse decision depth has normalized square norm
at most \(2^{K_{\rm del}/2}\), so the supremum of its projection is at most \(2^{K_{\rm del}/2}D_a^2\).
The second accuracy \(l_{b'}\) must dominate the logarithm of this bound as well. We
choose all the powers before increasing the initial threshold. Thus \(\log D_h\) is
polynomial in \(l\) and \eqref{eq:3.9} is \(O_q(e^{-l})\). The change in each pair in
\eqref{eq:3.8} is also \(O_q(e^{-l})\). Indeed, by \eqref{eq:3.4} we can first remove
the more accurate projection against the full earlier factor and then compare against
the restored source and the older fit. At each choice a strictly larger degree
suffices to dominate the preceding polynomial. These degrees are independent of
\(q\).

To separate the current projections from the errors due to delay we put
\(B_i=Y_i,B_j=Y_j\), \(B_e=\pi \Pi^e_s\iota X_{e,s}-g_{v(e,t)}\) and \(U_e=Y_e-B_e\).
Contraction and nesting give the local norm bounds in \eqref{eq:A}. By \eqref{eq:3.5}
the weighted sum of squared norms of \(U_e\) on any subroot is at most
\(K_{\rm del} M_0^2|J|\). The complementary pair in the form with two errors is unchanged. Its
bound and Cauchy--Schwarz in the errors give the additional factor \(h\) whenever the
new pair norms are \(\le h\).

For \(t\ge5\) we apply \eqref{eq:A} with \(k=\lfloor c_1 l_m\rfloor^2\), where
\(c_1>0\) is a sufficiently small fixed constant. Then \(h\) dominates the new pair
bounds and is exponentially small in \(l_m\). Since \(l_t\le l_m^{A^7}\), one integer
\(b_{\rm bud}\) suffices for all the powers in the budget, row and delay estimates. For the
auxiliary estimate we can fix this integer before choosing \(q\), since the degrees
in the logarithmic bounds are independent of \(q\). For both conclusions we use
\eqref{eq:A2} with \(G_1=1\), since \(K_{\rm del} M_0^2\) is polynomial in \(k\).

For each tuple the common tops have total length at most a constant times \(|R|\).
Summing first over those tops and then over \(u,t\) gives the bound
\begin{equation}
\tag{F3.10}\label{eq:3.10}
  C_q (1+C_N(Q)) |R| \sum_{t\ge5} t e^{-c_2 l_{\max(1,t-7)}} .
\end{equation}
Since the accuracies grow by fixed powers, the series without its prefactor is
\(O(e^{-c_3 l_1})\). We needed common segments for only a bounded number of older
families at a time, separately for each tuple.

\subsection{Absorption}\label{sec:3.4}

For \(t\le4\) we need a bound without small pairs. On each common segment
expand both increments and any free fits into fixed columns of budgets bounded
in terms of \(q,l_1\). Apply \eqref{eq:P} with \(B=1\) for each choice.
Each remaining input is a source or a bounded fixed chart.

At a joint birth \(J\) the error is at most \(C E_aE_b\). For each retained term we
absorb the fixed modulations into the free inputs. For the constant term of the
quadratic exponential we use the mean-zero product expansion of \S\ref{sec:P3.1} and
the Bessel estimates. The difference from one costs at most
\(C|\lambda_\nu|r_I^2 E_aE_b\) at a single depth and hence \(O(D_p E_aE_b)\) over all
applicable depths for this term. These bounds hold on arbitrary subsets of cells with
arbitrary bounded scalar weights.

On each path the number of joint births is bounded by the product of the individual
path counts. Since \(E_a,E_b\le M_0\sqrt{|J|}\), also for the fixed charts, the total
contribution of the first four updates is at most
\[
 \exp\!\big(C_q(1+l_1+\log(2M_0))^{C_q}\big)|R|.
\]
Here we summed the segment lengths after taking out the uniform bounds for the column
coefficients at the given \(l_t\). For fixed inputs we have \(M_0=1\).

We first work at the exponent \(q=Q\) supplied by \eqref{eq:A} for the auxiliary
parameters. Given \(\epsilon>0\), we can take \(l_1\) so large in \eqref{eq:3.10}
that the auxiliary estimate on every tree is \((C_\epsilon+\epsilon C_N(Q))|R|\).

Complete the collection in \eqref{eq:C} to trees with zero kernels and use
Section~\ref{sec:main2} with \((s,T)=(4,16)\) and densities \(|f_j|^Q\).
After division by \(16^{1/Q}\) times the top norms (omitting zero contributions),
the auxiliary estimate applies above each stop. The disjoint remainders occupy
at least \(3/4\) of each top, with \(M_Q f_j\) dominating its top norm. Hence
\[
  C_N(Q)\le 1+\tfrac43\,16^{4/Q}(C_\epsilon+\epsilon C_N(Q)).
\]
The coefficient of \(C_N(Q)\) on the right is less than \(1/2\) for
\(\epsilon=1/1024\). Absorption at the original finite \(N\) gives a uniform bound.
Keeping this \(Q\) in \eqref{eq:3.10} now gives \eqref{eq:3.3} for every \(2<q<3\). A
second application of the stopping argument yields \(\sup_N
C_N(q)<\infty\) for each such \(q\). This allows subsequent applications of
\eqref{eq:A} with different parameters.

For \eqref{eq:3.1} first take \(a=1\), still with arbitrary \(2<q<3\).
Choose \(l_1\) a sufficiently large fixed power of \(L\) rounded up.
After absorption, \eqref{eq:3.10} and the replacement errors \eqref{eq:3.9}
are \(O(d|R|)\) in total. For \(t\le4\) in \S\ref{sec:3.3} use
\(k=\lfloor\log(1/d)/8\rfloor^2\). Then \(h\ge d^{1/4}\) dominates the new
pair bounds \(O(d+e^{-l_1/2})\) for small \(d\). Delays, square costs and
logarithms of the budgets are polynomial in \(L\), hence in \(k\).
Take a fixed sufficiently large budget exponent and apply \eqref{eq:A} on the
common segments. By \S\ref{sec:A12},
\[
 h^\sigma\le e^{2\sigma}d^{\sigma/4},\qquad \sigma/4>10^{-14}.
\]
The term \(e^{-k}\) is \(O(d)\). This proves a saving \(d^{b_{\rm pair}}\)
independent of depth. For fixed \(a>0\) replace \(d\) by \(d^a\), since
\(L(d^a)\asymp_a L(d)\) for small \(d\). This gives \eqref{eq:3.2} with
\(a'=a b_{\rm pair}\).

At \(q=5/2\) fix the constants in \eqref{eq:m6} and then the starting threshold
\(0<d_*<1/2\) for this small-\(d\) proof.
For \(d_*\le d<1/2\) put \(A=(2d_*)^{-1/2}\). The sources
\(X_{j,s}/A\) satisfy \eqref{eq:m5}--\eqref{eq:m6} at \(d_*\)
with the same constants. Indeed \(A\ge1\), \(L(d)\le L(d_*)\),
and each pair norm is divided by \(A^2\), so it is at most
\(2Cd_*d\le Cd_*\). The estimate just proved at \(d_*\) bounds
the original sum by \(O(A^4d_*^{b_{\rm pair}}|V|)\), which is \(O(d^{b_{\rm pair}}|V|)\)
since \(d_*\) is fixed. This completes \eqref{eq:m7}.

\renewcommand{\thesubsection}{\thesection\arabic{subsection}}
\renewcommand{\thesubsubsection}{\thesubsection.\arabic{subsubsection}}
\renewcommand{\thesection}{R}
\section{Fourier facts, maximal estimates and rows}\label{app:R}

We use the Fourier transform \(\widehat f(\xi)=\int f(x)e(-x\xi)\,dx\) on the line,
with \(e(v)=\exp(2\pi i v)\). On a finite cyclic group or a torus we use probability
measure in the Fourier coefficients.

The coefficients are averages against conjugate characters. Orthogonality follows by
integration, and on a finite cyclic group counting the characters gives completeness.
On the unit circle the kernels \(n^{-1}|\sum_{j=0}^{n-1}e(jx)|^2\) are nonnegative
with integral one. The geometric sum bounds their mass by \(O(1/(na))\) outside
distance \(a\le1/2\) from zero. By uniform continuity, convolution with products of
these kernels approximates continuous functions uniformly. Continuous functions are
dense in \(L^2\) of a box with opposite faces identified. Indeed, measurable sets can
be approximated in measure by finite unions of boxes, and indicators of boxes by
piecewise linear cutoffs. Completeness follows, and the squared norm identity for
finite orthogonal sums gives Parseval and \(L^2\) convergence. An absolutely
convergent Fourier series thus recovers the continuous function everywhere.

\paragraph{Separated frequencies.}\label{tool:spacing} Rescaling the period gives the following consequence. If a function is supported on a
fixed interval and the frequencies form a progression of spacing at least \(c>0\),
the sum of the squared moduli of the Fourier integrals is \(\lesssim_c\|f\|_2^2\).
After removing the initial frequency by modulation we cover the support by
\(O(1+\text{spacing})\) consecutive intervals of length reciprocal to the spacing.
Parseval on each interval gives a factor equal to its length, which compensates for
the number of pieces in Cauchy--Schwarz.

For a smooth function \(f\) of compact support on the line and a period \(L\) large
enough to contain the support, the series identity gives
\[
  \|f\|_2^2=L^{-1}\sum_{n\in\mathbb Z}|\widehat f(n/L)|^2 .
\]
Two integrations by parts bound the transform by \(C_f(1+|\xi|)^{-2}\). The tails are
thus uniformly small, and Riemann summation gives the limit \(\int|\widehat f|^2\) on
the right. The same argument applied to the absolutely convergent Fourier series
gives inversion. Approximation first by step functions and then by smooth cutoffs
gives density in \(L^2\), so the isometry extends by completion. Simultaneous
approximation in \(L^1\) identifies the extension with the integral on
\(L^1\cap L^2\).

For an integrable convolution kernel, Fubini gives the product formula on smooth
inputs of compact support. Integrating translates gives
\(\|k*f\|_2\le\|k\|_1\|f\|_2\), so the formula extends in \(L^2\). This proves the
Plancherel and convolution estimates we use below.

For interval averages \(M_\nu\) in any locally finite measure with positive density,
cover a compact subset of \(\{M_\nu g>t\}\), \(t>0\), by finitely many witnessing
open intervals. An irredundant subcover has multiplicity at most two, since one of
three intervals through a point lies in the union of the others. Summing and exhausting
gives \(\nu\{M_\nu g>t\}\le2\|g\|_{L^1(\nu)}/t\). Apply this at \(t/2\) to
\(g1_{|g|>t/2}\), multiply by \(rt^{r-1}\) and integrate in \(t\).
Tonelli gives the strong \(L^r(\nu)\) bound for \(r>1\), including Lebesgue measure.

For a finite dyadic maximal operator \(M_d\) on a root, the disjoint maximal cells
give \(t|\{M_dg>t\}|\le\int_{\{M_dg>t\}}|g|\). Integration in \(t\) followed by
Cauchy--Schwarz yields \(\|M_dg\|_2\le2\|g\|_2\) uniformly in the depth. We prove the
mixed norm estimate in \S\ref{sec:A10.1}.

\subsection{Prefixes and independent signs}\label{sec:prefix}
Index increments from \(b+1\) through \(b+T\). For \(b\le s\le b+T\),
\[
 W_s=W_b+\sum_{(r,t]\in\mathcal B_s}(W_t-W_r),
\]
where the binary digits of \(s-b\), read largest first, partition \((b,s]\)
into aligned blocks \(\mathcal B_s\) beginning at \(b\). Each prefix uses at most
one block of each length. The full blocks of any one length are disjoint, so a
jump test of squared cost \(J\) for disjoint intervals bounds the total list
energy by \(\|W_b\|^2+O(J\log(2+T))\), also for \(T=0\).

If \(W_s=L_s f\) for nested orthogonal projections and \(\sum_e\|T_e z\|^2\le A\|z\|^2\),
then for arbitrary choices \(s_e\)
\begin{equation}
\tag{R.1}\label{eq:R1}
             \sum_e\|T_e L_{s_e}f\|^2\lesssim A\log^2(2+T)\|f\|^2 .
\end{equation}
Apply the row bound separately to each block on the rows selecting it.
Orthogonal increments give at most \(A\|f\|^2\) per length and for the base.
Cauchy--Schwarz within each prefix gives the other logarithm. No spatial
assumption is needed.

For independent uniform signs in \(\{-1,1\}\) the \(2m\)-th moment of \(\sum_i a_i\epsilon_i\) is at most
\((2m)!(\sum_i|a_i|^2)^m\). Only even multiplicities survive, and taking moduli
and pairing the occurrences gives this bound also for complex coefficients.
For \(\sum a_{ip}\epsilon_i\zeta_p\) condition on one family, apply Minkowski
to the square sum in \(L^m\), then use the scalar estimate again.
H\"older supplies all smaller positive moments.

\subsection{Inserting one current projection}\label{sec:R1}\label{sec:A3.1}

Stopping the input costs one logarithm in the squared estimate and tracking
the coefficients along a path costs two more.

Let \(T_e\) be a finite list of Hilbert-valued linear rows on augmented \(L^2(J)\),
supported on decision cells \(I_e\) with repetitions allowed. If the squared Bessel
bound is \(A\), meaning \(\sum_e\|T_e z\|^2\le A\|z\|_2^2\), then for inherited
column projections of size bound \(D\ge2\)
\begin{equation}
\tag{R}\label{eq:R}
 \sum_e\|T_e\Pi_{s(I_e)} z\|^2\lesssim A\log^3(2D)\|1_J z\|_2^2 .
\end{equation}
For \(A=0\) all rows vanish. Otherwise compose each row with finitely many
orthonormal coordinate functionals in its target and divide by \(\sqrt A\).
The resulting scalar rows \(r_\nu\) have squared bound one by Bessel's inequality.
Taking the supremum over finite coordinate choices recovers the claim.
We prove this scalar case using only size bounds. For fixed coefficients
\(Vc=\sum_v c_v\Phi_v\) on a cell we have pointwise
\[
  D^{-1}|c|_2\le\|Vc(y)\|\le D^{3/2}|c|_2 .
\]
The private coordinates give the lower bound and the path count gives the upper
bound. When we project \(z\) on a cell where its norm has mean \(a\), the normal
equations and the lower bound for the Gram matrix give \(|c|_2\le
D^{7/2}a\). The supremum of the projection is therefore at most \(D^5 a\).

For each root \(K\), beginning with \(J\), we denote by \(a_K\) the mean of \(\|z\|\)
on that root. The next roots are the first descendants where the mean exceeds
\(2a_K\). We continue recursively through the last row depth and assign each row to
the smallest root containing its cell.

We partition \(K\) at the next stops and, on all remaining paths, one level below the
last row depth. Each piece has mean at most \(4a_K\) by the bound on its parent. On
each piece we project the input onto the restrictions of the columns used on its
ancestors in this segment. The resulting function \(g_K\) on \(K\) has the same
moments as the input against every column on each assigned row cell. It therefore has
the same current projection there. Moreover,
\[
  \|g_K\|_\infty\le G a_K,\quad G=4D^5,\qquad
     \|g_K\|_2^2=\langle z,g_K\rangle .
\]
We extend these functions by zero. With \(M_d\) the local dyadic maximal operator,
doubling along paths gives
\(\sum a_K^2|K|\lesssim\|M_d(\|z\|)\|_2^2\lesssim\|z\|_2^2\). To bound
\(S=\sum\|g_K\|_2^2\) we separate the stopping averages at each point according to
their size. For roots with \(a_K<M_d(\|z\|)/G\) the supremum bound and geometric
summation give a sum of norms at most \(2M_d(\|z\|)\). There are at most
\(2+\log_2 G\) other positive averages on the path. The moment identity and
Cauchy--Schwarz, first over these latter roots and then in space, give
\[
  S\lesssim \|z\|_2^2+\sqrt{\log(2D)}\|z\|_2\sqrt S,
     \qquad S\lesssim\log(2D)\|z\|_2^2 .
\]

We next control the number of changes of coefficients needed to approximate the
projections. On a fixed \(K\) we write \(g=g_K,\ a=a_K>0\), omitting roots with zero
mean. We regard all coefficient vectors as elements of the same space, with zeros in
unused coordinates. The first attempt begins at \(R=K\), with \(R\) marked. After
each mark \(A\) we mark the first descendants in the segment where the coefficient
vector differs from that at \(A\) by more than \(\tau a\), with \(\tau=D^{-4}\). The
cells at the \(T\)-th change become the roots of new attempts on their subtrees, with
the same \(g,a\). We take \(T=\lceil
4D^2\tau^{-2}G^2\rceil\).

To estimate the total length of the new roots we complete each generation of marks to
a partition. On a newly terminal piece we refit the columns of its ancestor and
thereafter leave the piece unchanged. The successive direct-sum projections
\(Z_0,\ldots,Z_T\) are nested. On every new root each of the \(T\) differences
\(Z_jg-Z_{j-1}g\) has pointwise norm greater than \(D^{-1}\tau a\) by the private
coordinates. Orthogonality therefore gives
\[
  \sum_{R'\ {\mathrm{new}}}|R'|
     \le \frac{D^2}{T\tau^2a^2}\|1_Rg\|_2^2 .
\]
Both the length and the integral of the squared norm of \(g\) decrease by a factor of
at least four. Indeed, by \(\|g\|_\infty\le Ga\) we may bound the integral on the
right by the squared supremum bound times the parent length. For the second assertion
we multiply the displayed length estimate by the same squared supremum bound.

For each row remaining in this attempt we first use the projection at its last marked
ancestor, say of generation \(j<T\). On the row cell this projection agrees with the
restriction of \(Z_j(1_Rg)\). Thus even rows at different spatial depths use a single
sequence of refining partitions.

Apply \eqref{eq:R1} to the projections \(Z_j\) with the last marked generation
chosen separately for each row. The squared cost is \(O(\log^2(2+T))\|1_Rg\|_2^2\).

The error in the coefficient vector of each remaining row has Euclidean norm at most
\(\tau a\). Cauchy--Schwarz in the coefficients allows us to apply the row bound to
each fixed column, extended by zero off its birth cell inside \(R\). The total
squared error is at most
\[
  \tau^2a^2\sum_v\|1_{R\cap J_v}\Phi_v\|_2^2
     \le \tau^2a^2 D^3|R|.
\]
Here \(J_v\) is the birth interval. The geometric decrease of the squared norms sums
the block estimates over attempts, and that of the lengths sums the errors. We then
sum over \(K\) by the bounds for \(S\) and for the stopping averages. Since
\(\log(2T)=O(\log(2D))\), this proves \eqref{eq:R}.

\subsection{Products on moving inputs}\label{sec:products}\label{sec:A3.2}
Composition in \eqref{eq:R} preserves the decision cell. Thus one may iterate it,
interspersing fixed pointwise contractions. For nested sequences on a finite index
set use \eqref{eq:R1} instead. Expand complements as identity minus projection.
For averages couple the choice across all times and use Jensen. With \(m_1\)
factors of size at most \(D\), or indices \(0,\ldots,T\), a squared row bound \(A\)
becomes at most
\begin{equation}
\tag{A8}\label{eq:A8}
       A\big(C\log^3(2D)+C\log^2(2+T)\big)^{m_1}.
\end{equation}
For \(m_1=O(\log(2+k))\) and \(\log(2D+T)\le(1+k)^{O(1)}\), the multiplier is
a small loss \(G=\exp((1+\log(2+k))^{O(1)})\).

For a product \(B'_s\) indexed by depth, or by a common finite index, and
intervals of overlap at most \(m_0\),
\begin{equation}
\tag{A9}\label{eq:A9}
  \sum_{(r,t]}\|(B'_t-B'_r)f\|_2^2\le m_0 G\|f\|_2^2 .
\end{equation}
Telescope the product difference, discarding outer contractions in the norm.
The middle projection differences have squared bound \(m_0\) by orthogonality of
the single increments. Split them into rows on the earlier \(r\)-cells and insert
the inner factors at \(r\) by \eqref{eq:A8}. In the finite-index case use the
prefix bound without splitting in space. Cauchy--Schwarz over the factors costs
only a further small loss.

For a source satisfying \eqref{eq:m5}, first compose any decision rows with \(B'_s\),
then use the first test. For jumps write
\[
 B'_t X_t-B'_r X_r=(B'_t-B'_r)X_r+B'_t(X_t-X_r).
\]
The two operators in the first difference are local on earlier cells. Split into
rows there and apply \eqref{eq:A9} before the first source test. Contraction and
the second test handle the other term. Thus the squared jump cost on \(J\) is
\(m_0 G M_0^2|J|\) after enlarging \(G\). Fixed sums of total absolute weight
at most a small loss are allowed by the triangle inequality. Intervals crossing
the initial depth use the single-time bound with zero extension.

\renewcommand{\thesection}{D}
\section{Detection by a quadratic chart}\label{app:D}

A large four-input average gives large Fourier coefficients of first differences. We
follow the approach to quadratic uniformity of Gowers \cite{Gowers} and Green and Tao
\cite{GT}. We track the dependence of both complexity and correlation on the test
level. We give the almost-period and spectrum arguments of Croot and Sisask \cite{CS}
and Chang \cite{Chang} in the form needed for the Bogolyubov--Ruzsa argument of
Sanders \cite{Sanders}. For the sumset estimates we use the minimal-growth argument
of Petridis \cite{Petridis}.

\subsection{Proof of the detection estimate}\label{sec:D2}

On the grid of prime order \(p\) we use uniform probability unless otherwise
indicated. We will extract a graph on which the difference of two shifts determines
the difference of their frequencies. This gives a quadratic phase on a small
neighborhood of the origin. In passing back to the line we must bound both the
logarithm of the chart complexity and that of the reciprocal correlation.

\subsubsection{A graph on a prime grid}\label{sec:D2.1}

We first rescale to \([0,1]\) and divide \(v\) by two. We choose three tests
witnessing the detection hypothesis and clip them at height \(B=(C/u)^{q/(q-2)}\).
The tail of the \(q\)-test has square norm at most \(B^{1-q/2}\), while the tail of
either of the two other tests has \(L^{q'}\) norm at most \(B^{-(q-2)/q}\). In
telescoping the change we use \eqref{eq:1} with four square norms for the first tail
and with \(2,q,q',2\) for the other two. For sufficiently large \(C\) the remaining
form has modulus at least \(u/4\). We divide each clipped test by \(B\).

We extend the functions by zero to the circle of length 16. Four integrations by
parts bound the absolute sum of the Fourier coefficients of the periodized smooth
kernel on the square of side 16 by a uniform constant. Thus for some Fourier mode the
progression average has modulus \(\ge c u B^{-3}\), including the fixed change to
probability measure. By \(mx+nt=(m-n)y_0+ny_1\) we can absorb the two characters into
the inputs.

On a sufficiently fine prime grid \(G=\mathbb Z/p\), \(p>5\), we replace the
modulated functions by their averages over successive cells of length \(16/p\). The
resulting unweighted progression average on \(G^2\) has modulus
\(\ge\epsilon=c' u B^{-3}\). For continuous functions this follows by Riemann
convergence. Approximation in \(L^2\) suffices, since cell averaging is contractive.
On both groups any two coordinates are jointly uniform, so Cauchy--Schwarz in pairs
bounds the average by the product of the four square norms. We denote the grid
residual by \(f\). Thus \(\|f\|_2\le1\) in probability measure and the other three
functions have modulus at most one.

We use \(e_p(s)=e(s/p)\), \(\Delta_h f(x)=f(x+h)\overline{f(x)}\) and Fourier
coefficients with respect to probability measure. To remove the factor at a position
\(a\) distinct from that of the residual, we put \(x=y_a\) and apply Cauchy--Schwarz
in \(x\). Expanding the square with times \(t,t+s\) gives three differences with
shifts \((j-a)s\). In their Fourier expansion the frequencies satisfy two independent
equations. Each coordinate parametrizes the solution line bijectively, since the
slopes are distinct modulo the prime. We bound the coefficient of the difference of
\(f\) by its supremum and sum the other two sequences by Cauchy--Schwarz and
Parseval. The shift in the residual runs uniformly over the group, so
\[
  \mathbb E_h \max_\xi |\widehat{\Delta_h f}(\xi)|\ge\epsilon^2 .
\]
Each maximum is at most one by Cauchy--Schwarz. With \(t_0=\epsilon^2/2\) we choose a
maximizing frequency for each shift reaching the threshold. This gives a graph
\(\Gamma\) of at least \(t_0p\) pairs \((h,\xi)\) with coefficient of magnitude at
least \(t_0\).

To count additive quadruples we sum the unitaries \(U_{h,\xi}f(x)=e_p(-\xi x)f(x+h)\)
over the graph with phases aligning the corresponding Fourier coefficients and divide
by \(p\). The resulting operator \(T\) satisfies \(\|T\|\ge t_0^2\) by testing on the
residual. Products add labels up to unit scalars, adjoints negate labels and the
trace vanishes at nonzero labels. The trace \(\operatorname{Tr}((T^*T)^2)\) dominates
the fourth power of the operator norm. Only equal-difference quadruples contribute to
the expansion, each by at most the group order before normalization. There are at
least \(t_0^8 p^3\) such quadruples in \(\Gamma\).

We call a quantity polynomial if it is bounded by \(\operatorname{poly}_q(1/u)\), and a density large
if it is at least the reciprocal of such a bound. We first extract a large subgraph
with small difference set. With \(N=|\Gamma|,\ \rho=t_0^8\) we join vertices in two
copies of the graph when their difference has at least \(\rho N/2\) representations.
There are at most \(2N/\rho\) such differences. The other differences account for at
most half the lower bound for the quadruple count. As a difference has at most one
representation per left vertex, the edge density is at least \(\alpha=\rho/2\).

A pair on the left is bad if it has fewer than \(\alpha^2 N/32\) common neighbors.
For the neighborhood \(X\) of a uniformly chosen right vertex we have
\(\mathbb E |X|^2\ge\alpha^2 N^2\), whereas the expected number of ordered bad pairs
in \(X\) is at most \(\alpha^2N^2/32\). Some \(X\) therefore satisfies
\(|X|^2-16\#\mathrm{bad}\ge\alpha^2N^2/2\). The subset \(B_0\subset X\) of vertices
with at most \(|X|/4\) bad partners thus retains at least three quarters of the
neighborhood.

Each pair of endpoints in \(B_0\) admits at least \((|X|/2)(\alpha^2N/32)^2\) paths
of length four, since at least half the neighborhood consists of good middle vertices
for both endpoints. For fixed endpoints the four edge differences determine the path,
and their alternating sum is the endpoint difference. Choosing one pair per
difference, we can therefore bound the total path count by the fourth power of the
number of available edge differences. It follows that \(K=|B_0-B_0|/|B_0|\) is
polynomial, and \(B_0\) has large density relative to \(p\).

For any nonempty finite set \(B\) of difference ratio \(K\) we have
\(|mB-mB|\le K^{2m}|B|\). To see this we choose a nonempty \(Y\subset B\) minimizing
\(k=|Y-B|/|Y|\). Adding translates \(Y+c\) one at a time gives \(|Y-B+C|\le k|Y+C|\).
Indeed, if the overlap with the preceding union is \(Y'+c\), then subtracting the
original set from this overlap gives at least \(k|Y'|\) points by minimality. These
have already been counted in the enlarged union, so the gain in size there is at most
the minimum ratio times the original gain. Each iteration costs at most the
difference ratio. Squaring the iterated bound now suffices, since
\(|P-P||Y|\le|Y+P|^2\) for \(P=-mB\). This last inequality follows by mapping one
fixed representative \(v-w\) of each difference and a point \(y\) injectively to
\((v+y,w+y)\).

It remains to make the lifted frequency differences single-valued. The set of
vertical labels in \(6B_0-6B_0\) has size at most \(K^{14}\), since its translates of
the graph are disjoint and lie in a translate of \(7B_0-7B_0\). There is a nonzero
multiplier \(a\) for which every nonzero vertical frequency \(\xi\) in this set
satisfies \(\|a\xi/p\|_{\mathbb T}>6/M\), where \(M=\lceil100K^{14}\rceil\). For
uniformly chosen nonzero \(a\) each product with a nonzero frequency is uniform among
the nonzero residues, so the union bound suffices.

We restrict to a most populated arc of length \(1/M\) in the coordinate \(a\xi/p\).
The remaining graph \(B\) has large density and polynomial difference ratio. A sum of
six differences of points of this arc lies within six arc lengths of zero, excluding
every nonzero vertical label in \(6B-6B\). We denote the domain of the remaining
graph by \(E_0\) and its frequency map by \(\xi(s)\). Lifting representations to the
graph gives a map \(\mathcal M\) on \(2E_0-2E_0\) satisfying
\begin{equation}
\tag{D.1}\label{eq:D4}
  \mathcal M(s-s')=\xi(s)-\xi(s'),\qquad \mathcal M(v+w)=\mathcal M(v)+\mathcal M(w)
\end{equation}
whenever all three arguments in the second identity belong to this domain. Indeed,
two representations of the same point give a vertical label involving four
differences, and comparison with the sum of two lifts involves six. Both vertical
labels must vanish.

\subsubsection{Small returns and symmetry}\label{sec:D2.2}

To use the local addition law we need a neighborhood on which sums stay in its
domain. For a set of characters \(S\) of \(G\) we denote by \(B(S,r)\) the set of
points where each character frequency times \(x/p\) lies within \(r\) of an integer.
Its density is at least \((r/2)^{|S|}\). Indeed, we divide each circle into the
fewest equal arcs of length at most the radius, partition the character torus into
the resulting boxes and subtract one point of a largest fiber from all the points of
that fiber. We claim that for any set \(A\) of density \(\alpha>0\) there are
characters and a radius such that
\begin{equation}
\tag{D.2}\label{eq:D5}
  B(S,r)\subset 2A-2A,\qquad
   1\in S,\quad |S|+\log(1/r)\le \operatorname{poly}(\log(1/\alpha)).
\end{equation}

We first find almost periods by sampling. With \(m=\lceil1+\log(1/\alpha)\rceil\) and
\(l=\lceil\log_2(128/\alpha)\rceil\) we consider
\(F(x)=\mathbb E_{a\in A}1_{A+A}(x+a)\), which equals one on \(A\). For the empirical
average over \(n=\lceil10^6 ml^2\rceil\) independent uniform samples from the set,
the expected \(2m\)-th power of the error in \(L^{2m}\) is at most \(2(2/n)^m m!\).
Indeed, at each point the exponential moment of a centered summand is at most
\(\cosh(t)\le e^{t^2/2}\) by convexity on \([-1,1]\). Integrating the resulting tail
bound \(2e^{-ns^2/2}\) gives the moment estimate.

At least half of the sample tuples therefore have error in norm at most \(1/(100l)\).
Averaging over diagonal translates in \(G^n\) gives a tuple whose good shifts have
density at least \(\alpha^n/2\). Subtracting one good shift from the set of good
shifts gives a set \(X\) of the same density. The empirical averages for two good
shifts are translates of one another, so \(\|F(\cdot+t)-F\|_{2m}\le2/(100l)\) for
\(t\in X\).

By telescoping, averaging over sums of \(l\) independent shifts from this set gives a
function \(F_1\) within \(1/50\) of \(F\) in the same norm. Among the frequencies
with \(|\mathbb E_{t\in X}e_p(\nu t)|\ge1/2\) we choose a maximal dissociated subset
\(\Lambda\), so there is no nontrivial relation with coefficients in \(\{-1,0,1\}\).
By maximality all the indicated frequencies lie in its signed span.

For each member of the dissociated set we rotate the character so that its real part
\(g_\nu\) has mean at least \(1/2\) on \(X\). The product
\(\prod_{\Lambda}(1+g_\nu/4)\) has mean one on \(G\), since only the constant term
survives expansion. Its mean logarithm on \(X\) is at least \(|\Lambda|/16\) by
\(\log(1+t)\ge t-t^2\) on \([-1/4,1/4]\) and at most \(\log(p/|X|)\) by Jensen's
inequality. The density bound for the shifts now gives the required bound on the
number of characters.

We may now take \(S=\Lambda\cup\{1\}\) and \(r=\alpha/(1024|S|)\). By convolution and
Parseval the absolute coefficient sum of \(F\) is at most \(\alpha^{-1/2}\). For the
large frequencies we use the signed span, and for the others each averaging step
reduces the multiplier by at least a factor of two. Hence \(F_1\) changes by at most
\(\alpha^{-1/2}(2\pi |S|r+2^{1-l})<1/8\) under the indicated returns. By the power
mean inequality the average absolute error on any translate of \(A\) is at most
\(\alpha^{-1/(2m)}/50\). Comparing averages on the original set and on its translate,
we conclude that \(F(x+h)>0\) for some \(x\in A\) for each such return \(h\).
Positivity gives the desired difference of two sums, proving \eqref{eq:D5}.

We apply \eqref{eq:D5} to \(E_0\) and write \(B_r=B(S,r)\) for the resulting
neighborhood and \(K_0=B_{r/100}\) for the smaller one. For the rest of this
subsection a quantity is controlled if it is at most \(\exp(\operatorname{poly}(1+\log(1/u)))\), so that its
logarithm is bounded by a polynomial in the logarithm of \(1/u\).

We next show that the local frequency map is nearly symmetric on a smaller
neighborhood. We choose a point \(s_0\) of the domain in a most populated \(S\)-box
of side \(r/100\). Subtracting this point from the part of the domain in the box
gives \(E_1\subset K_0\) with \(s_0+E_1\subset
E_0\). The reciprocal of its density is controlled. We align the original
correlations for these shifts. By \eqref{eq:D4}, with \(F(x)=f(x+s_0)\) and
\(G_1(x)=\overline{f(x)} e_p(-\xi(s_0)x)\), there is a weight \(|w|\le1_{E_1}\) such
that
\[
  J=\left|\mathbb E_{x,t}G_1(x)F(x+t)w(t)e_p(-\mathcal M(t)x)\right|
   \ge t_0 |E_1|/p .
\]
We localize the first variable by writing \(x=a+v\) and inserting \(1_{K_0}(v)\).
Averaging over \(a\) multiplies the original average by the density of the window, so
we may fix \(a\) for which the modulus is at least \(j=J|K_0|/p\). We absorb the
phase involving \(a\) into \(w\). With \(U(v)=1_{K_0}(v)G_1(a+v)\) and
\(V(v)=1_{B_{2r/100}}(v)F(a+v)\), Cauchy--Schwarz in the shift removes \(w\) and
gives
\[
  j^2\le\mathbb E_{t,x,y}U(x)\overline{U(y)}
   V(x+t)\overline{V(y+t)} e_p(-\mathcal M(t)(x-y)).
\]
Every nonzero summand has \(t\in B_{3r/100}\). To isolate the antisymmetric part of
the phase we put \(z=t+x+y\) and \(A(x,y)=\mathcal M(x)y-\mathcal M(y)x\). By local additivity the
phase becomes \(-\mathcal M(z)x+\mathcal M(x)x+\mathcal M(z)y-\mathcal M(y)y-A(x,y)\). At fixed \(z\) the factors
other than \(1_{K_0}(x)1_{K_0}(y)e_p(-A(x,y))\) have the form
\(P_z(x)\overline{P_z(y)}\), where
\(P_z(x)=U(x)\overline{V(z-x)}e_p(-\mathcal M(z)x+\mathcal M(x)x)\). Since
\(\mathbb E_z\|P_z\|_2^2\le1\), the kernel containing the antisymmetric phase has
operator norm at least \(j^2\) in probability measure. The squared Hilbert--Schmidt
norm of its product with its adjoint therefore gives
\[
  j^8\le\mathbb E_{x,x'}1_{K_0}(x)1_{K_0}(x')
   \left|\mathbb E_y1_{K_0}(y)e_p(-A(x-x',y))\right|^2 .
\]
Thus the differences with inner modulus \(\ge j^4/2\) form a set
\(H_0\subset K_0-K_0\) of density at least \(j^8/2\). For \(t\in B_{r_1}\) with
\(r_1<r/100\), the symmetric difference of \(K_0\) and \(K_0+t\) has density at most
\(10|S|r_1\). This follows by counting the points near the endpoints of each arc,
since \(r_1\ge1/p\) for a nonzero return. Translating the inner sum now gives
\(|1-e_p(A(h,t))|\le20|S|r_1/j^4\) for \(h\in H_0\). We can choose \(r_1\) with
controlled reciprocal so that this is at most \(10^{-5}J\). On \(2H_0-2H_0\) the
bound increases by at most a factor of four by \eqref{eq:D4}.

The quadratic phase will involve half of the antisymmetric form. We therefore apply
\eqref{eq:D5} to \(H_0\) and adjoin the resulting characters \emph{divided by two in
the field} to \(S\). Taking the minimum of the two new radii gives \(\mathcal B=B(S_*,r_*)\)
with
\begin{equation}
\tag{D.3}\label{eq:D6}
  \begin{gathered}
   1\in S_*,\quad n_*=|S_*|,\quad n_*+\log(1/r_*)\le \operatorname{poly}_q(\log(1/u)),
   \\
    \|A(x,t)/(2p)\|_{\mathbb T}<J/1000 \quad(x,t\in \mathcal B).
  \end{gathered}
\end{equation}
In the last expression we first form \(A(x,t)/2\) \emph{in \(G\)} and then evaluate
the character. Indeed, the divided characters ensure that \(x/2\in2H_0-2H_0\), and by
local additivity \(\mathcal M(x)=2\mathcal M(x/2)\). All the intermediate partial sums lie in
\(B_r\).

\subsubsection{Lifting the local homomorphism}\label{sec:D2.3}

We now pass from local addition on the grid to a homomorphism on a lattice. We order
\(S_*\) with 1 first and write \(\theta\) for the vector of its least nonnegative
representatives divided by \(p\). On the full lattice
\(\mathcal L=\mathbb Z^{n_*}+\mathbb Z\theta\) the map \(\pi(\theta x-m)=x\bmod p\) is
well defined by the first coordinate. To keep all partial sums inside the
neighborhood we need a basis \(b_i\) satisfying
\begin{equation}
\tag{D.4}\label{eq:D7}
  \sum_i |n_i|\,|b_i|\le4^{n_*} |z|\quad\text{for } z=\sum_i n_i b_i.
\end{equation}
We construct the basis by induction on the dimension. A shortest nonzero vector is
primitive and hence extends to an integral basis by the Euclidean algorithm. Its
orthogonal complement therefore carries the projected lattice. We apply the induction
hypothesis there and lift each basis vector with displacement in the first direction
at most half the shortest length. By minimality every nonzero projected length is at
least \(\sqrt3/2\) times the shortest length, so the lift increases length by a
factor of at most \(2/\sqrt3\). The triangle inequality bounds the contribution of
the first basis vector by \(|z|\) plus the total contribution from the lifts. This
proves \eqref{eq:D7} by induction, since in dimension one the left side equals \(|z|\).

We call a basis vector small if \(|b_i|\le r_*/100\). The homomorphism
\(M:\mathcal L\to
G\) is specified by the values \(\mathcal M(\pi b_i)\) on the small basis vectors and zero
on the others. For \(\|z\|_\infty\le
r_*/(100\sqrt{n_*}\,4^{n_*})\), the bound \eqref{eq:D7} ensures that the expansion uses only
small vectors and that the image of every partial sum of signed steps stays in the
return neighborhood. Repeated application of \eqref{eq:D4} therefore gives
\(M(z)=\mathcal M(\pi z)\).

\subsubsection{A localized correlation}\label{sec:D2.4}

We return to the correlation involving \(w,G_1,F,J\) in \S\ref{sec:D2.2}, before the
choice of the center \(a\). The preceding construction allows us to localize both
endpoints at radius \(\sigma=r_*/(100\sqrt{n_*}\,4^{n_*})\). We use a smooth window \(\chi\)
equal to one on the concentric half cube and supported in the cube of radius
\(\sigma\), with \(0\le\chi\le1\). The derivative bounds follow from the construction
in \S\ref{sec:D2.5}. We write \(\chi_{\mathrm{per}}(v)=\sum_m\chi(\theta v-m)\). By
the density bound for a Bohr set, its grid mean \(\nu\) satisfies
\(\log(1/\nu)\le \operatorname{poly}_q(1+\log(1/u))\).

We write the two independent endpoints as \(x=a+u', x+t=b'+v'\) and average over
\(a,b',u',v'\), inserting the windows in \(u',v'\). For each fixed pair of window
variables the centers give independent uniform endpoints. The modulus of the average
is therefore \(J\nu^2\). On the support of the integrand \(D_0=b'-a\) belongs to
\(B_{3r/100}\), so local additivity gives \(\mathcal M(t)=\mathcal M(D_0)+\mathcal M(v')-\mathcal M(u')\). With
\(Q(x)=\mathcal M(x)x/2\) defined in the field, the mixed term satisfies
\[
  -\mathcal M(v')u'=Q(v'-u')-Q(v')-Q(u')+A(u',v')/2 .
\]
By the symmetry estimate the last character can be discarded at a cost of at most
\(J\nu^2/10\) \emph{after averaging over the centers}. Indeed, for fixed window
variables the translated endpoints are independent and both \(L^1\) norms are at most
one. We can therefore fix centers for which the remaining average over the two window
variables has modulus at least \(J\nu^2/2\). Up to a constant of modulus one the
integrand is \(C_1(u')C_2(v')C_3(v'-u')\), where
\[
  \begin{aligned}
   C_1(u')&=\chi_{\mathrm{per}}(u')G_1(a+u')e_p(-\mathcal M(D_0)u'+\mathcal M(u')a+Q(u')),\\
   C_2(v')&=\chi_{\mathrm{per}}(v')F(b'+v')e_p(-\mathcal M(v')a-Q(v')),\\
   C_3(t')&=w(D_0+t')e_p(Q(t')) ,
   \end{aligned}
\]
and the factors are set to zero off their respective supports. Here
\(\chi_{\mathrm{per}}\) is the grid window, and each factor has square norm at most
one. Expanding \(C_3\) in Fourier series and applying Cauchy--Schwarz to its
coefficients and those of \(C_1\) gives \(\|\widehat C_2\|_\infty\ge J\nu^2/2\) by
Parseval. Thus for some integer translate \(c\) and grid frequency \(l\) we have
\[
 \left|\mathbb E_v f(c+v)\chi_{\mathrm{per}}(v)
       e_p(-a\mathcal M(v)-Q(v)-lv)\right|\ge J\nu^2/2 .
\]
Our test is the conjugate of the factor multiplying \(f\), extended by zero off the
window.

\subsubsection{Realizing the grid test on the line}\label{sec:D2.5}

We first specify the cutoffs used in the localization and in the passage to the line.
A smooth bump of integral one and order two on \([-1,1]\) is obtained by normalizing
\(\exp(-1/(1-x)-1/(1+x))\) there and extending by zero. Cauchy's estimate on a circle
of radius half the distance to the nearer endpoint, followed by maximization of
\(t^{-m}e^{-c/t}\), bounds the derivatives by \(C^{m+1}(m!)^2\). Convolving interval
indicators with dilates of the bump gives the cutoffs above. Convolving
\(1_{[-1/2,1/2]}\) with a dilate supported in \((-1/4,1/4)\) gives
\(0\le\rho\le1\) supported in \((-1,1)\) with \(\sum_n\rho(y-n)=1\).
At transition width \(a\) derivatives of order \(m\) cost an extra \(O(1/a)^m\).

For an integer \(v\) in the window we take the representative \(z=\theta v-m\) in the
support of \(\chi\). The phase of the test paired with \(f\) is a polynomial of
degree at most two in the integer coordinates of \(z\) in the basis \(b_i\). Indeed,
\(\mathcal M(v)=M(z)\) and \(v\bmod p=\pi z\), and the two maps \(M,\pi\) are homomorphisms.
We lift the coefficients from the field, divide by \(p\), change coordinates and
symmetrize. The resulting test is \(\chi(z)e(z^tTz+b^tz)\) with \(T\) real symmetric.

The coefficients obtained by this change of basis need not be bounded. We write
\(T=T_1+J'\) as the sum of a bounded matrix and an integral symmetric matrix and
write \(b=b_1+j'\) as the sum of a bounded vector and an integral vector. In
\(b^tz\) the integral part contributes only \(v(j')^t\theta\) modulo one. For the
quadratic part we have
\[
 z^t J'z\equiv 2v\theta^t J'z-v^2\theta^t J'\theta\pmod 1 .
\]
Writing \(2J'\theta=\gamma+j\) with \(\gamma\) bounded entrywise by one and \(j\)
integral, we have \(vj^tz\equiv v^2 j^t\theta\pmod1\). Thus we may reduce the
exterior coefficients modulo one on the grid and obtain
\[
 B(v)=e(\lambda v^2+\beta v)
       \sum_m A_0(\theta v-m)e(v\gamma^t(\theta v-m)),
 \qquad A_0(z)=\chi(z)e(z^tT_1 z+b_1^tz)
\]
with \(\lambda,\beta\in[0,1)\) and \(|B|\le1\) on the integers.

To pass from cell averages to a smooth test we use a smooth function \(0\le c_1\le1\)
supported in \((0,1)\) and equal to one except within strips of width
\(c_2(J\nu^2)^2\) at the endpoints, where \(c_2\) is a small absolute constant. We
extend \(B\) to real \(v\) by the formula \(c_1(\{v\}) B(\lfloor v\rfloor)\). The
extension has the same form in the real variable \(v\), with
\[
 \begin{gathered}
 \Theta'=(\theta,1),\quad G'=(\gamma,-2\lambda-\gamma^t\theta),\\
 A_1(Z,t)=c_1(t)A_0(Z-\theta t)
  e\big(\lambda t^2-\beta t-t\gamma^t(Z-\theta t)\big)
 \end{gathered}
\]
in place of \(\theta,\gamma,A_0\), as follows by substituting \(v-t\) with
\(t=\{v\}\). At \(v=p(y-\inf I)/(16|I|)-c\) the correlation before insertion of the
cutoff agrees with the grid moment by the definition of the cell averages on the
rescaled circle. Since the fractional part is uniform, Cauchy--Schwarz bounds the
cost of the cutoff by \(\sqrt{2c_2}\,J\nu^2\). We lose at most an absolute factor in
removing the modulation of the tested slot and reversing the initial normalizations.

We check that the affine substitution \(v=\alpha y+\beta_0\) gives a chart of the
required form. Reducing \(\beta_0\Theta'\) and \(\beta_0 G'\) modulo integral vectors
gives bounded vectors \(d_1,d_2\). After reindexing the lattice the argument of the
cutoff is \(Z+d_1\) with \(Z=\alpha\Theta' y-n\). In \(\beta_0(G')^t Z\) the integral
vector part contributes only a linear phase in \(y\) modulo one, and we absorb
\(d_2^t Z\) into the cutoff. Apart from \(y\alpha(G')^t Z\), all exterior terms are
ordinary phases of degree at most two. To represent the remaining term we adjoin the
horizontal coordinates \(\alpha G'\) with periodizing cutoffs \(\rho\). The matrix
with the identity in the lower left block and zero elsewhere now gives \eqref{eq:2}.

The dimensions and the logarithms of all reciprocal transition widths are bounded by
\(\operatorname{poly}_q(1+\log(1/u))\). The affine coefficients inside the cutoff are bounded. In a
derivative of order \(m\) of a quadratic exponential there are at most \((m+1)^m\)
partitions into singletons and pairs. The product rule costs at most the number of
factors raised to the power \(m\), and \(\prod m_i!\le m!\) when the orders sum to
\(m\). These bounds give \eqref{eq:2} with fixed order, for instance ten, after
increasing the polynomial bound on \(\log H\). The grid size \(p\) enters only
through unrestricted frequencies.

The only dependence on \(q\) comes from the initial clipping, whose logarithmic cost
is bounded by \(1+\log(1/u)\) times a constant depending on \(q\). All subsequent
logarithmic bounds involve a fixed number of polynomials of absolute degree. This
proves \eqref{eq:D}.

\renewcommand{\thesection}{P}
\section{Prediction for two charts}\label{app:P}

\subsection{The common list}\label{sec:P1}

A list per depth would give no path bound on inherited columns. In \eqref{eq:P}
we separate time on one initial interval of lengths and sum the errors outside it
before inserting predictions, obtaining one list for the entire tree.

\subsection{Coordinates and normalization}\label{sec:P2}

We denote the chart slots by \(i,j\), the free slots by \(a,b\) and the common top by
\(J\). In these positions we write
\[
  \mathcal{K}_I(F,Z)=H_I^S(\phi_i,\phi_j,F,Z)
\]
for the form with two fixed bounded charts of complexity \(H\). Using the two free
sites as coordinates, we write \(u=y_a,\ v=y_b,\ t=(v-u)/(b-a)\) and absorb the
constant Jacobian into the kernel.

Throughout the proof \(r=|I|\), \(B\ge1\) and \(X=1+B+\log H\). We prove \eqref{eq:P}
under the row and depth hypotheses of \S\ref{sec:2}, using the cutoffs constructed in
\S\ref{sec:D2.5} of Appendix~\ref{app:D}.

\subsection{Proof of the prediction estimate}\label{sec:P3}

\subsubsection{Bump rows}\label{sec:P3.1}

We first derive the square estimates needed when the predictions introduce several
modulations at once. For the two varying families \(F_I,Z_I\) we suppress the cell
indices on the inputs. By hypothesis any collection of scalar rows supported on their
respective cells with squared Bessel bound \(A^2\) gives square-sum norms at most
\(A E_F,A E_Z\), respectively. At any one depth the norms are bounded by \(E_F,E_Z\).
Multiplication by a fixed function of modulus at most one preserves both properties.

In normalized \(u,v\) coordinates the kernel is a sum of products of mean-zero bumps
\(\zeta,\zeta'\) supported inside \((0,1)\), of \(C^4\) norm at most one. The
coefficients have a summable majorant independent of the cell. Indeed, both marginals
vanish, so integrating once from the left in each variable gives a double primitive
supported in the interior. We expand the primitive periodically, multiply by fixed
interior cutoffs equal to one on its support and differentiate in both variables.
Each differentiated factor has mean zero. Sixteen integrations by parts in the
Fourier expansion before differentiation give summability even after the factor
\(C(1+|m|)^5(1+|n|)^5\) needed to normalize the bumps. We write
\(\zeta_I(y)=\zeta((y-\inf I)/r)\).

With a fixed multiplier of modulus at most one absorbed into the input, the mean-zero
rows \(r^{-1/2}\int_I\zeta_I F\) are Bessel. For \(V\subsetneq I\) the corresponding
Gram entry is \(O((|V|/|I|)^{3/2})\), by subtracting the value of the larger bump at
the midpoint of \(V\). Disjoint cells give zero, and summation over ancestors and
descendants gives bounded absolute row and column sums.

The cost of simultaneous modulations will depend on the number of scales at which
frequencies separate. The frequencies in
\[
  \Gamma=\{\beta+n\cdot\Theta: n\in\mathbb Z^m,\ |n|_\infty\le M\}
\]
have nonzero differences in at most \(\operatorname{poly}(m+\log(2M))\)
dyadic annuli by \S\ref{sec:annuli}. Indeed these are integer rows of size
at most \(2M+2\) in dimension \(m+1\), adjoining \(\beta-\gamma_0\) to
\(\Theta\) to include nonzero distances to any fixed \(\gamma_0\).
Each logarithmic interval meets at most its length plus two unit bins.

At each dyadic length \(r\) we allow any subset \(\Gamma_r\) whose frequencies are
separated by at least \(1/r\). We claim that the rows
\begin{equation}
\tag{P.2}\label{eq:P16}
  r^{-1/2}\int_I \zeta_I(y)e(\gamma y)F(y)\,dy,\quad\gamma\in\Gamma_r
\end{equation}
have Bessel bound \(\operatorname{poly}(m+\log(2M))\). For fixed \(r,\gamma\) we sum over the full
lattice of translates. After periodizing the Fourier variable \(r(\xi+\gamma)\)
modulo one, we apply Parseval to bound the sum of squares by
\[
  C\int|\widehat F(\xi)|^2
    \min(|r(\xi+\gamma)|^2,|r(\xi+\gamma)|^{-6})\,d\xi.
\]
Indeed, before periodization the Fourier integrand is \(r^{-1/2}\widehat
F(v/r-\gamma)\widehat\zeta(-v)e(o_s v/r)\) times \(e(nv)\) for the translate
\(o_s+nr\). In summing over periods we apply Cauchy--Schwarz with
\(\sum_{j\in\mathbb Z}(1+|v+j|)^{-2}\le C\) for \(0\le v\le1\). Mean zero gives the
weight near the origin and four integrations by parts give the decay at infinity.

For each dyadic bin \([2^l,2^{l+1})\) of \(r|\xi+\gamma|\), the distance count allows
only polynomially many lengths. At each length the separation permits \(O(1+2^l)\)
summands. The displayed weight is summable over the bins even with this multiplicity,
which proves the claim. Summing the scalar bounds also allows us to multiply the
common input by a fixed vector of norm at most one and take all components in
\eqref{eq:P16}. The arguments apply first to smooth inputs and then by approximation
in square norm.

\subsubsection{Separation and the time variable}\label{sec:P3.2}

We first separate the two free coordinates and time directly in the chart formula
\eqref{eq:2}. With \(n=\dim\vartheta_i+\dim\vartheta_j\) and \(X_0=1+\log H\) we will
obtain an exact expansion
\begin{equation}
\tag{P.3}\label{eq:P17}
  \phi_i(y_i)\phi_j(y_j)=
   \sum_\tau c_\tau\,p_{\tau,a}(u)p_{\tau,b}(v)\,Q_\tau(t).
\end{equation}
The three factors are bounded charts of dimension \(n\) with the same concatenated
horizontal vector \(\vartheta\). In each of the three positions the matrix and exterior
quadratic coefficient are independent of \(\tau\). The exterior linear frequencies
are each a fixed frequency plus rational combinations of \(\vartheta\), with common
denominator and numerators bounded in absolute value by \(\exp(\operatorname{poly}(X_0))\). We can assign
sizes \(s_\tau\ge1\) to the terms so that
\[
  \begin{gathered}
   \sum_{s_\tau\ge T}|c_\tau|\le \exp(\operatorname{poly}(X_0))T^{-100},\\
   \#\{\tau:s_\tau\le T\}\le \exp(\operatorname{poly}(X_0))(3T)^{3n},\qquad
   \log H_\tau\le \operatorname{poly}(X_0+\log s_\tau).
  \end{gathered}
\]
Use the zero-frequency embedding of \S\ref{sec:2} if needed.

For one slot \(l=i,j\) put \(h=l-a,\ d'=b-a,\ v_0=h/d',\ u_0=1-v_0,\ S_l=h(h-d')\). Use its data \(\vartheta,C_{\rm ch}\). With
\(U=\vartheta u,\ Z=\vartheta t,\ V=U+d'Z\), we introduce representatives
\(A=U-m_a,\ B'=V-m_b,\ W=Z-m_t\) using translates of smooth bumps supported in
\([-1,1]\) to form a partition of unity in each coordinate. For the original
summation index \(m\) we put \(p=m_a+hm_t-m,\ q=m_a+d'm_t-m_b\). The bracket phase
then satisfies
\begin{equation}
\tag{P.4}\label{eq:P18}
  \begin{aligned}
   (U+hZ)^t C_{\rm ch}(A+hW+p)
   &=u_0 U^t C_{\rm ch} A + v_0 V^t C_{\rm ch} B' + S_l Z^t C_{\rm ch} W\\
   &\quad +(U+hZ)^t C_{\rm ch}p-v_0 V^t C_{\rm ch} q .
   \end{aligned}
\end{equation}
The identity follows from \(B'=A+d'W+q\) and retains the full nonsymmetric matrix.
The ordinary square satisfies \(y_l^2=u_0u^2+v_0v^2+S_lt^2\). The integer vectors
\(p,q\) have supremum norms at most \(H+10,10\), respectively. We impose the
condition on \(q\) by a smooth bump of \(B'-A-d'W-q\) equal to one at zero and zero
at every other integer.

Combining the two slots, we expand the resulting compactly supported amplitude in
\(3n\) variables on a box of period four. We exclude the other periods by multiplying
the expansion by bumps equal to one on \([-1,1]\) and supported inside \((-2,2)\).
The sums over \(m_a,m_b,m_t\) now separate into the three asserted charts. To bound
each by one we divide it by \(5^n\) and include the compensating factors in
\(c_\tau\).

We set \(s_\tau=\max(1,\|\ell\|_\infty)\) for Fourier index \(\ell\). Differentiating
\(3n+102\) times in a coordinate of largest frequency costs at most \(\exp(\operatorname{poly}(X_0))\).
Summation over shells, including the choices of \(p,q\), gives the asserted bounds.
In particular the time matrix and exterior quadratic coefficient are
\(\operatorname{diag}(S_iC_i,S_jC_j)\) and \(S_i\lambda_i+S_j\lambda_j\).

We next determine which lengths can give a large Fourier coefficient after rescaling
a time chart. For a bounded time chart \(Q\) of complexity \(H_1\) we put
\[
  A_r(Q)=\sup_\xi\left|\int \zeta_0(z)Q(rz)e(-\xi z)\,dz\right|
\]
where the fixed smooth nonnegative probability bump is a positive constant on
\([-1,1]\) and supported in \([-2,2]\). For \(0<\epsilon<1/2\) we set
\(Y=1+\log H_1+\log(1/\epsilon)\). We claim that \emph{all} the charts with the same
horizontal vector, matrix and quadratic coefficient admit a common initial interval
of lengths \(\mathcal{R}\). It contains every \(r\) for which \(A_r(Q)>\epsilon\) for
at least one of the charts. On this interval, for \(|t|\le2r\), we have
\begin{equation}
\tag{P.5}\label{eq:P19}
 \begin{gathered}
 Q(t)=e(\lambda_* t^2)\sum_\nu a_\nu e(\gamma_\nu t),\\
 |\lambda_*|r^2\le \exp(\operatorname{poly}(Y)),\qquad \sum|a_\nu|\le \exp(\operatorname{poly}(Y)).
 \end{gathered}
\end{equation}
The coefficient \(\lambda_*\) is common to all the charts. Up to a tail of absolute
mass \(e^{-B_1}\), the number of modes and the integer frequency bound in
\(\gamma_\nu\in\beta+\vartheta\cdot\mathbb Z^n/L_1\) are at most \(\exp(\operatorname{poly}(Y+B_1))\), with a
common denominator \(L_1\le \exp(\operatorname{poly}(Y))\). The modes and coefficients stay fixed throughout
the interval of lengths.

At a qualifying length set \(g(z)=\zeta_0(z)Q(rz)\). Use the returns of
\S\ref{sec:returns}, taking \(q_0\) the product of the matrix denominators.
The translation law with \(c=1\), including an \(O(\eta)\) cost for moving
\(\zeta_0\), gives
\[
 \|g(\cdot+h)-e(\mathcal L\,\cdot+c_h)g\|_1\le W_0\eta,\qquad
 W_0\le \exp(\operatorname{poly}(1+\log H_1)).
\]
If \(|\mathcal L|\ge1\), the spacing bound of Appendix~\ref{app:R} gives
\(\sum_j|\widehat g(\xi-j\mathcal L)|^2\le6\|g\|_2^2\) since the support has
length four. Neighboring moduli differ by at most \(W_0\eta\). Starting above
\(\epsilon\) gives more than \(24\|\zeta_0\|_2^2/\epsilon^2+1\) consecutive terms
above \(\epsilon/2\) for \(\eta=c_1\epsilon^3/(1+W_0+\|K\|)\) with \(c_1\)
sufficiently small. This contradicts the square bound, proving \(|\mathcal L|<1\)
for every return. This choice also ensures \(2\eta+2\|K\|\eta^2<1\).
The return lemma gives a rational isotropic projection with both its height and
\(r|R'\vartheta|+r^2|\lambda_*|\) bounded by a common \(D_1\le \exp(\operatorname{poly}(Y))\), since
\(\log q_0\le n^2\log H_1\). For each of the finitely many isotropic projections
of this height, including zero, the two inequalities
\(r|R'\vartheta|\le D_1,\ r^2|\lambda_*|\le D_1\) give an initial interval.
Fix the projection with largest endpoint, possibly infinite. This one interval
\(\mathcal R\) covers all qualifying lengths for all charts with the shared data.

On \(|t|\le2r\) throughout \(\mathcal R\), use \S\ref{sec:residues} with
\(D'=2D_1+\sqrt n H_1\) by the support condition. Its parameter \(B\) can be
taken at most \(\exp(\operatorname{poly}(Y))\) by \eqref{eq:2}. Keep the exterior quadratic intact.
With \(T\) equal to the mass bound times \(e^{B_1}\) (increased to at least one),
the tail is at most \(e^{-B_1}\) and the count and integer frequency bound are
at most \(\exp(\operatorname{poly}(Y+B_1))\). The modulus and frequency denominator are common because
only the shared matrices and \(D'\) enter them. This proves \eqref{eq:P19}.

\subsubsection{Discarding the time-chart errors with an absolute sum}\label{sec:P3.3}

Outside the common interval we know that each Fourier coefficient is small. We need
to sum the errors over arbitrarily many lengths. For fixed bounded multipliers in the
free slots and inputs as in \S\ref{sec:P3.1} we denote by \(T_I(Q)\) the resulting
normalized two-input form with the extra factor \(Q(t)\), multiplied by \(r\).

At one length the sum of the moduli is at most \(C A_r(Q) E_F E_Z\). Indeed, after
rescaling the two free variables to \([0,1]\), we use the tensor expansion into bumps
and convolution by \(\zeta_0(z/(b-a))Q(rz/(b-a))\), dividing by the constant value of
the bump on its plateau. The supremum of the Fourier transform of this kernel is
\(|b-a|A_r(Q)\). Plancherel gives the bound on each cell, and Cauchy--Schwarz at the
given depth sums the products of the two unnormalized input norms. A uniform error on
\(|t|\le r\) satisfies the same estimate with its supremum in place of \(A_r\).

For the factor \(e(\lambda t^2+\gamma t)\), on lengths satisfying
\(|\lambda|r^2\le D_1\), the absolute sum over all cells is at most
\(C(1+D_1)E_F E_Z\). Indeed, for the difference of the quadratic exponential from
one, the preceding depth estimates sum geometrically to \(O(D_1)\) times the product
of the input bounds. The linear phase separates in the two free variables. For this
term we use the tensor bumps, \eqref{eq:P16} with a single fixed modulation, the row
hypothesis and Cauchy--Schwarz.

To sum over lengths we group them according to the largest Fourier coefficient. We
will prove the band estimate
\begin{equation}
\tag{P.6}\label{eq:P20}
  \sum_{\tau/2<A_r(Q)\le\tau}|T_I(Q)|
   \le \tau \operatorname{poly}(1+\log H_1+\log(1/\tau)) E_F E_Z,\quad 0<\tau\le1 .
\end{equation}
We apply \eqref{eq:P19} at threshold \(\tau/2\) (or \(\tau/4\) at the upper endpoint)
and truncate the series with tail mass at most \(\tau/(1+D_1)\). The preceding
fixed-modulation estimate bounds the total contribution of the tail by
\(O(\tau E_F E_Z)\). With \(N,A\) denoting the number of retained terms and the sum
of the absolute values of their coefficients, respectively, we set
\(U=100(1+N)(1+A)/\tau\).

We first treat the lengths for which \(|\lambda_*|r^2>1/U\) or \(1/U\le
r|\gamma-\gamma'|\le U\) for some distinct frequencies. Since the separation
threshold has logarithm polynomial in the parameter of \eqref{eq:P20}, the quadratic
bound and the annulus count of \S\ref{sec:P3.1} leave only polynomially many such
lengths. We use the original single-length estimate on each of them.

At the remaining lengths we group frequencies whose mutual distance is less than
\(1/(Ur)\). This relation is transitive since we have excluded the intermediate
distances. We replace each group by one representative with the signed sum of the
coefficients and replace the quadratic exponential by one. Apart from the tail
already estimated, the uniform errors on \(|t|\le2r\) sum over lengths to at most
\(C A(1+N)/U\). Indeed, \(\sum_r|\lambda_*|r^2\le C/U\), and for each possible
representative \(\alpha\) we have
\(\sum_{r:\,r|\gamma-\alpha|<1/U}r|\gamma-\alpha|\le2/U\).

At a single length the error in these replacements is at most \(C A/U\). To estimate
one grouped coefficient we test the grouped sum against \(\zeta_0\) at the
representative frequency. The contribution of the other representatives is at most
\(C A/U\) by one integration by parts. The original Fourier coefficient is bounded by
\(\tau\), and the discarded tail is bounded by its absolute mass. Thus each grouped
coefficient is \(O(\tau)\).

The separated phases now give paired rows \eqref{eq:P16} in the free variables with
modulations \(\mp\alpha/(b-a)\). Even after division by the slope difference the
representatives have the separation required for the row bound. The two square-sum
bounds and Cauchy--Schwarz prove \eqref{eq:P20}. The zero band contributes nothing by
the single-length estimate. Summing \eqref{eq:P20} over successive dyadic bands down
from \(\epsilon\) gives a total bound of
\(\epsilon \operatorname{poly}(1+\log H_1+\log(1/\epsilon)) E_F E_Z\).

We return to \eqref{eq:P17} and retain the terms with
\(s_\tau\le T=\exp(C(B+1+\log D_0))\), where \(D_0=\exp(\operatorname{poly}(X_0))\) dominates the constants
in the separation. The discarded terms contribute at most \(D_0 T^{-100} \operatorname{poly}(X_0+\log
T) E_F E_Z\) by summing \eqref{eq:P20} on each dyadic size shell. For the retained
terms we use the common interval of \eqref{eq:P19} at threshold \(1/T\) with a common
upper bound on the complexities. Outside this interval, \eqref{eq:P20} and the
small-band estimate give a total contribution at most \(D_0
T^{-1} \operatorname{poly}(X_0+\log T)E_F E_Z\). Inside the interval we keep the tail mass of each
series at most \(1/(T(1+D_1))\). The fixed-modulation estimate bounds the total
contribution of these tails by \(C D_0 T^{-1} E_F E_Z\).

For sufficiently large \(C\) in the definition of \(T\) the three errors sum to at
most \(e^{-B}E_F E_Z\). On \(\mathcal{R}\) the retained series also approximates the
product pointwise within \(e^{-B}\) for \(|t|\le2r\), since all factors in
\eqref{eq:P17} are bounded. Outside \(\mathcal{R}\) we use only the summed estimate.

To obtain the list in \eqref{eq:P} we pair each retained term of \eqref{eq:P17} with
each retained frequency in \eqref{eq:P19}. The factor \(e(\gamma_\nu t)\) separates
into linear modulations of the two free charts with frequencies
\(\mp\gamma_\nu/(b-a)\). We take the retained coefficients on \(\mathcal{R}\) and
zero elsewhere. The common quadratic coefficient satisfies the required bound, and
the two fixed free factors in each term of \eqref{eq:P} are bounded charts of the
form \eqref{eq:2}. The logarithms of the count, the absolute coefficient sum and the
new chart complexities are polynomial in \(X\). A single increase of the fixed order
suffices, since the separated cutoffs are fixed-order bumps times characters whose
frequencies are included in the complexity. This proves \eqref{eq:P} with no
exceptional lengths.

\paragraph{Optional first-moment corollary.}
For the bumps of \S\ref{sec:P3.1}, if a fixed Hilbert-valued
function \(F\) has mean norm at most \(m\) on every tree cell, then
\begin{equation}
\tag{P.1}\label{eq:P15}
  \sum_{I}\frac1r\left\|\int_I\zeta_I F\right\|^2\le C m^2|J| .
\end{equation}
To see this we partition \(J\) at the first missing children, including the children
of the last cells. Each piece \(U\) has mean norm at most \(2m\) by the hypothesis on
its parent. The Bessel bound applies coordinatewise to the piecewise constant
averages. The remainder on \(U\) has mean zero, so subtraction of a constant from the
bump bounds its contribution by \(4m|U|^2/r\) in an integral over \(I\supset U\).
Cauchy--Schwarz with weights \(|U|/r\) bounds the squared normalized error by
\(16m^2\sum_{U\subset I}|U|(|U|/r)^2\). For each piece the squared length ratios sum
geometrically over its ancestors, proving the estimate.

\renewcommand{\thesection}{A}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\section{The projected four-point estimate}\label{app:A}

\subsection{Statement, conventions and plan}\label{sec:A1}

We adapt the localization and counting arguments of \cite[\S\S6--9]{OpenAI}.
Even on one path the projection depths can differ. Both tests in \eqref{eq:m5}
enter \eqref{eq:A18} and the lists in \S\ref{sec:A11.2}.

Use \eqref{eq:2} for the scalar parts, with all conventions of Section~\ref{sec:main2}
and the slope vectors of Appendix~\ref{app:F}. For one family its physical output is
\begin{equation}
\tag{A1}\label{eq:A1}
 \pi\Pi_s Z_s=\sum_{v\ {\rm available}} c_{v,I}\phi_v
                 \quad\text{on } I,\qquad s=s(I).
\end{equation}

Fix the order \(c_0\), a positive integer \(b_{\rm bud}\) and \(0<\theta<1\).
Put \(D_{\mathrm{in}}=\exp(k^{b_{\rm bud}})\), \(h=\exp(-2k^\theta)\).
Allow \(G_1(k)=\exp((1+\log(2+k))^4)\) in \eqref{eq:A2}, including the
stronger hypotheses with \(G_1=1\). Nonzero kernels lie in the original
block of \(N\) consecutive depths in \eqref{eq:C}.

\begin{itemize}
\item On each cell \(Y_j=B_j+U_j\). Each \(B_j\) is a difference of two current
physical projections (zero allowed) as in \eqref{eq:A1}, each family of chart
budget at most \(D_{\rm in}\) including all inherited columns along a path.
Within each family \(Z_s\) is fixed or a current source as in \eqref{eq:m5} with
\(M_0\le\exp((1+\log(2+k))^3)\), in either case of square norm at most one
on every tree cell. Use \(\iota\) for scalar inputs. These bounds persist at every dyadic restart.

\item Contraction gives \(\|B_j\|_I\le2\). Assume \(\|U_j\|_I,\|Y_j\|_I\le2\) and
\(N_{ij,I}(Y_i,Y_j)\le 2h\) for every pair and separately \(|H_I^S(Y)|\le4h\) for the form. Only two
specified slots \(a,a'\) may have nonzero \(U\). On every dyadic subroot \(J\) we assume
\begin{equation}
\tag{A2}\label{eq:A2}
  \begin{gathered}
     \sum_{I\subseteq J}|I|\|U_j\|_I^2\le k^{b_{\rm bud}} G_1(k)|J|,\\
     \sum_{I\subseteq J}|I||H_I^S(U_a,U_{a'},B_i,B_j)|\le hk^{b_{\rm bud}} G_1(k)|J|,
    \end{gathered}
\end{equation}
where \(i,j\) are the remaining slots. Named arguments always occupy their original
slots. We need no assumption on the manner in which the errors are delayed.

\end{itemize}

\begin{projected}
There exist \(2<Q<3,\ \sigma>0,\ C_0<\infty,\ k_0\) such that for every integer \(k\ge k_0\),
every \(N\), starting depth, tree and data as above,
\begin{equation}
\tag{A4}\label{eq:A4}
  \sum_I |I||H_I^S(Y)|\le [C_0 h^\sigma(1+C_N(Q))+e^{-k}]|R|.
\end{equation}
\end{projected}

The only use of \eqref{eq:C} on auxiliary functions is in \S\ref{sec:A10}.
For the rest of this appendix we often use \eqref{eq:1} at four square norms,
\begin{equation}
\tag{A5}\label{eq:A5}
  |H_I^S(f)|\lesssim\prod_j\|f_j\|_I.
\end{equation}

For later use we write the form as a pairing in slot \(i\) with the row
\[
  D_i(u)=r_I^{-1}\int w_I(u-it,t)\prod_{j\ne i} f_j(u+(j-i)t)\,dt .
\]
The norm of this row is the supremum of the absolute value of the form over the unit
ball in the open slot. For a nonzero row the normalized conjugate attains the supremum.

The proof requires two different kinds of bounds in the scale parameter. By a \emph{main
bound} we mean \(\exp((1+k)^{O(1)})\) and by a \emph{small loss} \(G\) we mean
\(\exp((1+\log(2+k))^{O(1)})\). The exponents may increase a fixed number of times. We
shall take \(P=\lceil
h^{-\alpha}\rceil\), with \(0<\alpha<1/4\) chosen sufficiently small at the end. Until
then we use only \(P\le e^k\) for large \(k\) in the constructions. We write
\(W=(2+k+P)^{O(1)}\) for polynomial bounds, allowing a different fixed power at each
occurrence.

\paragraph{Quantitative specialization.}
For \(\theta=1/2\) and fixed \(\alpha\), order at most \(v\) means a bound
\(P^{v+o(1)}\) as \(k\) grows, uniformly in the tree. Orders add under products
and take the maximum under finite sums. Fixed powers of \(k\), small losses
and logarithms of main bounds have order zero. Our orders are independent of
\(\alpha\) and the fixed budget exponent. We track large lists by their logarithms.

First cut down to a main bound on uses per path. Select reference phases by
projection onto spans of increasing sets of columns, allowing cancellations before
forming the large mode lists. Two scales split each input into a core and a
remainder up to a small error. With two remainders, averaging over \(P\) nested
projections recovers the full pairs. We need \eqref{eq:A2} and the block comparison
with no power of \(P\) lost in the coupled energy beyond the list sizes.
With three or four cores we count edges of a finite hypergraph. A fourth-slot
remainder supplies the missing constraint through its energy.

\subsection{A path cutoff}\label{sec:A2}

We first bound the number of large rows along a path. For three fixed charts of
complexity at most \(H\), the number of cells on a path for which
\(\|D_i\|_I>\lambda_1\), where \(0<\lambda_1\le1/2\), is at most
\begin{equation}
\tag{A6}\label{eq:A6}
  C(1+\log H+\log(1/\lambda_1))^C.
\end{equation}
The point of this bound is its independence of the absolute depth. A large row on the
first cell gives a set of shifts whose differences are approximate periods. Each later
large row forces a gap in this difference set at the corresponding scale.

We write \(F(u,t)=\prod_{j\ne i}\phi_j(u+(j-i)t)\) and denote by \(r\) the length of the
first cell counted and by \(z\) its left endpoint. We consider the shifts \(v\) with
\(|v|\le c\lambda_1 r\) for which, in every factor, \(\Delta=\vartheta(j-i)v\) and
\(C_{\rm ch}^t\Delta\) lie within \(\eta\) coordinatewise of integers \(l,m'\), respectively.
These shifts have measure at least \(c\lambda_1
r(\eta/2)^{2\sum n_j}\). Indeed, we partition the fractional data on
\([0,c\lambda_1 r]\) into cubes with \(\lceil1/\eta\rceil\) intervals per axis.
Subtracting a fixed point of a largest fiber from the other points of that fiber gives
the required shifts.

After reindexing by \(l\) and writing
\(x'=\vartheta y,\ \gamma=\Delta-l,\ \gamma'=C_{\rm ch}^t\Delta-m'\), we obtain for the bracket
increment modulo one
\[
  (x')^t C_{\rm ch}\gamma + (m')^t x'+(C_{\rm ch}^t\Delta)^t\gamma+(\gamma')^t(x'-m).
\]
The last term is \(O(n(H+1)\eta)\) on the relevant supports. Translating the cutoff
costs at most \(n\eta\|\nabla\chi\|_\infty\) per summand, and there are at most
\((2H+5)^n\) summands. The ordinary quadratic phases have affine increments. Thus for a
sufficiently small fixed \(\kappa>0\) we have
\[
  F(u,t+v)=e(A_v(u-z)+B_vt+c_v)F(u,t)+O(\kappa\lambda_1/100)
\]
uniformly, with a choice of \(\log(1/\eta)\le C_\kappa(1+\log H+\log(1/\lambda_1))^C\).

On the first cell we test the row against a maximizing unit vector \(g(u)\). In the
normalized integral we can translate \(F\) by \(v\) at a cost of \(O(c\lambda_1)\),
since this amounts to translating the kernel in the opposite direction. Thus in the
variables \(((u-z)/r,t/r)\) the Fourier transform of \(g(u)w_I(u-it,t)F(u,t)\) has
modulus at least \(\lambda_1/2\) at \(-r(A_v,B_v)\).

The function being transformed has bounded squared integral and first absolute moment on
a fixed box. Hence its transform is uniformly Lipschitz and has bounded squared
integral. The latter bound also follows from Parseval on a containing square after an
arbitrary modulation, by integration over one dual fundamental square. A disjoint family
of disks of radius \(c_\kappa\lambda_1\) centered at the indicated points therefore has
cardinality \(O_\kappa(\lambda_1^{-4})\). We take a maximal packing and divide the
values of \(c_v\bmod1\) into intervals of length \(c_\kappa\lambda_1\). On some
measurable class \(S\) of shifts we then have
\[
  |S|/r\ge\exp[-C(1+\log H+\log(1/\lambda_1))^C],\qquad
     |F(u,t+v-w)-F(u,t)|\le\kappa\lambda_1
\]
for \(v,w\in S,\ u\in I,\ |t|\le r\). The second assertion follows by comparing the two
translates at \(t-w\) with \(c_\kappa\) sufficiently small. Fixed rules for resolving
ties make all the rounding choices measurable.

At any later length \(r'\) counted on this path, \(S-S\) cannot be a
\(c'\lambda_1 r'\)-net of \([-Ar',Ar']\), where \(A=C'/\lambda_1\). Otherwise every
translate in this interval would change the row by \(O((\kappa+c')\lambda_1)\). Indeed,
we can use the period estimate on the original support and move the kernel for the
remaining short translation. Averaging the translates replaces \(F\) by a function which
differs from a constant in \(t\) by at most \(|t|/(Ar')\) for each fixed \(u\). By
cancellation this contradicts the lower bound on the row norm for sufficiently small
\(\kappa,c'\) and sufficiently large \(C'\).

To count these gaps we use the dyadic partitions of \([-r,r)\). Except for
\(O(1+\log(1/\lambda_1))\) initial depths we can take a parent length in
\([8Ar',16Ar']\) and a subinterval length in \([c'\lambda_1 r'/4,c'\lambda_1 r'/2]\). If
more than three quarters of the subintervals of some parent meet \(S\), the differences
of their indices contain every integer of modulus at most a quarter of the number of
subintervals. This follows by intersecting the index set with a translate. Rounding a
shift to this grid and taking points of \(S\) in the corresponding subintervals would
give the forbidden net.

The total length of the occupied intervals at the end of each such range of depths is
therefore at most \(3/4\) of the length occupied at its start. It never increases and is
bounded below by \(|S|\). In each of \(O(1+\log(1/\lambda_1))\) suitably chosen residue
classes of the counted depths the ranges are disjoint. Comparing the resulting geometric
decay with the lower bound on the measure of the shifts proves \eqref{eq:A6}.

We call an original cell a use if some available triple gives a row of norm greater than
\(e^{-40 k^{b_{\rm bud}}}\) in some slot. This decision depends only on the labels already
available. By \eqref{eq:A6} there are at most \(\exp(C k^{b_{\rm bud}})\) uses on a path. For each
triple the sum of the row norms below the threshold is \(O((1+k)^C e^{-40 k^{b_{\rm bud}}})\), by
\eqref{eq:A6} at successive halvings of the threshold. The private coordinates bound the
Euclidean norm of the coefficients of each refit by \(D_{\mathrm{in}}\). Thus on a path
the sum over triples and coefficients on the unused cells is at most \(e^{-3k}\) for the
terms with zero or one error when \(k\) is large. Here we use \eqref{eq:A5} or row
duality in the last slot. We pass from path sums to sums over cells throughout by the
identity
\begin{equation}
\tag{A7}\label{eq:A7}
  \sum_I |I|a_I=\int_R\sum_{I\ni z}a_I\,dz.
\end{equation}
The term with both \(U\)'s contributes at most \(hk^{b_{\rm bud}} G_1(k)|R|\) over all cells by
\eqref{eq:A2}. On the uses it therefore suffices to consider the three patterns with
zero or one \(U\), each capped at \(4h\) on the normalized cell. Indeed,
\(\min(4h,\sum a_i)\le\sum\min(4h,a_i)\) for nonnegative \(a_i\). We keep all
intermediate cells and their inherited data and can repeat the construction from any
subroot.

\subsection{Projections on whole decision cells}\label{sec:A3}
Apply \S\ref{sec:products} on the entire grid, including cells needed only
for later decisions. Complete unused branches by inheritance without new columns.
In \eqref{eq:A8} our histories have length \(O(\log(2+k))\) and main bounds
on sizes and finite index counts. Thus \eqref{eq:A9} costs only a small loss,
also on moving sources since \(M_0^2\) is a small loss. The original columns
are those of the two outer projections in each \(B_j\).

\subsection{Comparing quadratic parameters}\label{sec:A4}

To compare columns in different slots we divide out the slot powers. In slot \(j\) the
tag is \(v=(\lambda/d_j,\vartheta,C_{\rm ch}/d_j)\), and we denote its entries by
\((\lambda_v,\vartheta_v,C_v)\). A function with this tag in slot \(l\) has exterior
quadratic coefficient \(d_l\lambda_v\), matrix \(d_l C_v\) and an unrestricted linear
modulation. We shall use both the original columns and a family of templates defined
below. The vertices of the graph are the original column labels, so even columns with
coincident parameters retain distinct labels. We write
\(S_v=(C_v+C_v^t)/2,\ K_v=(C_v-C_v^t)/2\).

\subsubsection{A same-tag moment test}\label{sec:A4.1}

The purpose of the templates is to detect a large interaction with a single column by
testing just one other input. There is a main bound \(H_0\) depending only on the
original complexities and the kernel class such that, for a pure source in slot \(i\)
with tag \(v\), a physical input \(g\) in slot \(j\) and two unit spectators, the form
is bounded by
\begin{equation}
\tag{A10}\label{eq:A10}
  H_0\sup_{\psi}\left|\operatorname{avg}_I g\overline\psi\right|,
\end{equation}
where \(\psi\) runs over bounded templates at \(v\) in slot \(j\). Sources can themselves be
any of these templates in the appropriate slot.

Take products of the partition \(\rho\) in \S\ref{sec:D2.5}. The derivative
bound there gives \(C^{m+1}(m+1)^{3m}\) for order \(m\), with the additional
factor \(a^{-m}\) at transition width \(a\).

For each tag we fix the common integer period \(A=\lceil 1000(H+1)\rceil\). The template
amplitudes are \(\rho(u)e(l\cdot u/A)\) with \(l\) reduced modulo \(A\) in each
coordinate. The partition of unity gives modulus at most one, and a multiple of \(A\) in
\(l\) contributes only an external linear modulation. All the derivative bounds through
polynomially many orders in \(k\) lie within a main bound.

We now write \(u_l=\vartheta_v y_l-m_l\) in all four slots, inserting the partitions in
the three slots other than the source. In these three slots we insert the conjugates of
the matching phases and compensate by the product of all four phases with powers
\(d_l\). In the relations \(u_l=(1-l)u_0+lu_1+p_l\) the carries \(p_l\) are integral
with coordinates of size \(O(H+1)\). Since \(\sum_l d_l
l^a=0\) for \(a=0,1,2\), the joint exponent reduces to the linear expression
\(\sum_l d_l(\vartheta_v y_l)^tC_v p_l\).

We can impose each carry by a smooth bump equal to one at zero and supported within
distance \(1/3\) of zero in each coordinate, since the difference being tested is
integral on the lifts. To separate the carry cutoffs we multiply them by smooth interior
cutoffs equal to one on the amplitude supports and expand in a box of period \(A\) in
the four lifts. After summation over the lifts the three nonsource factors are inputs
times conjugated templates with linear modulations. At the source the bracket phase has
disappeared. We are left with an ordinary linear phase times a smooth periodization,
which we also expand.

The absolute coefficient sums, including the sum over carries, satisfy main bounds.
Indeed, in dimension \(m\) integration by parts \(m+2\) times in a largest coordinate
gives summable decay \((1+|l|_\infty)^{-m-2}\). The cost is bounded by the scaled
derivative bounds times \((C
A)^{m+2}\) and the support multiplicities. These factors and the shell counts satisfy
main bounds since \(m=O(1+k^{b_{\rm bud}})\). Reducing the template frequencies to residues keeps
the constants uniform under repeated applications of \eqref{eq:A10}.

More explicitly, for a nonsource index \(l\) the separated sum, apart from its linear phase,
has the form
\[
  f_l(y_l)\sum_{m_l}\rho(u_l)e(r_l\cdot u_l/A)
           e\big(-d_l(\lambda_v y_l^2+(\vartheta_v y_l)^t C_v u_l)\big).
\]
It equals \(f_l\) times the conjugate of a template after reducing \(-r_l\) modulo \(A\) and
adjusting the unrestricted linear coefficient. Thus \eqref{eq:A10} requires only the same
template family even if the source was obtained by an earlier test.

In the two spectator coordinates the same Fourier series estimate separates the scaled
kernel on a fixed containing box with summable coefficients. The linear phase at the
source can be absorbed into the spectators. The target coordinate is a linear
combination of the two spectator coordinates with fixed nonzero rational coefficients.
We extend the demodulated target by zero from \(I\) and expand it on a circle of length
\(10r_I\) centered at the midpoint of the interval, increasing 10 to 100 if necessary to
cover the image of the spectator square.

The moment supremum bounds every Fourier coefficient of the target.
Each spectator sequence has bounded square sum by the spacing estimate of
Appendix~\ref{app:R} in scaled units. Their product is summable.
The limit from finite sums follows by \(L^2\) convergence on the spectator
square under the nonzero linear map and Cauchy--Schwarz, giving \eqref{eq:A10}.

\subsubsection{Edges and separation}\label{sec:A4.2}

For a pair of tags we form the concatenation \(\vartheta=(\vartheta_v,\vartheta_w)\) and
the differences \(C_{\rm ch}=\operatorname{diag}(C_v,-C_w)\) and
\(\lambda=\lambda_v-\lambda_w\). Use \(S_*,K,V,\Lambda\) of \S\ref{sec:returns}
at length \(r\). We join the two vertices by an edge if
there is a rational orthogonal projection \(E\) of entrywise height at most \(H_e\) such
that
\begin{equation}
\tag{A11}\label{eq:A11}
  E^t K E=0,\qquad |(1-E)V|\le H_e,\qquad
     |\Lambda+(EV)^tK(1-E)V|\le H_e .
\end{equation}
For equal tags projection onto the diagonal gives an edge. Interchanging the two blocks
negates the differences up to permutation, so adjacency is symmetric. As the length
decreases, edges persist. Graph distances use the entire finite original vertex set, including
unavailable vertices. They are independent of spatial location and do not increase in
depth. A vertex is \emph{present} on a cell if its birth cell contains that cell.
Only present vertices can enter a mask, even when a shortest path uses other vertices.

For any main-bound reciprocal tolerance \(\epsilon^{-1}\), \(H_e\) can be chosen within a main
bound so that nonadjacency implies both of the following.

\begin{enumerate}
\item Two same-slot pure columns have normalized inner product at most \(\epsilon\) in
modulus.

\item Two distinct-slot pure columns have pair norm at most \(\epsilon\).
\end{enumerate}

This applies to originals and templates. To prove both assertions take returns
\((h',m)\) for the concatenated data of \S\ref{sec:returns}. Use \(q_0\) equal to
12 times the product of the reduced denominators of all entries of the two
normalized matrices. Then \(L=\mathcal L(h',m)=\mathcal L_v-\mathcal L_w\)
is the difference of the single-tag expressions with \(V_v=r\vartheta_v\),
\(V_w=r\vartheta_w\). For \(c=1\) or an interpolation coefficient below,
its denominator divides 12, so \(cm_v\) and \(C_v^t cm_v\) are integral,
and likewise for \(w\). In \(y=z+ru\), translation by \(pch'\) in \(u\)
therefore gives slope \(p d_j c\mathcal L_v\) in slot \(j\) up to a constant
phase and additive error \(O(H'p\eta)\) by the translation law, for a main
bound \(H'\) and \(p\eta\) sufficiently small.

If a same-slot inner product has modulus greater than \(\epsilon\), we translate both
factors in the scaled average by \(p h'\). The interval error is \(O(p\eta)\). Thus one
fixed bounded product on a unit interval has Fourier integrals of modulus at least
\(\epsilon/2\) at the frequencies \(p
d_j L\) for \(1\le p\le M_{\rm test}\), provided \(\eta\) is small enough. If \(|L|\ge1\), the
spacing argument of Appendix~\ref{app:R} gives an absolute bound for their square sum.

For a large pair norm we use the spectator coordinates \(u,v'\) on the unit square. The
scaled source coordinates are \(\xi_l u+\zeta_l v'\) with
\(\xi_l=(b'-l)/(b'-a'),\ \zeta_l=(l-a')/(b'-a')\) for spectator indices \(a',b'\). For
the two source slots \(i,j\), quadratic cancellation gives
\(d_i\xi_i\zeta_i=-d_j\xi_j\zeta_j=\kappa\ne0\). We clip both unit spectators at
\(C/\epsilon\) with \(C\) large. Their \(L^1\) tails in scaled units are at most
\(\epsilon/C\), so the absolute estimate with bounded sources controls the error.

We translate the integral in \(u\) by \(p h'\) and move the kernel back at cost
\(O(p\eta)\) by the derivative bound. The translated first spectator, including its
\(u\)-modulation, still has bounded \(L^2\) norm on the line. The second spectator is
the original clipped one times \(e(p\kappa L
v')\). Thus for all these \(p\) we are integrating the same bounded kernel on the
square, including the unshifted sources, against the two new spectators. The modulus of
each integral is at least \(\epsilon/2\) if the initial test was strictly above
\(\epsilon\) and the errors are sufficiently small.

If \(|L|\ge1\), Cauchy--Schwarz in \(u\) followed by the spacing estimate in \(v'\) for
the kernel times the clipped second spectator bounds the sum of squares by
\(O(\epsilon^{-2})\). We take \(M_{\rm test}\) a sufficiently large multiple of
\(1+\epsilon^{-4}\) and then \(\eta^{-1}\) a sufficiently large main bound. In both
cases the lower bounds now force \emph{every} such return to satisfy \(|L|<1\).

Choose \(\eta\) also to satisfy \(2\eta+2\|K\|\eta^2<1\).
Since \(n,\log q_0,\log(1/\eta)\) and \(\log(2+\|K\|)\) are polynomial in
\(k\), the return lemma gives \eqref{eq:A11} with a main bound. Taking \(H_e\)
at least this large proves both separation assertions.

\subsubsection{A conversion at the first available cell}\label{sec:A4.3}

We first show that if two tags at length \(r\) have distance at most \(W\), then
\eqref{eq:A11} holds for the endpoints with a bound \(\exp(W)\). Along a shortest path
we place the normalized horizontal vectors \(V_v\) in a direct sum. For each consecutive
pair we impose membership in the range of the corresponding \(E\). These conditions
define a joint subspace by a rational matrix of dimension at most \(W\) with logarithmic
heights at most \(W\). The concatenated vector satisfies the equations up to errors of
size \(\exp(W)\). For a maximal independent set of rows \(A\) we project onto the joint
subspace by subtracting \(A^t(AA^t)^{-1}A\) applied to the vector. The change is at most
\(\exp(W)\), since clearing at most \(W\) denominators and taking determinants of order
at most \(W\) preserves this bound.

On each edge the new fast part differs from \(EV\) by a vector \(\Delta\) of this size
in the same isotropic space. The change in the correction \(F^t
K(V-F)\) is \(\Delta^t K V=\Delta^t K(1-E)V\), also bounded by \(\exp(W)\). The
corrected expressions telescope to the two endpoints. The same telescoping applied to
pairs of vectors shows that the endpoint image of the joint subspace is isotropic.
Elimination gives it a rational spanning matrix of the stated logarithmic heights. By
isotropy and the bound on the slow part, replacing the fast vector at the endpoints by
orthogonal projection onto this image costs at most \(\exp(W)\) once more. The
identical-tag edge covers distance zero.

At the second endpoint \(w\) we may use any branch cube \(s+[0,1)^n,\ s\in[-1,0]^n\). We
denote by \(b_w(y)\) the unimodular expression in \eqref{eq:2} with normalized
parameters, zero linear term, no amplitude and just the unique lift in this cube. We
take \(\zeta_w\) to be a product of smooth cutoffs on this lift, between zero and one,
vanishing near the boundary and equal to one outside a strip of width \(2\delta_c\). The
scaled steps of \S\ref{sec:A4.1} suffice, with \(\log(1/\delta_c)\le(1+k)^{O(1)}\). For
a pure column \(\phi\) at \(v\) in slot \(j\) and any cell \(I_0\) of the given length
we have
\begin{equation}
\tag{A12}\label{eq:A12}
  \zeta_w\phi\,\overline{b_w^{d_j}}
           =\sum_\mu a_\mu e(\gamma_\mu y)+q_\phi,\qquad
     \|q_\phi\|_\infty\le\delta_c .
\end{equation}
Both the number of terms and the absolute coefficient sum are at most \(\exp(W)\). The
differences of frequencies in this list have the form
\begin{equation}
\tag{A13}\label{eq:A13}
  \gamma_\mu-\gamma_{\mu'}=a\cdot(\vartheta_v,\vartheta_w/Q_w,1/r),
\end{equation}
where \(Q_w\) is a common denominator of main size for \(C_w\) (here \(C_w\) is the tag
matrix) and the rational entries of \(a\) have height at most \(\exp(W)\). In particular
the dimension in \eqref{eq:A13} is polynomial in \(k\) even for a path of length \(P\)
or more.

To obtain the expansion we regard the product on the left as one chart with the
difference matrix and quadratic multiplied by \(d_j\). We recenter \(y=z+t\) at the left
endpoint, writing \(\vartheta z=l+d'\) with \(l\) integral and \(d'\) bounded, and
reindex by \(l\). For \(x'=\vartheta
t,\ u=x'-m\) the additional terms in \((\vartheta z+x')^t C_{\rm ch}(u+d')\) are a constant, a
term linear in \(t\) and the term \((C_{\rm ch}^t\vartheta z)^t u\). The integer part of the last
coefficient gives a linear modulation modulo one. Its bounded remainder can be absorbed
into the translated amplitude. The argument is unchanged on including the slot power.

Apply \S\ref{sec:residues} with \(\Pi=E\) to the powered data. On
\(|t|\le r\) the support and \eqref{eq:A11} give \(|(1-E)m|\le D'\le\exp(W)\).
The parameter \(B\) there is at most \(\exp(W)\), including all scaled derivatives
through dimension plus three. By \eqref{eq:A11}, \(r^2|\lambda_*|\le\exp(W)\).
Multiply \(e(\lambda_*t^2)\) by a smooth cutoff in \(t/r\) equal to one on
\([0,1]\) and expand on a fixed larger circle of integer length. Two integrations
by parts give tail \(O(\exp(W)/T')\) past \(T'\), also for the product by the
absolute mass bounds. Taking \(T'\le\exp(W)\) sufficiently large gives
\eqref{eq:A12}. The extra series adds rational multiples of \(1/r\).
The common unrestricted linear modulation cancels in differences, and using
\(\vartheta_w/Q_w\) costs only multiplication of its coefficients by \(Q_w\).
This gives \eqref{eq:A13} with polynomial endpoint dimension. The list stays
fixed on \(I_0\) and all its descendants.

\paragraph{Quantitative bounds for \(\theta=1/2\).}
The path length determines how many constraints must be considered together.
In \S\S\ref{sec:A2}--\ref{sec:A6} the logarithms of the input counts, catalog bounds,
edge height and reciprocal errors have order zero since the catalogs use only
\(P\le e^k\). Colors, search leaves, expanded histories and transfer steps also have
order zero. The pad \(H_m\) and \(B_2\) in \S\ref{sec:A5.1} have order 1, and \(B_1\)
has order 2. Thus the required paths have order at most 2.

The joint matrix has at most \(P^{2+o(1)}\) rows and columns. Clearing all denominators
raises the order of the logarithmic heights from zero to at most 4, and determinant
expansion gives at most 6 for minors and Gram inverses. The correction has logarithm
of order at most 6 too, since \(A^t(AA^t)^{-1}\) acts on the edge errors independent
of the fast vectors. Isotropy permits addition of the quadratic corrections.
Use the minors to span the joint null space and retain independent columns of its
endpoint image. Even a further clearing over the entire matrix and determinant
expansion gives order at most 20 for logarithmic heights and logarithms of endpoint
bounds in \eqref{eq:A11}.

In \S\ref{sec:residues} the endpoint dimension and derivative order are polynomial
in \(k\). Differentiating the bounded-degree phases through dimension plus three
and forming the modulus (including the factor \(O(1+D')\)) therefore keep
\(\log B\) and the logarithms of residue counts, tail constants, truncation
indices, mode counts and masses of order at most 20. The same holds for the
logarithmic heights in \eqref{eq:A13} after the common frequency cancels.
Thus \(M=\lceil\exp(P^{100})\rceil\) suffices in \S\ref{sec:A7} for large \(k\).

\subsection{Localization with increasing sets of vertices}\label{sec:A5}

A partition into metric balls chosen afresh at each depth would give little control over
the projections chosen at earlier depths. We need groups whose members admit the
conversion \eqref{eq:A12} at admission and whose spaces on earlier decision cells are
jointly Bessel across groups of one color. This second property must hold on
\emph{whole} decision cells as soon as there is a use somewhere below them.

We take an integer main bound \(D_0\ge e^k\) for the original vertex count per path, the
original coefficients and the number of uses, including all slots and families.
Admissions along a path are ordered by birth, with ties resolved in a fixed order
consistent on descendants. We use the parameters
\[
  \begin{gathered}
     d_0=\lceil2000\log(2D_0)\rceil,\quad L=d_0^{32},\quad H_m=100P(L+1),
     \\
     B_2=100(H_m+1),\quad B_1=d_0^{10} B_2(H_m+1).
    \end{gathered}
\]
These sizes are independent of the edge height. We denote graph distance by \(d_s\). We
shall use at most \(L\) ordered colors, with the color of each vertex nonincreasing in
depth, and exclude subroots of total length at most \(|R|/20\). The estimates will be
uniform in the edge height.

\subsubsection{Assigning centers and colors}\label{sec:A5.1}

We use two selections by random delays. The first gives a reference vertex and a fixed
prefix of the list of competitors. The second uses a distance obtained by comparing the
rival scores on that prefix over the entire range of depths.

For the first selection we take \(d_0\) rounds of independent delays per vertex, with
\(\Pr(D_z\ge j)=2^{-j}\) for integers \(j\ge0\) before truncation at \(d_0\). At a
vertex \(v\) all present vertices \(z\) compete with scores
\(D_z-\lfloor d_s(z,v)/B_1\rfloor\), with score \(-\infty\) at infinite distance. In the
first round in which one score exceeds every rival score by at least 5 we record the
winner \(z\) and the top score \(g\).

We denote the admission index of the winner by \(i\) and the present list size by \(j\).
If \(i=j\) we freeze the prefix through \(i\). Otherwise in the smallest aligned binary
interval containing \(i,j\), with alignment starting at 1, we freeze the prefix through
the end of the lower half. We denote the entire frozen prefix by \(W_0\). We record
either the equality case or the level given by the length of the interval. The winner
and this level determine the exact block. For fixed \(i\) these contexts occur in order
and there are only \(O(\log(2D_0))\) of them.

On \(W_0\) we keep the delays of the winning round. For any tag \(a\) we define the
rival score and the two thresholds by
\[
  \begin{gathered}
     f_a(s')=\max_{u\in W_0\setminus\{z\}} (B_1 D_u-d_{s'}(u,a)),\\
     T_l=(g-3)B_1+lB_1/(2d_0),\quad U=(g-2)B_1.
    \end{gathered}
\]
The empty maximum is \(-\infty\). With clipping to \([T_l,U]\) denoted by \(C_l\) we put
\[
  d^{(l)}(a,a')=\sup_{s'}|C_l(f_a(s'))-C_l(f_{a'}(s'))|,\qquad 1\le l\le d_0.
\]
The supremum ranges over all grid depths, irrespective of availability. Within the
context these pseudometrics are fixed and decrease with \(l\). Each profile \(f_a\) is
nondecreasing in depth. With \(R_l=10l(d_0+1)B_2\) we take the first \(l<d_0\) for which
the closed balls about \(v\) for \((d^{(l)},R_l)\) and \((d^{(l+1)},R_{l+1})\) have
sizes whose logarithms to base \(3/2\) have the same integer part. Here we count only
present vertices. The balls are nested and the range of the integer parts ensures the
existence of such an \(l\). We record \(l\) and the common integer \(n_0\).

In \(d_0\) further independent rounds we apply the same delay rule with \(d^{(l+1)}\)
and divisor \(B_2\). We record the first successful round, the winner \(a\) and the
score \(g'\). The arrays of new delays can be shared across contexts.

The color records the two rounds, the two scores, the prefix level and \(l,n_0\). We
precede these entries by a counter, initially \(d_0^9\), which decreases by one whenever
any entry or either winner changes. We use placeholders on failure. Lexicographic order
with the counter first makes the colors nonincreasing, and we can encode them in
\([1,L]\).

A group records in addition the identities of the two winners, the exact prefix block
and the prefix itself. Its current centers on a cell are the vertices assigned to it
there. Its mask may also contain other vertices, in particular former centers. We use a
group only on an actual use cell where it has a current center.

We bound the number of changes using the monotonicity of each competitor's score within
a round of the first selection. At a fixed top value a winner with the required gap can
occur during only one interval of depths. A rival that breaks the gap persists, and the
old winner precludes a different winner with that gap at the same top value. Over all
rounds the selected data thus have \(O(d_0^2)\) intervals of constancy. Within each
prefix context the vector of integer logarithms changes \(O(d_0^2)\) times. Between
changes the second metric is fixed, so the same \(O(d_0^2)\) bound applies to the second
selection there. Altogether there are \(O(d_0^7)<d_0^9\) changes, and the entries and
counter fit in the stated color range.

For untruncated delays the probability of a gap at a fixed competition is at least
\(2^{-5}\). Indeed, increasing the delay of a deterministically chosen maximizer by 5
gives an injection, since the image identifies the winner, and multiplies probabilities
by \(2^{-5}\). Truncation costs at most \(D_0 2^{-d_0}\).

On a fixed spatial path there are at most \(O(D_0^3(d_0+10))\) distinct competitions in
the first selection. The rounded pair distances capped at \(d_0+6\) only decrease, and
births only add pairs. Conditional on the first arrays there are at most
\(O(D_0^2 d_0^6)\) possibilities for the prefix, the metric and the list in the second
selection, by the preceding counts up to that selection. For any fixed competition the
probability that all rounds fail is at most \((1-1/64)^{d_0}\). The union bound followed
by integration over the root gives a realization for which the first failure cells have
total length at most \(|R|/20\) for large \(k\). We set their subtrees aside until the
restart. Paths in the graph may pass through unavailable vertices throughout this
argument.

\subsubsection{Masks}\label{sec:A5.2}

To retain the effect of the earlier decisions we allow a former center to witness
membership in a mask. For an integer pad \(1\le t\le H_m\) a present label \(b'\)
belongs to a group's mask if some current or previous center \(v_0\) of the group on the
path satisfies
\begin{equation}
\tag{A14}\label{eq:A14}
  \begin{gathered}
   B_1D_z-d_s(z,b')\ge(g-1)B_1-t,\\
     d^{(l+1)}(b',v_0)\le t,\quad d^{(l)}(b',v_0)\le10R_l t.
  \end{gathered}
\end{equation}
We evaluate these conditions while the prefix context is valid and thereafter inherit
the mask unchanged. Once the list size leaves the defining range, the context cannot
recur. The masks increase both with depth and with the pad. A decision cell is usable
for a group if its mask is nonempty and the group has a use there or below it. At
admission the first inequality bounds the distance to \(z\) by \((d_0+1)B_1+H_m\le W\).

At an actual use with center \(v\) the unrounded winning score in the units of the first
inequality exceeds \((g-1)B_1\) and \(f_v(s)\le(g-5)B_1\). Every present vertex at
distance \(\le t\) from \(v\) satisfies \eqref{eq:A14}. Indeed, its profile and that of
\(v\) both clip at the lower endpoint up to the current depth. At all later depths the
profiles differ by at most \(t\), since the distance bound persists. We need the
corresponding closure for vertices admitted by earlier centers, as well as separation
between different groups.

\noindent\textbf{Closure at use.}
Every present neighbor of a masked vertex is in the next pad for \(t<H_m\). Indeed, the old
and current centers \(v_0,v\) have distance at most \(2(d_0+1)B_2\) in \(d^{(l+1)}\) by their
common second winner. The earlier low ball of radius \(R_l\) therefore lies in the current
high ball of radius \(R_{l+1}\). That high ball has size below \((3/2)^{n_0+1}\), and both low
balls have size at least \((3/2)^{n_0}\). Their intersection gives \(d^{(l)}(v_0,v)\le2R_l\).
Thus \(d^{(l)}(b',v)\le A_t=10R_l t+2R_l\), strictly below \(T_{l+1}-T_l-10\) by the parameter
choices. Since \(v\)'s clipped profile is at \(T_l\), this gives \(f_{b'}(s)\le
T_l+A_t<T_{l+1}-10\). A present neighbor's profile differs by at most one from now on, and both were
below \(T_{l+1}\) until now. The high distance to \(b'\) is at most one. Until now its low
clipped profile lay between \(T_l\) and \(T_l+A_t+1\), and \(v_0\)'s between \(T_l\) and
\(T_l+2R_l\). After now its low distance to \(v_0\) costs at most \(10R_l t+1\). These bounds
and the one-unit score change give all three tests at \(t+1\).

\noindent\textbf{Separation on overlapping usable cells.}
For distinct groups of one color, any two masked vertices on comparable usable cells are at
distance greater than one at the finer cell. Otherwise follow a certificate to a group use
below that finer cell. The earlier group's use need not lie on this branch. If primary winners
differ, the earlier winner belongs to the later frozen prefix. Indeed blocks at the same level
are identical or disjoint in increasing order, and the equality case uses the current prefix.
Its score at the earlier vertex persists. Adjacency therefore gives rival score at least
\((g-1)B_1-H_m-1\) at the later masked vertex, contradicting the true bound \(<T_{l+1}-10\)
just proved. If primary winners coincide, both contexts agree. Historical witnesses for the
two masks on this common path have different second winners. At the later witness the earlier
winner is a rival, with true score at most \((g'-5)B_2\), whereas its score at the earlier
witness exceeded \((g'-1)B_2\). The high distance between witnesses exceeds \(4B_2\). But at
the certificate the later masked vertex is below \(T_{l+1}-10\) in rival profile, the other
below \(T_{l+1}-9\) by adjacency. As above their high distance is at most one. Equation
\eqref{eq:A14} would put the two witnesses within \(2H_m+1\), a contradiction.

Also use cumulative masks consisting of all present vertices within distance \(t\) of any
present vertex of color \(\le m\). They increase in depth by the color order.
For \(t<H_m\) every present neighbor of a masked vertex lies in the next
pad by the triangle inequality. The number of group identities with nonempty masks along a path is
main-bounded by the admission and change counts.

\subsubsection{Whole-cell orthogonality}\label{sec:A5.3}

For a fixed slot and color we denote by \(\mathcal V_G\) the span of the augmented
combinations on whole usable decision cells for group \(G\). On each such cell we use
columns whose tags belong to the corresponding mask, allowing all the prescribed pads.
Distinct catalog columns have distinct private coordinates, and all occurrences of a
given column share its coordinate. As we shall verify below, the path count of columns
and the inverse weights admit a main bound \(D\). Once this count is fixed we can take
the separation tolerance small enough to obtain
\begin{equation}
\tag{A15}\label{eq:A15}
  \left\|\sum_G Z_G\right\|_2^2\le 2\sum_G\|Z_G\|_2^2,\qquad Z_G\in\mathcal V_G.
\end{equation}
For each column we collect its coefficients in \(Z_G\) into a function \(a_{v,G}\) whose
summands are constant on the corresponding decision cells. The private coordinates give
the pointwise bound \(\sum_v |a_{v,G}|^2\le D^2|Z_G|^2\). For two columns in different
groups the product of their coefficient functions is measurable at the last depth at
which the tags are separated, capped at the last grid depth. Indeed, the intersection of
two intersecting decision cells is the finer cell, where the tags are still separated.
If there is no separating depth the product vanishes. Identical private labels cannot
overlap.

On this fixed grid the same-slot estimate bounds the cross integral by
\(\epsilon\int |a_{v,G}a_{w,G'}|\). Pointwise Cauchy--Schwarz and the path bounds on
groups and columns allow us to sum these estimates with a main bound as factor. We take
\(\epsilon\) smaller than the reciprocal of twice this bound. The argument allows
arbitrarily many repetitions at different times.

By duality the projections onto the spaces \(\mathcal V_G\) are jointly Bessel. More
generally, if the rows \(T_{G,e}\) have squared Bessel bound \(A\) in each group and
their adjoints have range in \(\mathcal V_G\), their joint bound is \(2A\). Indeed, in
\eqref{eq:A15} we take \(Z_G=\sum_e T_{G,e}^*u_{G,e}\) and use
\(\|Z_G\|_2^2\le A\sum_e\|u_{G,e}\|^2\), obtained by testing against a unit vector. The
adjoint can have support on the entire decision cell even when we test the later output
on only a subset. This is why we included the whole cell in the definition of the space.

\subsection{Inserting projections and transferring them back}\label{sec:A6}

We work on the retained tree of a single subroot. If a label occurs on incomparable
branches, we give the births distinct names and copy the corresponding private
directions isometrically. Making the same change to the input in each projection family
preserves the relevant local moments, since each column is tested only below its birth.
We may drop unused private components. On missing branches we keep just the inherited
spaces as in \S\ref{sec:A3}. All auxiliary column births have globally distinct indices.

A basic input is \(B\) or \(U\), regarded as a physical input with zero auxiliary
coordinates. The catalog projections act in an enlarged space with the same physical
coordinate. After each original projection the map from its augmented space to the basic
physical coordinate is a pointwise contraction. The original scalar columns are the
sources of rank zero. Each new column has the tag of an available vertex, a template as
its scalar part and a new private coordinate of weight one.

For a given mask the projection of rank \(r\) uses all catalog columns in the mask of
ranks through \(r\). We may include rank zero columns with fresh private coordinates of
weight one. At a specified rank the filter with base pad \(t\) is the average of the
\(P\) projections with pads \(t+1,\ldots,t+P\). The individual projections increase with
depth and with the pad. Both the filters and their complements are contractions.

\subsubsection{Finite closure}\label{sec:A6.1}

The ranks and pads must leave room to test a residual against a source from an earlier
insertion. For the cumulative mask at a split \(m\) in \([1,L]\) we use rank \(L-m+1\)
with base pad \(10P(L-m+1)\). The four successive group masks have ranks \(L+j\),
\(1\le j\le4\), with base pads \(20P(L+1)+10(j-1)P\). Even with one extra pad for
neighbors these pads lie below \(H_m\). Each helper projection has the same mask as one
of these projections and rank \(L+5\) in a separate extension containing the main ranks.
No helper column enters a main projection.

At a use we test every individual target projection \(Q\) of rank \(r\) on each relevant
input \(X\). Such an input is obtained by applying a history of at most
\(m_0=C\lceil\log(2L)\rceil\) individual projections or complements to a specified base
\(x\) on the cell. A large fixed \(C\), say 100, suffices. For main targets we use basic
inputs and main histories. For helper targets we use the fixed remainder bases of
\S\ref{sec:A8} and helper histories, including the empty history. Whenever an available
pure source in another slot has strictly lower rank, including rank zero, and its tag
belongs to the target mask, we require
\begin{equation}
\tag{A16}\label{eq:A16}
  |H_I^S(\phi_{\mathrm{source}},(1-Q)X,f,g)|
     \le \frac{\tau}{D_0\sqrt{n_{r-1}}}\|x\|_I,\qquad
     \|f\|_I,\|g\|_I\le1,
\end{equation}
where \(n_r\) bounds the path counts through rank \(r\). By counting basic inputs,
groups, histories, masks and ranks we obtain a main bound on the number of tests
\emph{before} varying the source and the spectators. This follows from \S\ref{sec:A5}
and the bound on the length of a history. For helpers only a bounded number of bases per
group, slot, search leaf and use will be needed. We take \(\tau=D_0^{-C_1}\) with
\(C_1\) a fixed constant large enough for the localization sums below. These counts are
independent of the edge threshold. By linearity \eqref{eq:A16} extends to averaged
histories.

We construct the main projections first and the helpers later. In both constructions we
process uses in ancestral order, rechecking all affected tests and histories after each
insertion on a cell until the tests hold simultaneously. If a test fails, \eqref{eq:A10}
gives a template with physical moment on the residual greater than the right side
divided by \(H_0\), up to a further factor of two. We insert the template at rank \(r\).
Its fresh private coordinate vanishes in the residual. The insertion estimate
of Section~\ref{sec:main5} therefore gives
\(\|(Q_{\mathrm{new}}-Q_{\mathrm{old}})X\|_I\ge
\tau\|x\|_I/(4H_0D_0\sqrt{n_{r-1}})\).
A zero base cannot lead to a failed test.

For a fixed target and named history the target increments along a trial sequence of
\(T\) insertions are mutually orthogonal. Each projection in the history increases along
the same sequence. Thus the finite index version of \eqref{eq:A8} bounds the sum of the
squared actions of the increments on the old histories by
\((C\log(2+T))^{O(m_0)}\|x\|_I^2\). Comparing with the gain at each insertion, we find
that the number of rank \(r\) insertions on one cell is at most
\[
  n_{r-1} D_1(C\log(2+T))^{O(m_0)}
\]
for a main bound \(D_1\) independent of the catalog counts and the edge threshold. There
is no factor for the number of sources, since the gain is recorded in the target. Other
target projections may change between insertions. For the helpers we finish the main
construction through the choice of the helper bases and then apply the same argument
with the main projections fixed.

Starting with a main bound \(n_0\) for the originals we take
\(n_r/n_{r-1}=\lceil\exp(k^{C_2})\rceil\) with \(C_2\) large enough that the ratio
dominates \(D_1\) and the path count of uses. At the trial cap \(T=n_{L+5}\) the
logarithmic factor is a small loss, since \(L\) is polynomial in \(k\). Summing the cell
bounds over the uses on a path, first for each rank and then through the ranks, gives a
strict inequality at every cap for large \(k\). A first violation would therefore
contradict the trial estimate up to and including that insertion. This proves
termination and the claimed main bounds. Only the number of helper bases enters the
argument. The normalization in \eqref{eq:A16} removes any dependence on their sizes or
representations.

We call the projection itself the primal factor to distinguish it from its complement.
By the private coordinates and Cauchy--Schwarz, an outer primal of rank \(r\) has
coefficient mass at most \(D_0\sqrt{n_r}\) times the input norm. The input bounds give
the analogous estimate up to an absolute factor for a basic \(B\) expansion at rank
zero. Consequently the denominator in \eqref{eq:A16} absorbs the expansion of any source
of strictly lower rank.

After this cancellation we still have the factor \(\tau\). The sums involve fixed powers
of \(D_0,P,L\), the group count \(O(D_0(1+d_0^9))\) along a path and at most
\(2^{O(m_0)}\) signed expansions of histories, since the averages stay normalized. We
fix \(C_1\) so that the product of all these factors, including the use count and the
\(P^2\) band pairs below, with \(\tau\) is at most \(e^{-5k}\).

We can now take a main bound \(D\ge e^{10k}\) dominating the catalogs and all the
original bounds on uses, groups and coefficients. We choose \(\epsilon\) in
\S\ref{sec:A4.2} small enough for \eqref{eq:A15} and for the sums just described even
when multiplied by two full catalog coefficient bounds. For instance \(D^{-1000}\)
suffices after increasing \(D\). Only at this point do we fix \(H_e\), since all
preceding bounds on changes and counts are uniform in the edge height. The resulting
numerical errors contribute \(O(e^{-3k})|R|\), with a further factor given by the
product of the two local remainder sizes in comparisons involving two remainders.

\subsubsection{Finding the group}\label{sec:A6.2}

To localize all four inputs to the same group we first locate its color by a binary
search. For each basic pattern with at most one \(U\) the form is, up to the preceding
errors, a sum over at most \(L\) search leaves of expressions of the form
\begin{equation}
\tag{A17}\label{eq:A17}
  \begin{gathered}
     \sum_{G\ {\mathrm{current\ of\ the\ leaf\ color}}}
     H_I^S((Z_{j,G,s})_{j\in S}),\\
     Z_{j,G,s}=L_{j,G,s}\mathcal B_{j,s}x_{j,s}.
    \end{gathered}
\end{equation}
Here \(L_{j,G,s}\) is a single group filter and \(\mathcal B_{j,s}\) is a product of
\(O(\log(2L))\) cumulative filters and complements independent of \(G\). For a given
leaf we use the same assignments on all cells.

The search starts with the full color interval, an upper source slot containing a basic
\(B\) and no lower guard. In an interval \([l,u]\) we split a slot distinct from the
upper source and any lower guard by the cumulative filter at \(m=\lfloor(l+u)/2\rfloor\)
and its complement. The choice of slot is deterministic. In the filter term this slot
becomes the upper source, the old upper slot is released and the search continues in
\([l,m]\). In the complementary term the slot becomes the lower guard, any earlier lower
guard is released and the search continues in \([m+1,u]\). A guard remains unchanged
until its release.

When the search reaches a singleton \(j'\), the upper source is basic or has outermost
filter at \(j'\). Any lower guard has outermost complement at \(j'-1\). We expand the
outer primal of the upper source, assigning pad zero to a basic source. If a source lies
within this upper pad of a vertex of color less than \(j'\), then \eqref{eq:A16} on the
lower guard bounds its contribution by the prescribed tolerance, since the lower guard
has larger rank and pads. For a basic source this uses distance zero to the lower
colors. There is nothing to discard if there are no lower colors.

Every remaining source lies within the upper pad of a current center of color \(j'\). By
\S\ref{sec:A5.2} it belongs to every first group pad of that center's group and is
separated from the pads of all other current groups of this color.

We now insert the sum of the first group filters in a third slot distinct from the
guards. For the matching group the upper source tests the residual by \eqref{eq:A16}.
For the other groups we expand the projections and use pair separation. The lower guard
controls the lower-color sources on both sides of the insertion.

The third slot now supplies the source for the successive insertions of the other three
group filters. Each new mask contains the first and has strictly larger rank, so
\eqref{eq:A16} bounds each difference. This proves \eqref{eq:A17}. The inputs at each
leaf have normalized norms at most two on the current cell, both before and after
filtering. Here we need the original input bound only on tree cells. Subadditivity of
the cap on the original cell allows us to cap the absolute value of each leaf sum at
\(4h\).

For a \(B\) slot we define the expressions in \eqref{eq:A17} also at earlier grid
depths, with the inherited projections and the same histories. An empty mask gives the
zero projection. For \(U\) we need only actual cells.

The point of keeping the inner histories common to all groups is the following joint
jump estimate. By \eqref{eq:A8}, \eqref{eq:A9} and \eqref{eq:A15} we have for a \(B\)
slot
\begin{equation}
\tag{A18}\label{eq:A18}
  \sum_{G,(r,t]}\|1_{E_{G,r,t}}(Z_{G,t}-Z_{G,r})\|_2^2\le m_1 G_0|R|,
\end{equation}
where \(G_0\) is a small loss, the common depth intervals have overlap multiplicity
\(m_1\) and \(E\) is any union of \(t\)-cells with a current use of the group on or
below each cell. This estimate holds for any allowed outer group projection, in
particular at any fixed pad, provided the inner histories are shared. In the absence of
a group factor we use the shared estimate without the group sum.

To prove the estimate we use Jensen's inequality to couple all pad choices. With outer
projection \(L_s\) and shared product \(B'_s\) on input \(X_s\) the jump is
\((L_t-L_r)B'_r X_r+L_t(B'_t X_t-B'_r X_r)\).

In the first term we split the rows \(1_E(L_t-L_r)\) over \(r\)-cells. Their Bessel
bound in each group is \(m_1\). The adjoints have range in \(\mathcal V_G\) because the
earlier projection acts on the entire cell and a use witnessing the later decision
witnesses the earlier one as well. We therefore obtain a joint bound from \eqref{eq:A15}
before inserting \(B'_r\) by \eqref{eq:A8}. The resulting rows are still supported on
their decision cells, so we can apply the first source inequality.

In the second term the restricted outer projections at each time pair are jointly Bessel
by \eqref{eq:A15}. For the shared jump we use \eqref{eq:A9} for the change of operators
and the second source inequality for the change of input. Taking the signed sum of the
two basic fits and applying the fixed physical-coordinate maps costs only a constant.
Extension by zero before the root also gives the single-time estimate. In a \(U\) slot,
\eqref{eq:A15} directly bounds the sum of the current group squares on a use by
\(2\|U\|_I^2\).

\subsubsection{Transfer at a pair of remainder positions}\label{sec:A6.3}

We next show how to recover the two full inputs needed for the pair estimate. In slots
\(a,b'\) we have group-dependent states \(S_a,S_{b'}\), fixed before any helper
insertion. The complementary slots \(c,d'\) contain the entire \(Z\)'s of \eqref{eq:A17}
with basic inputs \(B\). We expand their complements as the identity minus the average.
Of the outer filters still present on these two slots we transfer the one of largest
rank to \(a\), using an average of helper projections with exactly the same masks and
pads. We repeat the procedure on the transferred main term.

Each split uses one slot and no midpoint recurs, so the main ranks in a search term are
distinct. At each transfer the other complementary argument is therefore basic or has
outer rank strictly below the rank being transferred.

In one such step we denote by \(x_c\) the input immediately inside the outgoing filter,
by \(x_{d'}\) the other complementary argument and by \(x_a\) the state after earlier
transfers. The individual projections are \(Q_{c,p},Q_{a,p}\) for \(1\le p\le P\). With
the conventions \(Q_{l,0}=0,\ Q_{l,P+1}=1,\ A_l^p=Q_{l,p}-Q_{l,p-1}\) the bands are
orthogonal on the cell. The original term minus the transferred term is
\begin{equation}
\tag{A19}\label{eq:A19}
  \sum_{\substack{1\le p\le P+1\\1\le p+\ell\le P+1}}
       \frac{-\ell}{P}\,H_I^S(A_a^p x_a,S_{b'}, A_c^{p+\ell} x_c,x_{d'}).
\end{equation}
Here \(\ell\in\mathbb Z\). The weight at \(p\) in the average is \((P-p+1)/P\),
including zero at \(P+1\). Subtracting this from the weight at \(p+\ell\)
gives \(-\ell/P\). Only \(0<|\ell|\le2\) need be kept.

All sources expanded here are present on \(I\). A basic \(B\) uses columns born
on \(I\) or an ancestor, and each catalog projection uses only available columns
whose tags belong to its mask. If \(\ell<-2\), the \(c\) band is a difference of
primals. Its sources belong to both masks for the difference of helper residuals in
the \(a\) band (one residual for the terminal band). Apply \eqref{eq:A16}.
If \(\ell>2\), expand the outer source of \(x_{d'}\). Those within one edge of
the mask at \(p\) belong to the next mask by closure under present neighbors.
Since \(p+\ell-1\ge p+1\), \eqref{eq:A16} tests them against each residual at
\(c\), including the single residual when \(p+\ell=P+1\). For all
others expand the helper primal band at \(a\) and use pair separation. In the near-source case
only the lower-rank \(d'\) expansion was paid for in \eqref{eq:A16}, with the whole helper
band as spectator. In either direction a high nonterminal band can be written
\((1-Q_{l,p-1})-(1-Q_{l,p})\) at its own index \(p\), and the terminal band is \(1-Q_{l,P}\).
Thus the tested input is always the history immediately inside that band. Estimates from
\eqref{eq:A16} after expansion of a rank \(r'<r\) source have the factor
\(\tau\sqrt{n_{r'}/n_{r-1}}\le\tau\). These estimates use the tolerances of \S\ref{sec:A6.1}
times \(\|S_a\|_I\|S_{b'}\|_I\). After transfer the main arguments are
\begin{equation}
\tag{A20}\label{eq:A20}
  \mathcal D_{a,s} S_a,\quad S_{b'},\quad B_c,\quad B_{d'},
\end{equation}
where \(\mathcal D\) is a product of helper averages of length \(O(\log(2L))\). Thus
once we restore \(Y_c,Y_{d'}\) we can apply the pair estimate to the original inputs on
the cell. The bands remaining in \eqref{eq:A19} will be estimated together in
\S\ref{sec:A11} using the block comparison of \S\ref{sec:A10}.

\subsection{Two scales for the linear modes}\label{sec:A7}

We work on one search leaf with a fixed group \(G\) whose primary winner is \(z\). We
write \(\Omega=\vartheta_z/Q_z\) as in \eqref{eq:A13}. In a \(B\) slot we take all main
columns available at the largest pad and rank of the outer filter, counting each labeled
column once. We call these columns primaries to distinguish them from the individual
modes in \eqref{eq:A12}. There are at most \(D\) primaries along a path.

The \emph{first match} of a primary is the first cell on the path where it is available
in this mask. On that cell we apply \eqref{eq:A12} with \(\delta_c=D^{-100}\) and keep
the resulting list unchanged thereafter. Even if the column is born after its vertex
enters the mask, the short path needed for \eqref{eq:A11} is still available because
graph distances only decrease. No new first matches are needed in the group once the
prefix context ends. First matches on disjoint branches may give different lists.

Each group has one common cube offset. For its main augmented output the linear map
\[
  \mathcal R F=\zeta_z F_{\mathrm{phys}}
           - b_z^{d_j}\sum_{\Phi\ {\mathrm{matched\ here}}} q_\Phi F_\Phi/\omega_\Phi
\]
has pointwise operator norm at most 2 by the column count and the bounds on the private
weights. Here \(F_\Phi\) is the private coordinate and \(q_\Phi\) is the error in
\eqref{eq:A12}. The map is defined on the whole regions of first match, is fixed in time
and acts locally on every cell.

On a combination of available columns the map gives \emph{exactly} the corresponding
combination of their lists multiplied by \(b_z^{d_j}\). This holds also for averages of
projections, since columns matched later have zero coefficient in an earlier
combination. We can therefore estimate \emph{subtotals} of modes without a factor for
the number of modes in the energy bound.

We choose \(M\ge D^{100}\), with \(\log M\le W\), to dominate the path counts of modes,
the coefficient masses of the outputs on any decision cell and the heights in
\eqref{eq:A13}. The bound includes the totals over roles and groups. This is possible
since on decision cells of the tree the local input norms are bounded and the private
coordinates give main bounds for the output coefficients. The bounds are uniform in the
offsets and in all subsequent choices of depths. We also require
\(M\ge\exp((1+k+P)^2)\), so every later factor denoted by \(W\) is \(o(M^\eta)\) for
each fixed \(\eta>0\).

\subsubsection{A joint multiplier}\label{sec:A7.1}

To exploit cancellation of the quadratic terms we treat the four branch factors together
along a progression. On the actual use cells, apart from a set of negligible total
length, we can approximate
\[
  B(x,t)=\prod_{l\in S} b_z(x+lt)^{d_l}
\]
on the progression domain \(y_l\in I\) by a trigonometric polynomial in
\((\Omega x,\Omega
t)\) with \(L^2(dx\,dt/r_I^2)\) error at most \(M^{-1000}\). We bound its coefficient
mass and largest index by \(A\ge M^{100}\) with \(\log A\le W\), fixed before the
remaining parameters. Indeed, writing \(U=\vartheta_z x,V=\vartheta_z t\) and
\(n_l=\lfloor
U+lV-s_z\rfloor\) for the cube offset \(s_z\), we obtain the joint exponent
\[
  -U^t C_z\sum_l d_l n_l - V^t C_z\sum_l l d_l n_l .
\]
The three cancellations bound the entries of both integer vectors. For a coordinate with
\(r_I|\vartheta_{z,j}|<M^{-100}\) we omit the cell if the corresponding floor changes
inside \(I\). Under a uniform choice of offset this has probability at most \(M^{-100}\)
per such coordinate. Otherwise the two entries vanish and we can set them identically
equal to zero in the abstract multiplier. The resulting function has period \(Q_z\) in
each entry of \(U,V\) because the remaining integer combinations are invariant under
integer translations.

Between the cut hyperplanes the first derivatives satisfy a main bound. For any of the
other coordinates the normalized measure of the progression variables within distance
\(\tau'\) of a cut is \(O(M^{100}\tau')\), as we see in the coordinates \(y_l,t\). We
convolve in all coordinates with the product of the Fej\'er probability kernels of order
\(n'\). In one coordinate the squared sine quotient bounds the mass beyond distance
\(a'<Q_z/2\) by \(C Q_z/(n'a')\).

We first take \(\tau'=M^{-4000}\) and then choose \(a'\le\tau'/10\) so that
displacements of this size away from the strips change the multiplier by at most
\(M^{-1200}\). We take \(n'\) large enough that the sum of the tails is at most
\(M^{-1200}\). These parameters and the number \((2n'+1)^{2\dim\Omega}\) of modes have
logarithms bounded by \(W\). Since the convolution has modulus at most one, the strip
and tail estimates give the required approximation. We retain the original multiplier in
the principal norm estimates.

\subsubsection{Graph parameters and blocks}\label{sec:A7.2}

The two graphs below compare frequencies at opposite ends of a range of depths. We
choose the height bounds first so that the width of this range can be fixed
independently of the exponent in the comparison estimate. We take \(m\ge2\) to be a
polynomial bound in \(k\) for the dimensions in \eqref{eq:A13} and the dimension of
\(\Omega\), and put
\[
  \begin{gathered}
   \Xi=A^{1000},\qquad C_*=(100mM)^{100m^4},\quad R_*=\lceil\log_2 C_*\rceil+30,
     \\
   \Delta=10,\quad \delta=10^{-12}.
  \end{gathered}
\]
In dimension \(\le m\) we can express a rational vector of entry heights \(\le M\) in
any independent spanning list of such vectors with coordinates and a common denominator
bounded in absolute value by \(C_*\). Indeed, after clearing at most \(m(m+1)\)
denominators simultaneously, we can apply Cramer's rule to a nonsingular row minor. We
use the resulting bound in the choices
\[
  \begin{gathered}
     J=\left\lceil 10^6\delta^{-2}m R_*(1+\log(2D))^2\right\rceil,\qquad
     B_0=\lceil(100m C_*12^{R_*}\Xi)^{20}\rceil,\\
     L_l=12^l,\qquad E_l=B_0^{l+1}\qquad(0\le l\le J).
    \end{gathered}
\]
The height of the rational tests and the separation between their two possible ranges of
values will be given by
\[
  \mathcal H=(100m M E_J L_J \Xi)^{20},\qquad
     \mathcal T=(100m\mathcal H)^{100m^4}\Xi .
\]
These heights have logarithms \(\le W\). The comparison below uses only vectors of height
\(\le\mathcal H\).

By \S\ref{sec:annuli}, for any fixed real vector of dimension at most \(m\)
all nonzero evaluations on rational rows of height \(\le\mathcal H\) have
base-two logarithms of their moduli in at most \(m\) intervals of length
\(W_1=100m^4\log_2(100m\mathcal H)\).

We take a dyadic integer block length \(K_{\rm blk}\) between \(10^3(W_1+\log_2\mathcal T+1)\) and
twice that value. In particular \(K_{\rm blk}\le W\), and this choice precedes the choice of
\(Q\).

We partition the integer depths into consecutive blocks \([b_0,b_0+K_{\rm blk})\) and associate to
each block the three depths
\[
  u=b_0-4K_{\rm blk},\qquad v=b_0-2K_{\rm blk},\qquad t_0=b_0+K_{\rm blk} .
\]
In a \(B\) slot we freeze the output at \(u\), with the convention of zero before the
root. We need only those \(v\)-cells \(J_v\) with a descendant use of the group in the
block. On each we keep the entire list available at its \(u\)-ancestor, including modes
with zero coefficients. Thus the frozen sum
\(\widetilde Z=\mathcal R Z_{G,u}=b_z^{d_j}\sum_\mu c_\mu e(\gamma_\mu y)\) has constant
coefficients there. The lists are inherited as the blocks advance along the path, with
the empty list when \(u\) precedes the root.

At height \(l\) we define two graphs on this same list. Their respective edge conditions
are
\begin{equation}
\tag{A21}\label{eq:A21}
  \begin{gathered}
     |\gamma_\mu-\gamma_\nu+n\cdot\Omega/L_l|
         \le \Xi/r_v\quad\text{or}\quad \le\Xi/r_{t_0},
     \\
     n\in\mathbb Z^{\dim\Omega},\quad |n|_\infty\le E_l .
    \end{gathered}
\end{equation}
We denote their components by \(F_l,C_l\), respectively, and call them fine and coarse.
\emph{At the same block} each fine edge is coarse, so \(F_l(\mu)\subseteq C_l(\mu)\).
Both partitions coarsen with increasing \(l\), as is seen by using \(12n\) at the next
height. Along a path both graphs retain their earlier edges. A second inclusion goes in
the other direction across time. At a separation of at least three block steps every
earlier coarse edge is a later fine edge. We will need both inclusions in counting
chains.

A primary is exceptional in a block if some rational test on its vector \(X\) in
\eqref{eq:A13} has height \(\le\mathcal H\) and fails the alternative
\begin{equation}
\tag{A22}\label{eq:A22}
  |a\cdot X|\le\mathcal T^{-1}/r_v\quad\text{or}\quad
     |a\cdot X|\ge\mathcal T/r_{t_0}.
\end{equation}
We also count every primary as exceptional if \(\Omega\) fails this test. A given
primary is exceptional in at most \(12m\) blocks along a path. Indeed, each of the
intervals of logarithmic values found above meets at most six of the excluded windows,
since their endpoints advance by \(K_{\rm blk}\) and their widths are \(3K_{\rm blk}+2\log_2\mathcal T\).
Both vectors are fixed after the first match.

For a nonexceptional primary we write \(\mathcal N\) locally for the rational space spanned by
the rows satisfying the small alternative. Any row of height \(\le\mathcal H\) in \(\mathcal N\)
also has small evaluation. Cramer's rule as above bounds the sum of the absolute values
of its basis coefficients by \((100m\mathcal H)^{20m^4}\), too small to reach the large
alternative. We write \(\mathcal N_0=\{q:(0,q,0)\in \mathcal N\}\), with the middle coordinates
corresponding to \(\Omega\).

\paragraph{Quantitative block length.}
The choices in \S\ref{sec:A7.1} and the main bounds on first derivatives allow the
reciprocal strip widths, reciprocal convolution radii and Fej\'er orders all to be
fixed powers of \(M\). The logarithm of the mode count incurs a further factor
polynomial in \(k\). Thus \(A=\lceil\exp(P^{200})\rceil\) suffices. The orders of \(\log C_*,R_*,J\) are at most 100, those of
\(\log\Xi,\log B_0\) at most 200, and those of
\(\log E_J,\log L_J,\log\mathcal H,\log\mathcal T,W_1,K_{\rm blk}\) at most 300. In
particular \(2+K_{\rm blk}\le P^{1000}\).

\subsubsection{Heights at which a primary joins itself}\label{sec:A7.3}

The next observation lets us pass from a path in the coarse graph to a single edge in an
earlier fine partition. For a nonexceptional primary there are at most \(4mR_*\) heights
for which either \(l<\Delta\) or the following implication fails.
\begin{equation}
\tag{A23}\label{eq:A23}
  \begin{gathered}
   \text{Two modes of this primary in one } C_l
          \ \\
   \Longrightarrow\ \text{they are directly joined in }F_{l-\Delta}.
  \end{gathered}
\end{equation}
We denote insertion into the middle coordinates by \(\iota\). Summing along a simple
coarse path and using \eqref{eq:A13} at the two endpoints gives
\[
  |(a+\iota n_l/L_l)\cdot X|\le M\Xi/r_{t_0},\qquad |n_l|_\infty\le ME_l
\]
with \(a\) of height \(\le M\). The rational row in this estimate belongs to \(\mathcal N\) by
\eqref{eq:A22}.

For each \(i\) we denote by \(V_i\) the rational span of the height-\(M\) rows \(a'\)
satisfying \(a'+\iota n/L_i\in \mathcal N\) for some integral vector with \(|n|_\infty\le ME_i\).
We also denote by \(U_i\) the rational span of the integral vectors in \(\mathcal N_0\) of sup
norm at most \(C_*^3 M E_i\). Both sequences are increasing. We exclude \(l<R_*\) and,
for each rank increase in either sequence, the \(R_*\) heights starting at that
increase. Each of the two spans then has the same value at \(l-R_*\) and at \(l\).

At one of the remaining heights we write \(a=\sum b_j a_j\) in a basis of the earlier
defining rows with witnesses \(n_j\). The coefficients \(b_j\) have a common denominator
\(D_*\le C_*\) and absolute values bounded by \(C_*\). Subtracting the two representations
modulo the space of small rows gives
\[
  n_l-12^{R_*}\sum b_j n_j\in \mathcal N_0.
\]
Multiplication by \(D_*\) gives an integral vector of size at most \(C_*^3 M E_l\) by the
growth of \(E_l\). Thus the difference lies in \(U_l=U_{l-R_*}=U\). We claim that there
is an integral vector \(n'\) with \(n_l-12^\Delta n'\in U\).

In the quotient of the integer lattice by its intersection with \(U\), multiplication by
any nonzero integer is injective. In this quotient \(D_*[n_l]=12^{R_*}\sum D_* b_j[n_j]\). We
can therefore cancel the factors of 2 and 3 in \(D_*\). Since each valuation of \(D_*\) is
at most \(\log_2 C_*\), the remaining powers of 2 and 3 have exponents at least
\(2R_*-\log_2 C_*\ge2\Delta\) and \(R_*-\log_2 C_*\ge\Delta\), respectively. B\'ezout's
identity for the remaining factor of \(D_*\) and \(12^\Delta\) gives the claimed
divisibility.

We now have \(n'-12^{R_*-\Delta}\sum b_jn_j\in U\). By rounding the coordinates of this
difference in an independent set of integral spanning vectors from the definition of
\(U_{l-R_*}\), we can subtract integer multiples of these vectors from our
representative. This preserves the congruence and gives
\[
  |n'|_\infty\le (12^{R_*}m C_*+m C_*^3) M E_{l-R_*}\le E_{l-\Delta}.
\]
Then \(a+\iota n'/L_{l-\Delta}\in \mathcal N\), still of height at most \(\mathcal H\). Its evaluation
is small, proving \eqref{eq:A23}. This proof allows arbitrary rational relations among the
horizontal entries.

\subsubsection{Good modes and discarded energy}\label{sec:A7.4}

For a component \(D'\) we denote its set of distinct primaries by \(\pi D'\). We measure
the rank of a component by the integer part of the logarithm to base \(1.1\) of its
number of distinct primaries. A mode is good at \(l\ge\Delta\) if
\[
  \lfloor\log_{1.1}|\pi F_{l-\Delta}|\rfloor
     =\lfloor\log_{1.1}|\pi C_l|\rfloor
\]
for the components containing it, and if at least \(9/10\) of the primaries in \(C_l\)
are nonexceptional and satisfy \eqref{eq:A23} at \(l\). All other heights, including
\(l<\Delta\), are bad for the mode. The \emph{core} consists of those modes with at most
\(\delta(J+1)\) bad heights. We denote the subtotal of the remaining modes, including
the unimodular factor, by \(V_{G,b_0}\) on the required \(v\)-cells and extend it by
zero elsewhere. These decisions are constant on each \(F_0\).

Two good modes in the same \(C_l\) have a common predecessor \(F_{l-\Delta}\). Indeed,
each predecessor has more than \(|\pi C_l|/1.1\) distinct primaries, so the intersection
of the two primary sets contains a primary satisfying \eqref{eq:A23}. The resulting edge
joins the predecessors. It follows also that all core modes in a given \(C_0\) are good
at exactly the same heights in the range
\[
  \mathcal J=\{\lceil 4\delta J\rceil,\ldots,J\}.
\]
Indeed, any two such modes have a common good height below this range, so they already
have the same fine predecessor there. All subsequent fine and coarse components relevant
to the test agree. For each core mode the fraction of bad heights is at most \(2\delta\)
in \(\mathcal J\). If the pivot test for \(\Omega\) fails, there are no core modes.

The crucial point is that even after summation over blocks the discarded part satisfies
the estimate
\begin{equation}
\tag{A24}\label{eq:A24}
  \sum_{G,b_0}\|V_{G,b_0}\|_2^2\le G_0|R| .
\end{equation}
Here and below the number of choices of leaves and slots is polynomial in \(k\) and can
be absorbed in a small loss. To estimate the discarded part we first bound the length of
a chain of interacting components. Components at the same level of this ordering will
then give a Bessel family of testing rows.

We divide the blocks into three residue classes. In a given class the events are the
discarded \(F_0\) components on the required \(v\)-cells. Within each group we link an
event to a later one on a descendant path if the events have identical or adjacent modes
in the later fine graph at height zero. Along any chain of such links, at each height
\(l\), the successive sets of primaries satisfy
\[
  P_{i,l}\subseteq C_{i,l}\subseteq P_{i+1,l},
\]
where the two sets at each event are the primaries of the fine and coarse components of
one of its modes. The first inclusion follows from \eqref{eq:A21} in the same block and
holds even at the last event. For the second inclusion we need a next event, the spacing
between blocks and the link between the events. Both arrays also increase with height.

Writing \(D'=1+\lceil\log_{1.1}D\rceil\), we claim that in a chain of \(n\) events the
total number of bad heights due to unequal ranks or to \(l<\Delta\) is at most
\[
  n\Delta(1+D')+(J+1)D'.
\]
Indeed, at \(l\ge\Delta\) the difference between the coarse rank and the fine rank at
\(l-\Delta\) is the sum of the change in fine rank over these heights and the difference
between coarse and fine ranks at \(l\). The first contribution telescopes in height with
multiplicity \(\Delta\). At each height the second sums to at most \(D'\) along the
chain.

For increasing nonempty sets of size at most \(D\) the sum of the fractions of marked
elements is at most \(A'(1+\log D)\) if each element is marked at most \(A'\) times. To
see this we order the elements by entry and bound each contribution by the reciprocal of
the element's rank in this order. We apply the observation first in time at fixed height
to the exceptional primaries and then in height at a fixed event to the failures of
\eqref{eq:A23} among the nonexceptional primaries. Since failure of the proportion test
requires more than a tenth of the primaries, the additional number of bad incidences is
at most
\[
  10(1+\log D)\big[(J+1)12m+n\,4mR_*\big].
\]
Every event has more than \(\delta(J+1)\) bad heights. The coefficients of \(n\) in the
two upper bounds above are small enough, by the choice of \(J\), to absorb both terms
into the resulting lower bound for the total number of bad heights. Thus the chain
length is at most \(C_\delta
m(1+\log D)\), a polynomial bound in \(k\) alone.

We assign to each event the length of the longest chain ending there. Two distinct
events at the same level on overlapping cells can have neither identical nor adjacent
modes in the later fine graph. This holds also for two events on the same cell. Within
the group the sets of labels at this level are therefore disjoint along a path, and
their frequencies have mutual separation \(>\Xi/r_v\) on the finer cell.

We use this separation to test an entire subtotal at once. For an event on \(J'\) with
frozen subtotal \(T_e\) we take the scalar row given by the vector
\[
  \frac{1_{J'}T_e}{|J'|^{1/2}(\|T_e\|_{J'}+M^{-20})}.
\]
The rows at one level in one group have squared Bessel bound at most 2. Each row has
norm at most one. For overlapping cells the common unimodular factor cancels, and
integration of an exponential bounds the normalized inner product of each pair of unit
modes on the smaller cell by \(O(\Xi^{-1})\). Thus for scalars \(a_e\) the sum of the
absolute values of the cross terms in the squared synthesis norm is bounded by
\[
  C M^{42}\Xi^{-1}\int\left(\sum_e |a_e|1_{J'}/\sqrt{|J'|}\right)^2
     \le C M^{43}\Xi^{-1}\sum_e|a_e|^2
\]
by the path count at this level. No outside mode is adjacent to the component in the
fine graph. Consequently the action on the full \(\widetilde Z\) differs from that on
\(T_e\) by at most \(C|J'|^{1/2}M^{22}/\Xi\). The latter action is at least
\(|J'|^{1/2}(\|T_e\|_{J'}-M^{-20})\).

We can now test the frozen outputs jointly even though the depth of freezing varies.
Within one group we first compose the rows with its fixed map \(\mathcal R\) and then
insert the outer group projection at the decision ancestor \(u\) by \eqref{eq:A8},
averaging by Jensen's inequality. The adjoints now have range in \(\mathcal V_G\) on the
entire \(u\)-cell. By duality \eqref{eq:A15} gives a joint Bessel bound. A second
application of \eqref{eq:A8} inserts the shared inner histories and basic projections
at \(u\). The rows are still local on \(u\)-cells, so the first test of \eqref{eq:m5}
gives the squared bound \(G_0|R|\), absorbing \(M_0^2\) into \(G_0\).

The additive errors of size \(M^{-20}\) have negligible square sum by disjointness of
the labels along paths and the bound on the number of groups. Summation over the chain
levels and the block residues still costs only a small loss. Finally, for different
\(F_0\) subtotals on the same cell the cross integrals in normalized units are
\(O(\Xi^{-1})\) per pair of unit modes. The coefficient sums and the same path counts
absorb these errors. This proves \eqref{eq:A24}. The number of modes enters only in
negligible errors and in the choice of the range of heights.

\subsection{The decomposition and persistent representatives}\label{sec:A8}

We can now separate the part of the frozen expansion to which the counting argument
applies. For a \(B\) slot at depth \(s\) in a block the decomposition is
\begin{equation}
\tag{A25}\label{eq:A25}
  \begin{aligned}
     Z_{G,s}&=A_{G,b_0}+S_{G,s}+\mathcal E_{G,b_0},&
     A_{G,b_0}&=\widetilde Z-V_{G,b_0},\\
     S_{G,s}&=Z_{G,s}-Z_{G,u}+V_{G,b_0},&
     \mathcal E_{G,b_0}&=(Z_{G,u})_{\mathrm{phys}}-\widetilde Z .
    \end{aligned}
\end{equation}
In this identity and in the forms we take physical parts. We place the physical
remainders in the helper input space with zero private coordinates. A \(U\) slot
consists entirely of the remainder \(S_{G,s}=Z_{G,s}\). These remainders are the fixed
bases required in \S\ref{sec:A6.1}. They are defined before any helper projection.
Although the parameters used to construct them are chosen later than the main
projections, there is just one base per group, role, leaf and use.

The jump estimate \eqref{eq:A18}, the bound \eqref{eq:A24} for the discarded part and
the error bound \eqref{eq:A2} give
\begin{equation}
\tag{A26}\label{eq:A26}
  \sum_{I\ {\mathrm{used}}} |I|\sum_{G\ {\mathrm{current}},j}\|S_{j,G,s}\|_I^2
           \le W|R|.
\end{equation}
Indeed, the intervals \((u,s]\) in the jump estimate as \(s\) varies have overlap
\(O(K_{\rm blk})\), and the fixed contribution \(V\) occurs at most \(K_{\rm blk}\) times.

We choose the offsets of the groups by averaging. For a uniform offset the probability
that \(\zeta_z(y)\ne1\) at a fixed point is at most \(4m\delta_c\). The original
\(Z_{G,u}\) is already fixed and has pointwise bound \(D\) on the cells in question. The
correction in \(\mathcal R\) on this combination is at most \(D\delta_c\), with the
coefficient mass included in \(D\). By the original path multiplicity the expected sum
in the form of \eqref{eq:A26} for the \(\mathcal E\)'s is at most \(D^{-80}|R|\). The
expected sum of lengths of the uses where a slow coordinate crosses a cut in
\S\ref{sec:A7.1}, counted over groups, is also at most \(D^{-80}|R|\).

We can thus fix offsets for which the combined cost is at most \(2D^{-80}|R|\),
including the polynomially many leaves by the margin in \(D\). We omit the crossing
cells and the cells where the sum of squared normalized physical errors exceeds
\(D^{-20}\). The original contribution of these cells is negligible. Elsewhere replacing
\(Z\) by \(A+S\) in each whole argument costs \(O(e^{-3k})|R|\) in absolute error after
summation over uses, by \eqref{eq:A5} and the path counts. Before expanding individual
terms we shall also require the remainders to be small, so each factor will be bounded
in norm. The offsets are all fixed before the helper construction, and \eqref{eq:A24}
holds for every choice of offsets.

\subsubsection{Successful components}\label{sec:A8.1}

Our counts along a path must distinguish new components from repeated occurrences of the
same modes. At height \(l\in\mathcal J\) a coarse component is successful if it contains
a core mode good at \(l\). Its good modes have a common predecessor \(F=F_{l-\Delta}\).
We assign the component the type
\[
  \left(\lfloor\log_{1.1}|\pi F|\rfloor,\ \lfloor\log_{1.1}|F|\rfloor\right).
\]
There are at most \(W\) types. For each group, role, height and type we choose a
representative mode in \(F\). If an earlier successful component of this type on the
path has its predecessor contained in the present \(F\), we inherit its representative.
Otherwise we take the first mode of \(F\) in a fixed label order.

To see that inheritance is consistent, suppose two successful components of the same
type on comparable cells have equal or adjacent modes in the later coarse graph at
\(l\). Earlier coarse edges persist, so the earlier component lies in the later one. If
the later primary set has size \(n\), the later predecessor contains more than \(n/1.1\)
primaries and the earlier one more than \(n/1.1^2\) by the first type coordinate. They
share more than \(n/10\) primaries. At least one shared primary satisfies \eqref{eq:A23}
at the later time, so its two witnessing modes are joined in the later fine graph at
\(l-\Delta\). The entire earlier predecessor therefore lies in the later one.

If two earlier predecessors are eligible for inheritance, each contains more than half
the current number of predecessor modes by the second type coordinate. They intersect
and hence are nested by the preceding argument. Induction shows that they give the same
representative. We make these choices in block order on the \(v\)-cells. Overlapping
uses in one block have the same data on the earlier cell.

Consequently distinct representatives of this fixed type on a path, occurring at depths
\(s,s'\), satisfy
\begin{equation}
\tag{A27}\label{eq:A27}
  |\gamma-\gamma'+n\cdot\Omega/L_l|>\Xi\max(r_s^{-1},r_{s'}^{-1}),
                     \qquad |n|_\infty\le E_l .
\end{equation}
In fact every pair of modes from the two components satisfies the stronger separation at
the \(t_0\) scale of the later block, even if one of the representatives is no longer
selected at the second use.

On an actual cell \(I\) we measure each successful coarse component \(C\) by
\begin{equation}
\tag{A28}\label{eq:A28}
  a_C^2=\sum_{D'\subseteq C,\ D'\ {\mathrm{a}}\ C_0}
             \|A_{D'}\|_I^2,
\end{equation}
where \(A_{D'}\) is the core subtotal on the minimal coarse component \(D'\). By
\eqref{eq:A21} distinct minimal coarse components are separated at the scale of the
current cell. For any subset of them the squared norm of the sum of their core subtotals
differs from the sum of the squared norms by at most \(CM^2/\Xi\), since the unimodular
factor cancels. The same estimate holds for other subtotals on distinct components. Thus
the subtotal on any selected union in \eqref{eq:A28} has norm \(\le
a_C+M^{-1000}\), and
\[
  a_C^2\le 2\|T_C\|_I^2+2\|V_C\|_I^2+CM^2/\Xi,
\]
where \(T_C\) is the full frozen subtotal and \(V_C\) the discarded part. Comparing with
the whole partition bounds the sum of \(\|V_C\|_I^2\) over disjoint coarse components by
\(\|V_{G,b_0}\|_I^2+CM^2/\Xi\).

For each height, type, slot and dyadic threshold \(\sigma\in[M^{-11},2M^2]\) we take the
first actual cells along the branches on which a given representative has size at least
\(\sigma\). For one representative these cells are disjoint. For different
representatives of the fixed type in one group, all pairs of modes on overlapping first
cells have the separation proved above.

The testing rows used for \eqref{eq:A24} now bound the sum of \(\|1_I T_C\|_2^2\) over
these first cells by \(G_0|R|\). We use \(T_C\) on \(I\) in place of \(T_e\) on \(J'\),
still with decision depth \(u\). Outside modes are nonadjacent in the coarse graph, and
the row has the same coefficient and path multiplicity bounds. For the \(V_C\) terms,
grouping disjoint cells at each depth and using \eqref{eq:A24} gives at most
\(K_{\rm blk} G_0|R|\). Hence
\begin{equation}
\tag{A29}\label{eq:A29}
  \sum_{\mathrm{first\ cells}}|I|\sigma^2\le W|R| .
\end{equation}
There are only \(W\) threshold and type choices, since \(\log M\le W\).

Every path on which a representative occurs with size in \([\sigma,2\sigma)\) passes
through a first cell for its threshold \(\sigma\). We therefore count the representative
just once per bin on the path. By \eqref{eq:A7}, \eqref{eq:A26}, \eqref{eq:A29} and
Markov's inequality, outside a set of paths of measure at most \(|R|/20\) we have the
following two bounds with one fixed \(W\), increasing its power if necessary. We call
the remaining paths good.

\begin{itemize}
\item The squared remainder sizes, summed over uses, groups, leaves and roles on the
path, have total \(\le W\).

\item For each height, type, slot and dyadic bin \([\sigma,2\sigma)\) in the indicated
range we count the distinct representatives in the bin along the path and sum these
counts over groups. Multiplying the result by \(\sigma^2\) gives at most \(W\).
\end{itemize}

We test only actual uses and may count all of them before any later omissions. The
weight of a first cell in the path sum is constant on that entire cell. Thus neither the
count nor the insertion of the row in \eqref{eq:A29} requires knowledge at the decision
depth of which later use will witness the decision. In particular the sizes in both path
bounds are computed on whole cells even when the path point differs from the points of
integration.

\subsection{The terms with at least three core slots}\label{sec:A9}

For terms with at least three core inputs we shall count the depths at which a fixed set
of frequencies can contribute. On each good path, for one leaf and one such term, we
prove the estimate
\begin{equation}
\tag{A30}\label{eq:A30}
  \begin{gathered}
     \sum_{I\ {\mathrm{on\ path}}}\min\left(4h,\,
     \left|\sum_{G\ {\mathrm{current}}} H_I^S(\text{term in }G)\right|\right)
     \\
     \le W\big(h\varepsilon^{-20}+\sqrt{\varepsilon}\big)+O(e^{-2k}),
     \qquad 0<\varepsilon<1/10 .
    \end{gathered}
\end{equation}
Here we restrict the sum to cells retained in \S\ref{sec:A8} on which the individual
remainder sizes are at most one. We denote the set of three or four core roles by
\(J_c\). If there is an open role \(i\notin J_c\), its input is \(S_{i,G,s}\).

\subsubsection{Annuli and an output window}\label{sec:A9.1}

At a fixed height \(l\in\mathcal J\) we write
\(\omega=\Omega/L_l,\ R_s=1/r_s,\ B_l=\lfloor
E_l/10^5\rfloor\). In each core role we take one successful component and restrict it to
a union of core subtotals on minimal coarse components good at \(l\). We denote the
frequencies of the representatives of this tuple by \(\gamma_j\). Each selected mode has
frequency
\begin{equation}
\tag{A31}\label{eq:A31}
  \begin{gathered}
   \gamma_j+n\cdot\omega+e',\quad n\in12^\Delta\mathbb Z^{\dim\Omega},\\
   |n|_\infty\le 12^\Delta M E_{l-\Delta},\quad |e'|\le M\Xi/r_v
  \end{gathered}
\end{equation}
by summation along a simple path in the common fine predecessor. In units of \(R_s\) the
error is less than \(A^{-500}\) since \(b_0-v=2K_{\rm blk}\). In this notation the shifts of the
joint multiplier of \S\ref{sec:A7.1} have indices of size at most \(A L_l\) divisible by
\(12^\Delta\), since \(l\ge\Delta\). By construction all sums of up to 20 such indices,
with factors of modulus at most four, have sup norm at most \(B_l\).

For the tuple to contribute appreciably we need an annular condition for \emph{every}
triple of core roles. For a triple missing index \(i\) the condition is
\begin{equation}
\tag{A32}\label{eq:A32}
  \begin{gathered}
     A^{-10}R_s\le
     \left|\sum_{j\ne i}(j-i)\gamma_j+n\cdot\omega\right|\le A^{10}R_s,
     \\
     n\in12\mathbb Z^{\dim\Omega},\quad |n|_\infty\le B_l
    \end{gathered}
\end{equation}
for some \(n\). To see why failure gives a negligible contribution, we take the row with
the missing slot open and multiply it by \(b_z(u)^{d_i}\), compensating in slot \(i\).
For individual unit modes the joint multiplier approximation introduces an error of
\(O(M^{-1000})\) in the normalized row norm by Cauchy--Schwarz in \(t\). For each mode
of the polynomial, \eqref{eq:A31} gives a \(t\)-frequency of modulus either less than
\(2A^{-10}R_s\) or greater than \(A^{10}R_s/2\). In the first case cancellation at the
anchor allows us to subtract the constant. In the second we integrate by parts in \(t\).
Summing with coefficient mass \(A\) gives \(O(A^{-9})\). The remaining slot may contain
any test of bounded norm, in particular another unit mode. We have used only the anchor
at which \eqref{eq:A32} fails.

For four core roles a passing tuple contributes at most \(C\prod a_{C_j}\) up to
negligible errors by \eqref{eq:A5} and \eqref{eq:A28}. With three core roles we can
localize the test in the remaining slot to the window
\[
  \mathcal W_s=\left\{\begin{gathered}p\in\mathbb Z:
     |p+r_s(\textstyle\sum_{j\ne i}\gamma_j+n\cdot\omega)|\le 2A^{10}
     \\
   \text{for some }n\in12\mathbb Z^{\dim\Omega},\ |n|_\infty\le B_l\end{gathered}\right\}.
\]
We write \(\beta_s\) for the \(\ell^2\) norm in this window of the normalized Fourier
coefficients on \(I\) of \(S_{i,G,s}\overline{b_z^{d_i}}\) with respect to the
characters \(e(p(y-\inf
I)/r_s)\). This quantity depends on the tuple. We claim that the tuple contributes at
most \(C\beta_s\prod a_{C_j}\) up to negligible errors.

For the projection onto the window this follows by pairing with the original multiplied
row and using \eqref{eq:A5} and unimodularity. For the complementary projection we again
use the polynomial approximation on a pure tuple. Its output frequencies are
\(\sum\gamma_j+n\cdot\omega+O(M\Xi/r_v)\). After removal of each frequency the envelope
is the integral of the kernel against a \(t\)-modulation. It is supported in the
interior and its scaled derivatives of each fixed order are bounded. Two integrations by
parts in the output variable bound the square root of the sum of squared Fourier
coefficients outside the window by \(C A^{-15}\) per mode.

The tails summed over the modes and the approximation error are negligible. In these
estimates an additive error of \(O(M^{-500})\) per selected tuple suffices by
\(A\ge M^{100}\), the coefficient bound \(M\) and the margin in \eqref{eq:A28}. We can
allow \(O(M^{-400})\) after passing to products. In all the principal estimates we have
retained the original multiplier of modulus one.

For a fixed group, height and choice of types, the separation of representatives has two
consequences for passing tuples.

\begin{itemize}
\item At one use two core representatives determine every other core representative.
Indeed, for two possible choices of a third representative we subtract the expressions
in \eqref{eq:A32} for the triple containing the given pair and divide by the coefficient
of the third frequency. This coefficient has modulus at most four, so divisibility by
twelve leaves an integral shift. For distinct choices the resulting bound contradicts
\eqref{eq:A27}. The same argument works at two different uses with the larger value of
\(R_s\).

\item With three core roles, distinct tuples at one use sharing a given core
representative have disjoint windows. Otherwise subtraction of the corresponding
anchored tests and window sums gives a two by two system for the other two differences
with rows \((1,1),(j-i,k'-i)\). The determinant has absolute value in \(\{1,2,3,4\}\).
The resulting shifts are integral and have size at most \(100B_l\), with errors of at
most \(100 A^{10}R_s\), contradicting \eqref{eq:A27}. Thus for each fixed vertex the sum
of the corresponding \(\beta_s^2\) is bounded by \(\|S_{i,G,s}\|_I^2\).
\end{itemize}

To obtain uniqueness also in time we divide the depths into residue classes of spacing
\(S_0=\lceil100\log_2(10mMA)\rceil\). In one class a fixed core pair occurs at most
once. Indeed, the first assertion fixes the triple of representatives. Subtracting the
expressions in \eqref{eq:A32} at two different times would give at the later use a pure
shift of size between \(A^{-10}R_s/2\) and \(2A^{10}R_s\). This contradicts the pivot
alternative \eqref{eq:A22} there, since the rational height is within \(\mathcal H\) and
a successful component requires a nonexceptional primary. The argument includes the case
of zero horizontal dimension. The spacing is polynomial in \(k+P\).

\subsubsection{Using common good heights without splitting a large coefficient sum}\label{sec:A9.2}

The modes in an entire term need not have a common good height. We can nevertheless
apply the preceding estimates without summing the absolute values of all the
coefficients. For each pure tuple separately we sample independent uniform heights in
\(\mathcal J\) until all its core modes are good. The procedure stops almost surely
since each mode fails with probability at most \(2\delta\), so averaging the tuple at
this stopping time leaves it unchanged.

At every unsuccessful trial we record the \emph{first} failing role, requiring success
of all preceding roles and failure of that one. At the final height \(l\) we require
success of all roles. For a fixed string of \(n\) failures the conditions now separate
by role. By \S\ref{sec:A7.4} they select unions of core subtotals on minimal coarse
components. At the final height we group these inside the successful components as in
\S\ref{sec:A9.1}.

For a fixed final tuple of components and a fixed string we denote by \(a'_j\) the size
in \eqref{eq:A28} restricted to the selected minimal components. This size is at most
\(a_{C_j}\), and \(\mathbb
E(a'_j)^2\le(2\delta)^{n_j}a_{C_j}^2\), where \(n_j\) counts the prescribed failures in
that role. The latter inequality follows term by term in the squared sum by dropping all
other requirements. H\"older's inequality with \(|J_c|\) factors and the pointwise size
bound give an expected product of at most \((2\delta)^{n/|J_c|}\prod
a_{C_j}\). The final representatives determine the window and the tests independently of
the string. Thus summing over at most \(4^n\) strings and then over all \(n\) costs only
a constant.

To keep the sum of the numerical errors finite we truncate after
\(n_0=\lceil100\log(2M)\rceil\) trials. The probability that a given pure tuple is still
untreated is at most \((8\delta)^{n_0}\). Multiplication by even the full absolute
coefficient masses leaves this negligible. There are at most \(M^{150}\) strings through
the cutoff for large \(M\), so the errors of order \(M^{-400}\) suffice after summation
over strings, tuples, uses and groups.

In each string the final height is averaged with weight \(1/|\mathcal J|\). Once the
strings have been summed we can drop this weight for an upper bound on the nonnegative
main terms. All choices of types, heights and depth residues together cost \(W\). Here
and below polynomial factors times fixed inverse powers of \(M\) are negligible by the
initial choice in \S\ref{sec:A7}.

We group the \(a_{C_j}\) and, when present, \(\beta_s\) in dyadic bins with lower
endpoints \(\sigma_j\). We omit tuples with a factor smaller than \(M^{-10}\). There are
at most \(M^4\) tuples per group and the other factors are at most \(2M\), so the total
cost is \(O(e^{-2k})\) by the margin in \(M\). There remain at most \(W\) choices of
bins. For fixed bins the bound on one cell in one group is a constant times
\[
  (\textstyle\prod_j\sigma_j)\,N_s ,
\]
where \(N_s\) counts the distinct passing tuples of representatives in the chosen bins
at this use. Since the predecessors are disjoint, a representative in a given slot and
type designates at most one successful component at this time.

\subsubsection{A finite counting argument}\label{sec:A9.3}

We work on one path with the group, bins, residue, height and types fixed. For each core
role we denote by \(n_j\) the number of distinct representatives in slot \(j\). If the
remaining slot \(i\) is a remainder, we call it the side and put
\[
  w_s=\left\lfloor\|S_{i,G,s}\|_I^2/\sigma_i^2\right\rfloor,\qquad
     n_i=\sum_s w_s .
\]
Disjointness of the windows implies that each fixed core representative is incident to
at most \(w_s\) tuples at time \(s\). Thus \emph{for every pair of roles} \(j,k'\) the
total number of tuples is at most \(n_j
n_{k'}\). For two core roles this is the uniqueness in one residue class. For a pair
involving the side it follows by summing the incidence bound in time. We shall need this
last bound again when counting newly admitted vertices.

We may assume \(n=\max n_j>0\). We claim that for any \(0<\eta<1/10\) we can mark at
most \(W\eta^{-6}\) times so that the total number of tuples at the unmarked times is at
most \(C\eta n^2\). We consider each triple of core roles separately, using its annular
condition \eqref{eq:A32}. The projected triples form a hypergraph with edges ordered by
time. Projection is injective and no pair repeats.

In the given triple we write \(x_v=(j-i)\gamma_v\). Each edge value is the sum of the
three \(x\)'s and the recorded integral shift against \(\omega\). We put \(d'=\eta n\).
If \(d'<16\) we mark all occupied times, of which there are at most
\(n^2\le256\eta^{-2}\).

Otherwise, after each time we retain the maximal induced subgraph of minimum degree at
least \(d'\) among the edges seen so far. Its vertex set grows with time, since peeling
off vertices of degree \(<d'\) cannot remove any vertex of a subgraph with the required
minimum degree. We flag a vertex only at the time it enters the retained set.

At most \(3nd'\) edges lie outside the new induced subgraph at their own times. Indeed,
we group these edges by the latest entry time of their vertices, allowing infinity. For
a finite entry time we peel the new vertex set down to the old one using only strictly
earlier edges. Every edge in the group was already present and is removed, at a cost of
\(<d'\) per entering vertex. For entry time infinity we peel the final graph down to its
last retained set. This gives the claimed bound.

We mark every time at which some edge lies on the \emph{previous} retained set. To count
these times we begin a new block whenever the previous set has grown by at least
\(d'/4\) vertices since the beginning of the block. There are at most \(1+12n/d'\)
blocks. We write \(V\) for the initial set of a block. For a vertex admitted later but
before the time in question there were at least \(d'\) incident edges in the graph at
admission. By pair uniqueness fewer than \(d'/4\) of them meet another vertex outside
\(V\). We fix one equation with both other vertices in \(V\). Its edge may predate the
admission. If \(V\) is empty there is no edge on the previous set to consider in this
block.

Using the edges on \(V\) from before the block, we can select \(O(n(1+\log(2n))/d')\)
vertices so that every component of the following ordinary graph has size at least
\(d'/2\). We join two vertices if the third vertex of some edge containing them is
selected.

Initially the selected set is empty. We take one vertex in each smaller component. Of
its at least \(d'\) incident edges fewer than \(d'/2\) meet another vertex in that
component. By pair uniqueness the others give at least \(d'/2\) distinct choices of a
third vertex, each of which would join the component to another one. Averaging over at
most \(3n\) vertices gives one choice touching at least a fraction \(d'/(6n)\) of the
small components. Their number drops by at least half the number touched, since a
touched component either merges with another small component or joins a large one.
Iteration proves the claim.

As coordinates we take the variables at selected vertices, one variable per component
and the entries of \(\omega\). Along a simple path each equation expresses the next
variable as the negative of the preceding variable minus a selected variable and the
shift, plus the edge value. Thus each variable on \(V\) is given by an integral row on
these coordinates up to a sum of at most \(3n\) signed earlier edge values, which we
call defects. The equations fixed at admission express the additional variables using
two such rows and one more earlier defect.

At each time under consideration we substitute these expressions into one edge on the
previous set. This gives an integral row of norm at most \(B'=100(1+n)(1+m)(1+E_l)\) on
\[
  r'\le C n(1+\log(2n))/d'+m
\]
coordinates. Its absolute evaluation lies between \(\tfrac12 A^{-10}R_s\) and
\(2A^{10}R_s\), since the earlier defects together contribute at most
\(100(1+n)A^{10}2^{-S_0}R_s\). The absolute evaluations increase by factors greater than
twice the actual dimension, which is at most \(6n+m\).

The rapid growth of the evaluations bounds the number of times by a volume argument. We
keep a list of independent rows, appending each row that increases the span. If a row is
dependent, some coefficient in the list must exceed two in modulus, since otherwise its
evaluation would be too small. We replace the corresponding member of the list by the
new row.

To compare volumes in a fixed dimension we complete each list with the future rows that
increase the span, in chronological order. Since the current span is the span of all
rows seen so far, the completed list is independent and has the final rank. Appending a
row merely moves it from the completion to the current list. Each exchange more than
doubles the volume by multilinearity. The initial volume is at least one by a nonzero
integral minor, and the final volume is at most \((B')^{r'}\) by the product of the
lengths. There are therefore at most \(r'(1+\log_2 B')\) such times per block.

Since \(\log(2n)\le W\) for the core vertex counts, the total number of these marks is
at most \(W\eta^{-2}\). In the row and dimension estimates we can always replace \(3n\)
by the sum of the three core counts. In our application the side count too is at most
\(W M^{22}\) by \eqref{eq:A26} on good paths. In particular \(W\le M\) for large \(k\)
with the prescribed enlargement. Hence \(n\le M^{23}\), whereas the spacing factor is at
least \((10mMA)^{100}\). This justifies both the bound on earlier defects and the
required ratio of successive evaluations.

In addition to the times marked for the triples, we mark those at which the union of the
flags has size \(f_s>\eta n\). There are \(O(1/\eta)\) such times since
\(\sum f_s\le12n\). Apart from the \(O(\eta n^2)\) peeled edges, each triple at an
unmarked time meets a flag. Indeed, it lies on the new retained set and could not have
lain entirely on the preceding one.

With four cores a tuple must then have at least two flagged vertices, since a single
vertex misses the triple excluding it. By pair uniqueness there are at most
\(\sum_s f_s^2\le12\eta n^2\) such tuples. With three cores at most
\(\sum_s f_s w_s\le\eta n^2\) tuples meet a flag by the incidence bound for the side.
This proves the claim with the more generous allowance \(W\eta^{-6}\) for the number of
marked times. In particular we incur no additional square error from discarding
individual flagged functions.

\subsubsection{Summing the bins and groups}\label{sec:A9.4}

With all choices other than the group fixed we put \(U_G=\sum_j n_j\sigma_j^2\). The
good path bounds and the definition of the side give \(\sum_G U_G\le W\). Omitting empty
groups, we order the four counts as \(n_1'\le n_2'\le
n_3'\le n_4'=n\). Applying the pair bound to the two smallest counts, we bound the total
weighted count in a group by
\[
  n_1'n_2'\prod\sigma_j
     \le U_G^2\sqrt{\frac{n_1'n_2'}{n_3'n_4'}}.
\]
The groups with \(U_G<\varepsilon\) therefore contribute at most \(W\varepsilon\) in
total, and those with \(n_1'<\varepsilon n\) contribute at most \(W\sqrt\varepsilon\).
For the at most \(W/\varepsilon\) remaining groups we apply \S\ref{sec:A9.3} with
\(\eta=\varepsilon^3\). The unmarked times contribute at most
\(C\eta n^2\prod\sigma_j\le C\varepsilon U_G^2\) per group. At each marked time in each
group we use the original cap \(4h\). Their total contribution is at most
\(W h\varepsilon^{-19}\). Summing over the polynomially many choices by subadditivity of
the cap proves \eqref{eq:A30}.

\subsection{The cost of the core terms}\label{sec:cost}
For \(\theta=1/2\) set \(Z=P^{1000}\) for this count. In \S\ref{sec:A7.4} the chain length involves
\(m(1+\log D)\), of order zero, since the terms with \(R_*\) have been absorbed by
\(J\). Thus the loss in \eqref{eq:A24} has order zero. In \eqref{eq:A26} and
\eqref{eq:A29} the extra factor is at most \(O(1+K_{\rm blk})\) times the small losses, and so
is bounded by \(Z^2\).

There are at most \(Z\) choices in each range of heights, types, thresholds and depth
residues. For the types this follows from the bound \(O((1+\log D)(1+\log M))\), and
for the residues from the choice of \(S_0\) in \S\ref{sec:A9.1}. After summation for
the Markov tests in \S\ref{sec:A8.1}, \(Z^8\) suffices for the path bounds, including
the sum \(\sum_G U_G\) for fixed choices in \S\ref{sec:A9.4}. The failure strings in
\S\ref{sec:A9.2} give a convergent geometric sum on the main terms. Their number
enters only in the numerical errors.

We next estimate the contribution of the core terms. In \S\ref{sec:A9.3} both
\(\log(2+n)\) for the vertex counts and \(\log(2+B')\) are at most \(Z\), by the mode
bounds and the estimate \(Z^8 M^{22}\) for the side count. Thus \(r'\le C Z/\eta\).
There are at most \(C/\eta\) blocks, so the volume argument gives at most
\(Z^4\eta^{-6}\) marks, including the small-count and flag cases. In \S\ref{sec:A9.4}
we can bound \(\sum_G U_G^2\) by \(Z^{16}\), and there are at most \(Z^8/\varepsilon\)
large groups. With \(\eta=\varepsilon^3\) the marked terms contribute at most
\(C Z^{12}h\varepsilon^{-19}\) for fixed choices and the others at most
\(C Z^{16}\sqrt\varepsilon\). There are at most \(Z^{12}\) joint choices for all
sufficiently large \(k\). These comprise the height, up to four types, up to four
bins, a residue, and the leaf and role choices of order zero. Hence \(Z^{40}\)
suffices for the coefficient in \eqref{eq:A30}.

\subsection{The terms with two or more remainders}\label{sec:A11}

For \(0<\rho<1/10\) we omit the original uses on which the sum of the squared normalized
sizes of all current \(S\)'s or of the original \(U\)'s exceeds \(\rho^2\). The omitted
cells contribute at most \(W h\rho^{-2}|R|\) by \eqref{eq:A26}, \eqref{eq:A2} and the
original cap. On the remaining cells the \(Z\)'s have norms at most two and the \(A\)'s
at most four by \eqref{eq:A25} and the bound on the physical error.

The terms with at least three \(S\)'s now contribute at most \(W\rho |R|\). Indeed, in
\eqref{eq:A5} we bound one remainder by \(\rho\) and sum two others by \eqref{eq:A26}
and Cauchy--Schwarz. In the terms with exactly two \(S\)'s we replace the two \(A\)'s by
the whole \(Z\)'s. Each correction contains either a third remainder or a negligible
physical error.

Both complementary slots must come from basic \(B\)'s, since a \(U\) slot has no core.
We can therefore make the transfer of \S\ref{sec:A6.3}. On restoring \(B=Y-U\) in
\eqref{eq:A20} the terms containing an error contribute at most \(W\rho|R|\) by the
local bound on that \(U\). The term with \(Y_c,Y_{d'}\) contributes at most \(Wh|R|\) by
the full pair bound and contraction in the other two slots. It remains to sum
\eqref{eq:A19} at each fixed offset \(0<|\ell|\le2\).

\subsubsection{Freezing the two complementary slots}\label{sec:A11.1}

For a fixed signed history and transfer step the banded complementary argument is the
vector \(C_{G,s}=(A_c^{p+\ell} x_c)_p\) and the other is \(D_{G,s}=x_{d'}\).
Use only indices allowed in \eqref{eq:A19}, setting other entries to zero. On every tree cell
where the filters are evaluated both normalized norms are at most two by band
orthogonality and local contraction. Both arguments are products of operators applied to
basic \(B\)'s. We freeze them in the near bands at the start \(b_0\) of the block,
taking zero if the block starts before the root.

For this replacement we need control also on the ancestors of a use. At each depth \(s\)
of the block and for each group we consider the \(s\)-cells with a use of the group in
the block there or below. On each cell we take the maximum over the relevant groups of
the squared normalized jumps of the two arguments from \(b_0\) to \(s\). The sum of
these maxima weighted by cell length over all \(s\) is bounded by \(W|R|\).

Indeed, an outer group projection gives \eqref{eq:A18}. A term without a group
projection is shared, so we apply \eqref{eq:A9} to it only once. In a band difference we
estimate the two projections separately, treating the terminal identity on its own, and
sum over at most \(P+1\) indices. After the expansion of complements any group
projection in a complementary slot is outermost. The identity in the terminal difference
leaves a shared history. The depth intervals have multiplicity at most \(K_{\rm blk}\). This
proves the bound for the maximum without multiplying the shared contribution by the
number of groups. The transfer steps and search terms together cost only a small loss.

We omit an original use if the cell itself or any ancestor in its block fails the jump
bound \(\rho\) in a required comparison. Even counting all the descendants for \(K_{\rm blk}\)
depths gives a cost of at most \(Wh\rho^{-2}|R|\) by the preceding estimate. At each
remaining use the frozen complements have norms at most three on the cell and on every
ancestor in the block.

The substitution of the two frozen values in \eqref{eq:A19} costs at most \(W\rho|R|\)
by \eqref{eq:A5}, the two \(S\) norms and the jump bound. For this error we may sum the
\(O(P)\) band terms separately. In the frozen term we keep the bands coupled.

\subsubsection{Fixed lists for the two changing slots}\label{sec:A11.2}

With the group, block and near offset fixed, the changing slot untouched by the transfer
is \(S_{b',G,s}\). The other changing slot has bands \(A_a^p T_s S_{a,G,s}\), where
\(T_s\) is the product of helper averages already transferred. Both inputs are given on
the actual use cells and can vary from cell to cell.

To apply the block comparison we represent each input by at most \(G_0\) configurations
of fixed lists of functions. At a use we select one position from each configuration and
sum the selected entries to obtain the input there. In the banded slot each position
also has a band coordinate \(p\). The squared \(L^2\) norms of the entries, summed over
all positions, configurations, groups and blocks, satisfy
\begin{equation}
\tag{A34}\label{eq:A34}
  E_a^{\mathrm{list}}\le P G_0 |R|,\qquad E_{b'}^{\mathrm{list}}\le G_0 |R| .
\end{equation}
For the norm estimate an entry may be taken in the augmented space. We randomize only
its physical component in the form. The selected positions may vary with the cell, but
we fix all the lists before any subsequent restrictions of the uses.

In a \(U\) slot we take one position for each depth and restrict its function to the use
cells of the group at that depth. The current group bound from \eqref{eq:A15}, the
estimate \eqref{eq:A2} and the subsequent contractions give \eqref{eq:A34}, allowing a
factor \(P+1\) on the banded side.

For \(B\) we separate the remainder in \eqref{eq:A25} into the fixed contribution \(V\)
and the jump from \(u\). With a band index fixed when necessary, we denote the
subsequent operator by \(T'_s\). In the banded slot this includes the band projection
and is a difference of products. In the untouched slot it is the identity.
Apply the prefix identity of \S\ref{sec:prefix} from \(b_0\) to \(s\).
Use the base and the \(O(\log(2+K_{\rm blk}))\) lengths as configurations, with position
the selected binary interval or a zero entry if absent. Restrict each difference
to the union of the use cells selecting it. All these cells use the same function,
so repeated selection costs no further energy.

For \(W_s=T'_s V\) we apply the finite index version of \eqref{eq:A9} at each length and
then \eqref{eq:A24}. We couple the choices in the helper averages across times, so no
enumeration of the pads is needed.

For \(W_s=T'_s(Z_{G,s}-Z_{G,u})\) we estimate the base by \eqref{eq:A18} on the
intervals \((u,b_0]\), which have bounded overlap across blocks. The difference in a
prefix is
\[
  T'_t(Z_{G,t}-Z_{G,r})+(T'_t-T'_r)(Z_{G,r}-Z_{G,u}).
\]
In the first term we enlarge the selected supports to the whole \(t\)-cells with a
witnessing use and apply \eqref{eq:A18} at a fixed binary length. In the second we
expand \((u,r]\) in binary prefixes within the window of \(5K_{\rm blk}\) depths. For fixed outer
and inner lengths and a fixed inner interval \((a_0,v_0]\), all the outer intervals
using it can be tested on the single function
\[
  X=1_{\mathcal O}(Z_{G,v_0}-Z_{G,a_0}),
\]
where \(\mathcal O\) is the union of the \(r\)-cells containing the selecting uses over
these outer intervals. Indeed, both operators at \(r,t\) are local on each such
\(r\)-cell and \(v_0\le r\). We apply the finite index estimate \eqref{eq:A9} to
\(T'_t-T'_r\) on this fixed input. To bound the squared input norm we enlarge the union
to the \(v_0\)-cells with witnessing uses below them. We can now sum these squared norms
over groups and inner intervals of a given length by \eqref{eq:A18}.

The windows for different blocks have bounded overlap. Cauchy--Schwarz over the two
logarithmic choices of length costs only \(G_0\). When a window crosses the root we
extend the basic output and the helper projections by zero before the root and take
complements relative to the identity. This proves \eqref{eq:A34}, since we sum the
\(P+1\) possible band indices only in the banded slot. The position in either binary
decomposition depends only on time and configuration and can therefore be shared across
all band indices.

For each pair of configurations we take independent random signs \(\epsilon_i,\eta_j\)
for the two position indices and \(\zeta_p\) for the bands. In the banded changing list
we multiply by \(\epsilon_i\zeta_p\), in the untouched changing list by \(\eta_j\) and
in the frozen complementary bands by \(\zeta_p\) at index \(p+\ell\). We sum each list
and include the two selected position signs in the kernel sign at a use. In expectation
only the selected positions and matched bands survive. The coefficient in \eqref{eq:A19}
is constant at this offset, equal to \(-\ell/P\). The one- and two-family
bounds in \S\ref{sec:prefix} give every required moment with the pointwise
square norms of the lists. The frozen complements supply the other two inputs
in \eqref{eq:A33}.

\subsubsection{Local sizes and the coupled bound}\label{sec:A11.3}

At a fixed transfer step we use \(\nu\) to index the group, block and pair of
configurations. The hull of the corresponding uses consists of the cells from the
maximal uses down to the uses themselves, including all intervening ancestors. For each
changing list we put
\[
  m_{j,\nu}(x)=\sup_{\substack{I\ {\mathrm{in\ this\ hull}}\\x\in I}}
               \operatorname{avg}_I |\operatorname{list}_{j,\nu}|^2
\]
with the empty supremum equal to zero. The total length of the maximal use intervals
summed over \(\nu\) is at most \(D^{4}|R|\) by the path count of actual uses and the
small number of configurations, increasing the initial main bound if necessary. Applying
\eqref{eq:A34} on maximal disjoint intervals gives
\begin{equation}
\tag{A35}\label{eq:A35}
  \sum_\nu |\{m_{j,\nu}>t\}|
     \le |R|\min\{D^{4}, E_j/t\},\qquad E_a=P G_0,\quad E_{b'}=G_0 .
\end{equation}
We include in \(G_0\) the small loss from pairing one configuration with several
partners. We omit any original use if on any required hull ancestor the average of the
squared norm of either list exceeds \(D^{30}\). The union of these uses has length at
most \((E_a+E_{b'})D^{-30}|R|\) per step by \eqref{eq:A35}, so the path count of actual
uses and the cell cap give a negligible contribution.

The maxima on the retained hulls are bounded by the original maxima truncated at
\(D^{30}\). This holds even on missing branches, since each interval of the retained
hull passed the test. Integrating \eqref{eq:A35} up to \(D^{30}\) bounds the sums of the
integrals of the retained maxima by \(P G_0|R|\) and \(G_0|R|\), respectively, since
\(\log D\) is polynomial in \(k\).

On each retained hull start at its maximal cells and apply Section~\ref{sec:main2}
to the two squared changing lists with \((s,T)=(2,16)\). Omit zero root sizes.
The next tops occupy at most \(1/8\), leaving disjoint major subsets within
the hull. Complete by stopped and missing children. The changing leaf sizes
are at most \(\sqrt{32}\) times their root sizes, and both frozen sizes at most
\(3\sqrt2\) by the parent test of \S\ref{sec:A11.1}.

We apply \eqref{eq:A33} to the randomized sums restricted to the root of this piece,
allowing arbitrary additional kernel signs. Denoting the two changing root sizes by
\(a_J,b_J\), we obtain from the major subsets, the retained maxima and Cauchy--Schwarz
\[
  \sum_{\nu,J}|J|a_J b_J
     \le 2\int\sum_\nu\sqrt{m_{a,\nu} m_{b',\nu}}
     \le \sqrt P\,G_0|R|
\]
with the retained terms on the right. Each piece still has at most \(K_{\rm blk}\) nonleaf depths
and only the actual kernel depths in the original \(N\)-block enter the sum. We may
include in the random signs fixed complex scalars realizing the absolute values of the
desired sums on each cell. The transfer coefficient contributes the reciprocal of the
number of pads, while the two lists together cost only the square root of that number up
to a small loss. Together \eqref{eq:A19}, \eqref{eq:A33} and \eqref{eq:A34} bound the
total contribution of the near bands by
\begin{equation}
\tag{A36}\label{eq:A36}
  C_q (1+C_N(q))P^{-1/2}G_0(2+K_{\rm blk})^{11(q-2)}|R| .
\end{equation}
Increasing \(G_0\) accounts for all configurations, steps, offsets, leaves and basic
patterns. In particular orthogonality controls the \(P\) band indices of the frozen
complement on the cell where we froze it. The jump tests carry this bound to the later
hull cells. Summing the individual absolute contributions of the bands would lose this
advantage.

\paragraph{Cost for \(\theta=1/2\).}
With \(Z=P^{1000}\), the uncoupled errors involve \eqref{eq:A26}, at most \(P+1\) bands for
the jumps and at most two factors \(K_{\rm blk}\) for overlap and propagation to descendants.
Even including the sum over \(O(P)\) nearby bands in the freezing error, \(Z^{10}\)
suffices. In the coupled estimate \eqref{eq:A36} the dependence on \(K_{\rm blk}\) outside
\((2+K_{\rm blk})^{11(q-2)}\) comes through logarithms of \(2+K_{\rm blk}\) in the list estimates, with
\(\log(2+K_{\rm blk})\) polynomial in \(k\). The loss beyond the displayed powers in
\eqref{eq:A36} thus has order zero. In particular the large mode count
does not enter this loss.

\subsection{Assembly and parameter order}\label{sec:A12}

We return to a subroot satisfying the original hypotheses. Of the cells set aside, only
two collections require a restart. The first coloring failures have disjoint roots of
total length at most \(|R|/20\). Among the other uses we set aside the maximal ones on
which less than half the interval belongs to good paths as in \S\ref{sec:A8.1}, together
with their descendants. These maximal intervals have total length at most \(|R|/10\). We
combine the two collections by taking their maximal roots.

On every other use at least half the interval belongs to good paths. Thus for
nonnegative summands depending only on the cell we can integrate the estimates on good
paths by \eqref{eq:A7} at the cost of a factor of two. This applies in particular to the
capped core terms of \eqref{eq:A30}. In the integrated norm estimates the spatial
projection ranges remain unrestricted.

For all other omissions, due to large local errors, jumps or list maxima, we have
estimated the original summands on the omitted use cells. With the functions fixed, all
comparisons remain valid on further subcollections. Hence we can take the union of the
omissions over the finitely many patterns.

We recall the order of the expansion to specify where the cap is used. We first estimate
the term with two \(U\)'s by \eqref{eq:A2} and the inactive cells by \S\ref{sec:A2}. On
each use we cap the sum of the three basic forms at \(4h\) and distribute the cap by
subadditivity. The insertion identity \eqref{eq:A17} leaves this cap available on each
search leaf. In \eqref{eq:A25} we first estimate the physical approximation error in the
whole arguments and then expand the remaining terms.

With three or four core slots we use the cap and \eqref{eq:A30}. With two or more
remainders we use \S\ref{sec:A11}, keeping the sum in \eqref{eq:A19} coupled. The pair
hypothesis concerns the original \(Y\). We apply it only after restoring the pair in
\eqref{eq:A20} on the actual cell. Apart from the exceptional roots the total
contribution divided by \(|R|\) is therefore at most
\begin{equation}
\tag{A37}\label{eq:A37}
  \begin{aligned}
     &C(e^{-2k}+hk^{b_{\rm bud}} G_1(k))
     + W\left(h\varepsilon^{-20}+\sqrt\varepsilon+h\rho^{-2}+\rho+h\right)\\
     &\qquad + C_q(1+C_N(q))P^{-1/2}G_0(2+K_{\rm blk})^{11(q-2)}.
    \end{aligned}
\end{equation}
The margins in the choices of the main bounds and the bounds for modes allow all errors
estimated by negative powers of these bounds to be included in \(O(e^{-2k})\). Indeed,
the number of actual occurrences of groups on use cells along a path satisfies a main
bound independent of the mode parameters. In \eqref{eq:A24} and \eqref{eq:A29} we count
the additional rows on earlier cells and the testing rows by separation at each chain
level or within each type. We need no path bound on the number of ancestors of uses on
other branches.

Fixed products of small losses are \(o(P)\) for every fixed \(\alpha>0\), so
they can be absorbed wherever \(W\) is allowed. In particular \eqref{eq:A2}
costs \(hk^{b_{\rm bud}}G_1\) at the cutoff and only a small loss in the jumps,
discarded energy and \(U\) lists of \eqref{eq:A34}. In the last term of
\eqref{eq:A37} we keep small losses separate. Lists of size \(\exp(W)\)
affect the weak estimates through logarithms alone. Constants depending on
\(Q\) enter only through the comparison on a finite block.

Fix the order, \(b_{\rm bud},\theta\) and the kernel parameters first. The path
cutoff determines \(D_0\) and there are polynomially many colors in \(k\).
Using \(P\le e^k\) for widths gives main bounds on masks, closure ranks and histories.
Choose the main projection tolerance before catalog counts and edge tolerance after.

Path radii are polynomial in \(k+P\), as are logarithms of determinant bounds,
periodizations and list sizes at first match. By \eqref{eq:A21}--\eqref{eq:A23},
\(K_{\rm blk}\) costs only powers of these logarithms. Exceptional blocks per primary and
chain lengths are independent of powers of \(P\). Counting, top selection and
weak errors cost powers of these logarithms and \(K_{\rm blk}\). The small losses in
\eqref{eq:A36} use only main projection bounds through their logarithms,
\(\log K_{\rm blk}\), polynomial factors in \(k\) and products of length \(O(\log(2+k))\).
No dimension or list depending on \(Q\) enters the powers.

We may consequently fix finite exponents \(c_K\ge1\) bounding \(2+K_{\rm blk}\) by
\((2+k+P)^{c_K}\) and \(c_W\ge1\) bounding the factor \(W\) in \eqref{eq:A37} by
\((2+k+P)^{c_W}\). We then take \(Q\in(2,3)\) so that \(11c_K(Q-2)<1/8\) and put
\(\varepsilon=h^{1/50},\ \rho=h^{1/10}\). Finally we choose \(0<\alpha<1/4\) so that
\(2c_W\alpha<1/200\) and take \(P=\lceil h^{-\alpha}\rceil\).

For sufficiently large \(k\) the parameter \(P\) dominates every fixed power of \(k\),
and \(G_0=P^{o(1)}\) since \(\theta>0\). The exponents in parentheses in
\eqref{eq:A37} have minimum
\(\min(1-20/50,1/100,1-2/10,1/10,1)=1/100\).
Since \(2+k+P\le P^2\) for large \(k\), the weak term is \(O(h^{1/200})\).
The strict inequality \(22c_K(Q-2)<1/4\) absorbs \(G_0\) and bounds the
last term by \(C_Q(1+C_N(Q))P^{-1/4}\).
Throughout the comparison the depth range is the original \(N\), independently of the
cutoff and the block length \(K_{\rm blk}\).

\paragraph{Numerical choice for \(\theta=1/2\).}
By the height estimate in \S\ref{sec:A4.3} and the block calculation
in \S\ref{sec:A7.2}, \(2+K_{\rm blk}\le P^{1000}\).
The core count in \S\ref{sec:cost} costs at most \(Z^{40}\) and the weak
remainder estimates in \S\ref{sec:A11.3} at most \(Z^{10}\) with \(Z=P^{1000}\).
Thus \(W\le P^{10^6}\) for all large \(k\). With
\(Q=2+10^{-8},\ \alpha=10^{-10}\) the strict margins in
Section~\ref{sec:main10} apply. In particular
\(P^{-1/2}G_0(2+K_{\rm blk})^{11(Q-2)}
\le P^{-1/2+1/8+o(1)}\le P^{-1/4}\).
The same absorption below applies for every fixed budget exponent.

It remains to absorb the contribution of the exceptional roots. We denote by \(\mathfrak S\) the
maximum of the original normalized sum over the finitely many nonempty tree subroots.
Empty restrictions contribute zero. On each exceptional root we bound the omitted
contribution by the entire original sum there, including inactive cells. The total
normalized contribution of these roots is at most \((3/20)\mathfrak S\) on every restart. Indeed,
\eqref{eq:A2}, the full pair and cell bounds and the hypotheses on the inherited fits
all pass to subroots, and restarting leaves the original forms unchanged.

At a maximizing root we can therefore add this fraction of the maximum to the bound in
\eqref{eq:A37} and absorb it on the left. Taking, for example,
\(\sigma=\min(1/400,\alpha/8)\), increasing the constant and choosing the integer
threshold last, we obtain \eqref{eq:A4}, since the same bound also absorbs the
exponentially small numerical errors. This proves \eqref{eq:A}. \(\square\)

\section*{Author contributions and use of AI}
\phantomsection
\addcontentsline{toc}{section}{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}